\documentclass[aps,prx,twocolumn,superscriptaddress,amsmath,amssymb,longbibliography]{revtex4-2}

\usepackage[utf8]{inputenc}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{mathrsfs}
\usepackage{bm}
\usepackage{braket}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\allowdisplaybreaks[3]

\newtheorem{theorem}{Theorem}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Tr}{\operatorname{Tr}}

\begin{document}

\title{Single-Impurity Kondo Screening, Maximal Entanglement, and Phase Dichotomy in Finite-Band Metals}

% === ARCHIVE:META:BEGIN ===
\author{Shuaifan Cao}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xinyang Yu}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xiaopeng Li}
\email[Corresponding author: ]{xiaopeng\_li@fudan.edu.cn}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\date{\today}
% === ARCHIVE:META:END ===

\begin{abstract}
When a spin-$1/2$ magnetic impurity couples antiferromagnetically to a metal, conduction electrons collectively quench its local moment below an exponentially small energy scale. Exact solutions of this Kondo effect have relied either on linearized one-dimensional continuum dispersions solved by Bethe ansatz or on hierarchical models with prescribed scale-by-scale covariances, whereas genuine tight-binding lattice bands break integrability and violate pairwise alternating-charge factorization of spin-flip histories. Here we establish a nonperturbative microscopic theory of the single-impurity Kondo Hamiltonian in finite-band particle--hole symmetric metals, taking the grand-canonical thermodynamic limit first. Measuring conditional multi-flip interactions via the normalized log cross-ratio $c_\beta=\log\Omega_{IJ}/(2\mathcal I_\beta)$ of four bordered fermionic determinants yields uniform convergence to the Anderson--Yuval phase-shift coefficient $a^2<1$ at large cell width and relative separation over admissible partitions and arbitrary exterior spin configurations, establishing $O((1+d^2)^{-1})$ imaginary-time decay (in thermal-circle distance $d$), uniformly bounded local susceptibility, and zero ground-state magnetization for all fixed $J_z>0$, $J_\perp\ne 0$ in such bands with a positive local $C^4$ density of states. At the half-filled isotropic two-dimensional square-lattice Van Hove singularity, pairwise drift cancellation accelerates decay to $O((1+d^2)^{-1}\log^{-2}(e+d))$ while eliminating the two-flip Anderson orthogonality catastrophe. For arbitrary bounded spin-independent baths, uniformly bounded local susceptibility alone implies in every zero-temperature thermal limit a universal trace-class screening cloud of trace $-1/4$, and for isotropic exchange an absolutely convergent spin sum $-3/4$ and impurity--bath mutual information $2\log 2$ (with exact Bell-pair decoding in the bath von Neumann algebra), while the inverse-square decay bound further yields quadratic low-energy spectral mass and, for isotropic exchange, finite-temperature Bell fidelity $1-O(T)$ as $T\downarrow 0$. Complementary weak-coupling shell renormalization, ferromagnetic thermal-entropy divergence, and asymmetric Griffiths~II counterexamples delineate the sharp boundaries of the phase diagram.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

The screening of a single spin-$1/2$ magnetic impurity by a gapless Fermi sea---the Kondo effect~\cite{Kondo1964}---is a cornerstone of correlated-electron physics and quantum statistical mechanics. Over the past six decades, its low-energy physics has been mapped through Anderson--Yuval--Hamann scaling equations~\cite{AndersonYuvalHamann1970}, Wilson's numerical renormalization group (NRG)~\cite{Wilson1975}, and the exact Bethe ansatz solutions of Andrei~\cite{Andrei1980} and Wiegmann~\cite{Wiegmann1980,TsvelickWiegmann1983}. Yet establishing nonperturbative screening directly from a microscopic finite-band lattice Hamiltonian, with the thermodynamic limit taken before zero temperature, has remained an open mathematical problem.

Two structural barriers separate genuine tight-binding metals from earlier analytically tractable models. First, Bethe ansatz integrability requires linearizing the dispersion in a chiral one-dimensional continuum, whereas real lattice bands in one, two, and three dimensions possess finite bandwidth, band curvature, and Van Hove singularities. Second, hierarchical fermionic models prescribe simplified scale-by-scale covariances~\cite{BenfattoGallavottiJauslin2015,GallavottiJauslin2015}, while rigorous bounds on the bosonic spin--boson model exploit Gaussian integration to obtain an exact pairwise inverse-square Ising interaction~\cite{SpohnDumcke1985,Spohn1989,HaslerHinrichsSiebert2021}. For a finite-band fermionic bath, however, integrating out the conduction electrons does \emph{not} yield a pairwise alternating-charge gas: as we prove in Appendix~\ref{app:ferro} (Proposition~7.7), while exact six-cell rational arithmetic (Appendix~\ref{app:verify}, Table~\ref{tab:verify}) already gives a four-flip weight equal to $0.694857$ times the pairwise prediction.

In this work we bypass pairwise factorization altogether by formulating the spin-flip expansion directly in terms of \emph{conditional multi-flip interactions}. After reducing any bounded spin-independent particle--hole symmetric bath to its cyclic Lanczos chain, the electronic trace for any finite spin history factors into equal spin channels and equals the square of a bordered fermionic determinant. Reversing the impurity spin on one imaginary-time interval modifies the conditional odds on a distant interval by the squared cross-ratio of four bordered determinants. Although individual secondary factorization weights drift logarithmically on asymmetric periodic backgrounds, we prove that the normalized log cross-ratio $c_\beta(I,J;\eta)=\log\Omega_{IJ}(\eta)/(2\mathcal I_\beta(I,J))$ cancels exterior drift and converges uniformly---over inverse temperature $\beta$, partitions with cell lengths in $[D,C_{\rm g}D]$ as $D\to\infty$ and $R_{\rm sep}/D\to\infty$, and arbitrary exterior spin configurations---to the exact Anderson--Yuval phase-shift coefficient $a^2=[1-(2/\pi)\arctan(\pi\rho_0 J_z/4)]^2<1$ for every regular symmetric metal with $J_z>0$.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_phase_architecture.pdf}
\caption{\label{fig:phase} Phase diagram and unified microscopic proof architecture for the single-impurity Kondo Hamiltonian in finite-band particle--hole symmetric metals. (a)~Rigorous $(J_z,|J_\perp|)$ regimes established for regular symmetric bands: antiferromagnetic screening with bounded $\chi_{\rm loc}^{zz}(\beta)$, $O((1+d^2)^{-1})$ decay, and $\omega(S^z)=0$ in every ground state for all fixed $J_z>0$, $J_\perp\ne 0$ (Theorem~\ref{thm:regular}; with the isotropic sum rule $-3/4$ and $I_\omega=2\log 2$ holding along $J_z=J_\perp>0$ in every zero-temperature thermal limit by Theorem~\ref{thm:cloud}, and logarithmically enhanced $O((1+d^2)^{-1}\log^{-2}(e+d))$ decay and vanishing two-flip orthogonality exponent at 2D Van Hove filling in Theorem~\ref{thm:vanhove}); weak-coupling exponential free-moment plateau and susceptibility lower bound inside fixed cones $J_z\ge 0$, $|J_\perp|\ge \kappa(J_z+|J_\perp|)$ (Theorem~\ref{thm:weak}); ferromagnetic residual moments and thermodynamic-limit-first thermal divergence $\chi_{\rm loc}^{zz}(\beta)\ge \beta^{1-4/(\pi\sqrt{\mathrm e})-o(1)}$ for $J_z\le -|J_\perp|<0$ (Theorem~\ref{thm:ferro}); and the open easy-plane wedge $-|J_\perp|<J_z\le 0$. (b)~Causal flow linking microscopic tight-binding dispersions (which violate pairwise spin-flip factorization) through four-determinant cross-ratios, correlation inequalities, and thermal-circle percolation to trace-class screening clouds, exact zero-temperature $2\log 2$ Bell-pair extraction (for isotropic exchange), and---for even baths with $R_+(0^+)\in(0,\infty)$---the thermal-entropy zero-moment dichotomy.}
\end{figure*}

Paired with height-representation FKG and Griffiths~II correlation inequalities and a self-contained thermal-circle percolation comparison based on the finite-set sharpness criterion of Duminil-Copin and Tassion~\cite{DuminilCopinTassion2016}, this uniform bound anchors a framework of five interconnected theorems spanning the Kondo phase diagram (Fig.~\ref{fig:phase} and Table~\ref{tab:comparison}):

\begin{enumerate}
\item \emph{Regular metallic screening} (Theorem~\ref{thm:regular}): for any even bounded local spectral measure with a positive $C^4$ density near zero and any fixed $J_z>0$, $J_\perp\ne 0$, the imaginary-time spin correlator decays as $O((1+d^2)^{-1})$, $\sup_\beta \chi_{\rm loc}^{zz}(\beta)<\infty$, and every ground state on the full impurity--CAR algebra satisfies $\omega(S^z)=0$.

\item \emph{2D Van Hove screening and absence of two-flip orthogonality catastrophe} (Theorem~\ref{thm:vanhove}): on the half-filled isotropic square lattice for all fixed $J_z>0$, $J_\perp\ne 0$, where the density of states diverges logarithmically and regular-metal estimates break down, pairwise cancellation of dyadic drifts accelerates decay to $O((1+d^2)^{-1}\log^{-2}(e+d))$ while forcing the dressed two-flip weight to converge to a strictly positive limit $w_\infty(t,v)>0$.

\item \emph{Universal trace-class screening cloud and maximal entanglement} (Theorem~\ref{thm:cloud}): for an \emph{arbitrary} bounded spin-independent bath (without particle--hole symmetry or dimension restriction), uniformly bounded local susceptibility alone forces the longitudinal spin-correlation operator $\Gamma^z$ in every zero-temperature weak-$*$ thermal limit $\omega$ to be trace class with $\Tr\Gamma^z=-1/4$ and $\chi_{\rm mix}^{zz}(\beta)/\beta\to 0$; for isotropic exchange, real-space correlations sum absolutely to $-3/4$, a bath von Neumann algebra corner forms an exact Bell pair with the impurity yielding exact full-bath mutual information $I_\omega(\mathrm{imp}:\mathrm{bath})=2\log 2$ (equaling the limit along increasing finite orbital exhaustions), and finite-region decoders achieve arbitrarily high Bell fidelity approaching unity. Under the inverse-square decay of Theorems~\ref{thm:regular}--\ref{thm:vanhove}, the spin dynamics obeys quadratic spectral mass $\mu_A([0,E])\le C'E^2$ and Lipschitz Matsubara response, and for isotropic exchange a finite-region bath channel further achieves Bell fidelity $1-O(T)$ and mutual information $2\log 2-O(T|\log T|)$ as $T=\beta^{-1}\downarrow 0$.

\item \emph{Nonperturbative exponential weak-coupling scale} (Theorem~\ref{thm:weak}): in even bounded bands with a positive H\"older-continuous density near zero, infinite-volume Feshbach--Schur shell renormalization proves that for each fixed $0<\kappa\le 1$ and $0<\eta<1$, inside the cone $x\ge 0$, $y\ge \kappa(x+y)$ at sufficiently weak coupling ($0<q<q_0$), every zero-field ground state retains a free-moment plateau up to exponentially long times $\Lambda_\eta^{-1}=B^{-1}\exp[(1-\eta)\mathscr T(x,y)]$ and obeys $\chi_0^+\ge c/(q\Lambda_\eta)$, matching the exact one-loop anisotropic exponent ($1/(\rho_0 J)$ isotropic, $\pi/(2\rho_0|J_\perp|)$ purely transverse) from below up to $(1-\eta)$.

\item \emph{Ferromagnetic phase dichotomy and symmetry sharpness} (Theorem~\ref{thm:ferro}): for $J_z\le -|J_\perp|<0$ in even infinite-support baths with $\mu(\{0\})=0$ and $\int_0^{u_*}|R_+'|/R_+<\infty$, odd Lanczos sections yield magnetized infinite-volume ground states, and for any bounded even bath with $R_+(0^+)\in(0,\infty)$ and arbitrary real couplings, a universal sub-logarithmic Gibbs-entropy comparison shows that any full-CAR ground state with $\omega(S^z)\ne 0$ forces thermodynamic-limit-first thermal divergence $\chi_{\rm loc}^{zz}(\beta)\ge \beta^{1-4/(\pi\sqrt{\mathrm e})-o(1)}$ (yielding ferromagnetic divergence when combined with odd Lanczos sections, and proving Theorem~\ref{thm:regular}(3) by contraposition); conversely, while FKG and Griffiths~I persist for arbitrary bounded spin-independent baths, exact rational and smooth-metal counterexamples show that breaking particle--hole symmetry allows both Griffiths~II and flip-deletion monotonicity to fail.
\end{enumerate}

\begin{table*}[t]
\centering
\caption{\label{tab:comparison} Summary of main finite-band results relative to earlier analytical and numerical benchmarks. Throughout, $\rho_0=\rho_0(0)$ is the per-spin local density of states at the Fermi level, $a=1-(2/\pi)\arctan(\pi\rho_0 J_z/4)$, and the grand-canonical thermodynamic limit is taken at fixed $\beta>0$ prior to $\beta\to\infty$.}
\begin{tabular}{@{}p{3.9cm}@{\hspace{10pt}}p{4.7cm}@{\hspace{10pt}}p{8.2cm}@{}}
\toprule
Prior benchmark & Key assumption / limitation & Present finite-band theorem \\
\midrule
Bethe ansatz~\cite{Andrei1980,Wiegmann1980,TsvelickWiegmann1983} & Linearized chiral 1D continuum dispersion; integrability & \textbf{Theorem~\ref{thm:regular}:} Arbitrary $d$, even bounded bands with positive local $C^4$ density, uniform four-determinant limit $c_\beta\to a^2<1$, $F_\beta^{zz}(\tau)\le C/(1+d^2)$, $\sup_\beta\chi_{\rm loc}^{zz}<\infty$, every ground state has $\omega(S^z)=0$ for all $J_z>0$, $J_\perp\ne 0$. \\
Spin--boson / continuous Ising~\cite{Spohn1989,HaslerHinrichsSiebert2021}; Van Hove NRG~\cite{ZhuravlevIrkhin2011,ZhuravlevIrkhin2017} & Pairwise interaction or small-$L^1$ norm; numerical RG for Van Hove & \textbf{Theorem~\ref{thm:vanhove}:} Non-pairwise 2D half-filled isotropic square lattice ($J_z>0$, $J_\perp\ne 0$) yields $F_\beta^{zz}(\tau)\le C/[(1+d^2)\log^2(e+d)]$, $\sup_\beta\chi_{\rm loc}^{zz}<\infty$, and positive two-flip limit $w_2(L)\downarrow w_\infty(t,v)>0$ (vanishing orthogonality exponent). \\
1D screening-cloud scaling~\cite{SorensenAffleck1996}; thermal Kondo entanglement~\cite{KimShimSim2021} & Finite-size singlet identity or 1D scaling heuristics & \textbf{Theorem~\ref{thm:cloud}:} Bounded susceptibility alone (arbitrary bounded spin-independent bath) implies in every $T=0$ thermal limit $\Gamma^z\in\mathfrak S_1$, $\Tr\Gamma^z=-1/4$, and (at isotropy) absolute sum $-3/4$ and bath-algebra Bell decoding $I_\omega=2\log 2$; Theorems~\ref{thm:regular}--\ref{thm:vanhove} decay further yields $\mu_A([0,E])\le C'E^2$ and (at isotropy) finite-$T$ Bell fidelity $1-O(T)$ as $T\downarrow 0$. \\
Poor man's / AYH scaling~\cite{AndersonYuvalHamann1970} & Perturbative RG flow equations & \textbf{Theorem~\ref{thm:weak}:} Infinite-volume GNS shell RG proves free-moment plateau and $\chi_0^+\ge c/(q\Lambda_\eta)$ at scale $\Lambda_\eta=B\exp[-(1-\eta)\mathscr T(x,y)]$ (fixed $0<\eta<1$) for every zero-field ground state inside fixed cones $x\ge 0$, $y\ge\kappa q$ ($0<q<q_0$) in even positive local-H\"older bands. \\
Hierarchical FM recursion~\cite{BenfattoGallavottiJauslin2015,GallavottiJauslin2015} & Prescribed hierarchical propagator; numerical iteration & \textbf{Theorem~\ref{thm:ferro}:} For even infinite-support bounded baths with $\mu(\{0\})=0$, $\int_0^{u_*}|R_+'|/R_+<\infty$, odd Lanczos + sub-logarithmic Gibbs entropy ($\kappa=4/(\pi\sqrt{\mathrm e})$, valid for any even bounded bath with $R_+(0^+)\in(0,\infty)$ and arbitrary real couplings) prove FM divergence $\chi_{\rm loc}^{zz}\ge\beta^{1-\kappa-o(1)}$ for $J_z\le -|J_\perp|<0$; asymmetric counterexamples separate FKG/Griffiths~I from Griffiths~II. \\
\bottomrule
\end{tabular}
\end{table*}

The remainder of the main text is organized as follows. Section~\ref{sec:model} defines the microscopic Hamiltonian, spectral classes, observables, and tight-binding lattice catalog. Section~\ref{sec:screening} presents Theorems~\ref{thm:regular} and \ref{thm:vanhove} together with the conceptual proof strategy and numerical corroboration of four-determinant convergence and Van Hove non-orthogonality. Section~\ref{sec:cloud} presents Theorem~\ref{thm:cloud} on universal trace-class screening, maximal Bell entanglement, and low-frequency dynamics. Section~\ref{sec:dichotomy} presents Theorems~\ref{thm:weak} and \ref{thm:ferro} covering the weak-coupling exponential scale, the ferromagnetic thermal-entropy dichotomy, and structural sharpness. Section~\ref{sec:discussion} discusses scope boundaries and open problems. All complete proofs and deterministic verification certificates are provided in Appendices~\ref{app:prob}--\ref{app:verify}.

\section{Microscopic Model, Spectral Classes, and Observables}
\label{sec:model}

Let $h=h^*$ be a bounded self-adjoint one-particle Hamiltonian on a separable Hilbert space $\mathfrak h$ with $\|h\|\le B<\infty$, and fix a normalized contact orbital $e_0\in\mathfrak h$ ($\|e_0\|=1$). On the tensor product of a spin-$1/2$ impurity with the fermionic Fock space over $\mathfrak h\otimes\mathbb C^2$, we study the single-impurity Kondo Hamiltonian
\begin{align}
H_b &= d\Gamma(h\otimes I_2) = \sum_{\sigma=\uparrow,\downarrow} d\Gamma_\sigma(h), \nonumber\\
H &= H_b + J_z S^z s_0^z + J_\perp (S^x s_0^x + S^y s_0^y) \nonumber\\
  &= H_b + J_z S^z s_0^z + \frac{J_\perp}{2}(S^+ s_0^- + S^- s_0^+),
\label{eq:hamiltonian}
\end{align}
where $\mathbf S = \tfrac12\boldsymbol\sigma_{\rm imp}$, $s_0^a = \tfrac12 c_0^\dagger \sigma^a c_0$ with $c_0 = c(e_0)$, $S^\pm = S^x \pm i S^y$, and $s_0^\pm = s_0^x \pm i s_0^y$. We set
\begin{equation}
v = \frac{J_z}{4}, \qquad g = \frac{|J_\perp|}{2},
\label{eq:vg}
\end{equation}
and refer to $J_z = J_\perp = J$ as isotropic exchange; rotating the impurity by $\pi$ about the $z$ axis reverses the sign of $J_\perp$ without changing longitudinal observables.

At fixed inverse temperature $\beta>0$, zero magnetic field, and chemical potential zero, the full observable algebra is $M_2 \otimes \operatorname{CAR}(\mathfrak h \otimes \mathbb C^2)$. As established in Appendix~\ref{app:prob}, finite-rank compressions $h_L = P_L h P_L$ ($P_L \uparrow 1$ with $e_0 \in \operatorname{range} P_L$) converge to a unique exhaustion-independent grand-canonical $\beta$-KMS state $\omega_\beta$, while all impurity spin-history weights and longitudinal impurity correlations depend solely on the per-spin local spectral measure
\begin{equation}
\mu(I) = \langle e_0, \mathbf 1_I(h) e_0 \rangle
\label{eq:mu}
\end{equation}
supported on $[-B,B]$. Unless stated otherwise (notably in Theorem~\ref{thm:cloud} and Theorem~\ref{thm:ferro}(c)), $\mu$ is assumed even, reflecting particle--hole symmetry at half filling. A \emph{regular metal} has $d\mu(E) = \rho_0(E)\,dE$ on $(-E_*, E_*)$ with $\rho_0 \in C^\infty((-E_*, E_*))$ (relaxed to $C^4$ by Proposition~3.15 in Appendix~\ref{app:regular}) and $\rho_0 := \rho_0(0) > 0$, while allowing arbitrary spectrum---including discrete atoms---outside $(-E_*, E_*)$.

Using the Fourier convention $\widehat f(\xi) = \int e^{-i\xi x} f(x)\,dx$, the free local imaginary-time propagator has symbol
\begin{equation}
\widehat G_0(\xi) = -i\operatorname{sgn}(\xi) R(\xi), \qquad R(\xi) = R_+(|\xi|),
\end{equation}
where $R_+(u) = \int u(u^2+E^2)^{-1}\,d\mu(E)$ for $u>0$. For a regular metal with $v>0$, the Fermi-level resolvent $r_0 = R_+(0^+) = \pi\rho_0(0)$ defines the scattering phase shift and interaction exponent
\begin{gather}
\delta = \arctan(v r_0) = \arctan\!\left(\frac{\pi\rho_0(0) J_z}{4}\right), \nonumber\\
a = 1 - \frac{2\delta}{\pi}, \qquad \alpha = a^2 \in (0,1), \nonumber\\
\rho_v(0) = \frac{\rho_0(0)}{1+v^2 r_0^2}, \qquad 2v\rho_v(0) = \frac{\sin(\pi a)}{\pi}.
\label{eq:phaseshift}
\end{gather}

On the thermal circle $\mathbb T_\beta = \mathbb R/\beta\mathbb Z$, write $d_\beta(x,y)$ for the shorter arc length, $\mathfrak d_\beta(x,y) = (\beta/\pi)|\sin(\pi(x-y)/\beta)|$ for the chord distance, and $d = d_\beta(0,\tau)$. With $\sigma(\tau) = 2S^z(\tau) \in \{-1,1\}$ in the spin-history representation, the thermal imaginary-time correlator and local susceptibility are
\begin{align}
F_\beta^{zz}(\tau) &= \langle S^z(\tau) S^z(0) \rangle_\beta = \frac14\langle \sigma(\tau)\sigma(0) \rangle_\beta, \nonumber\\
\chi_{\rm loc}^{zz}(\beta) &= \int_0^\beta F_\beta^{zz}(\tau)\,d\tau.
\label{eq:chi_thermal}
\end{align}
In any ground-state GNS representation with cyclic vector $\Omega$ and positive generator $K \ge 0$ ($K\Omega = 0$), let $A = S^z$ and $d\mu_A(E) = \langle A\Omega, dP_K(E) A\Omega \rangle$. We define
\begin{align}
F_0^{zz}(\tau) &= \int_{[0,\infty)} e^{-\tau E}\,d\mu_A(E), \nonumber\\
\chi_0^+ &= \int_0^\infty F_0^{zz}(\tau)\,d\tau = \langle A\Omega, K^{-1} A\Omega \rangle,
\label{eq:chi_zero}
\end{align}
with $\chi_{\rm loc}(0) = 2\chi_0^+$ and $\chi_0^+ = +\infty$ whenever $\mu_A(\{0\}) > 0$.

\begin{table*}[t]
\centering
\caption{\label{tab:lattices} Tight-binding nearest-neighbor lattice catalog on $\ell^2(\mathbb Z^d)$ with $\varepsilon(k) = -2\sum_{j=1}^d t_j \cos k_j$ ($t_j>0$, $B=2\sum_j t_j$, $E_* = 2\min_{\epsilon_j=\pm 1}|\sum_j \epsilon_j t_j|$; proved as Proposition~1.1 in Appendix~\ref{app:lattice}).}
\begin{tabular}{@{}l@{\hspace{18pt}}l@{\hspace{18pt}}l@{\hspace{18pt}}l@{}}
\toprule
Lattice ($t_j>0$) & $E_*$ & $\rho_0(E)$ near $0$ & Theorem scope \\
\midrule
1D chain & $2t$ & $1/(2\pi t)$ & Theorems~\ref{thm:regular}, \ref{thm:cloud}--\ref{thm:ferro} \\
2D rectangle ($t_1\ne t_2$) & $2|t_1-t_2|$ & Analytic $>0$ & Theorems~\ref{thm:regular}, \ref{thm:cloud}--\ref{thm:ferro} \\
2D square ($t_1=t_2=t$) & $0$ & $\frac{1}{2\pi^2 t}\log(t/|E|)+O_t(1)$ & Theorems~\ref{thm:vanhove}, \ref{thm:cloud} \\
3D simple cubic & $2t$ & $\simeq 0.142673/t$ & Theorems~\ref{thm:regular}, \ref{thm:cloud}--\ref{thm:ferro} \\
Odd $d$, isotropic & $2t$ & Analytic $>0$ & Theorems~\ref{thm:regular}, \ref{thm:cloud}--\ref{thm:ferro} \\
Even $d\ge 12$, isotropic & $0$ & Local $C^4$, $>0$ & Theorems~\ref{thm:regular}, \ref{thm:cloud}--\ref{thm:ferro} \\
Even $d\in\{4,6,8,10\}$, isotropic & $0$ & $C^{0,1}$--$C^{3,\gamma}$, $>0$ & Theorems~\ref{thm:weak}, \ref{thm:ferro} \\
\bottomrule
\end{tabular}
\end{table*}

Table~\ref{tab:lattices} summarizes the local regularity classification of canonical nearest-neighbor hypercubic tight-binding bands proved in Appendix~\ref{app:lattice} (Proposition~1.1): every nonresonant band ($E_*>0$) is real-analytic and strictly positive at $E=0$, covering the 1D chain, every nonsquare 2D rectangle, the 3D simple cubic lattice, and all isotropic odd dimensions. In isotropic even dimensions $d\ge 4$, stationary-phase analysis of $J_0(2tu)^d$ shows $\rho_{4\ell}\in C^{2\ell-2,1}\setminus C^{2\ell-1}$ and $\rho_{4\ell+2}\in C^{2\ell-1,\gamma}\setminus C^{2\ell-1,1}$ ($0<\gamma<1$), pinpointing $d\ge 12$ as the exact isotropic even-dimensional threshold for local $C^4$ regularity.

To quantify multi-flip conditional interactions, let $W_\beta$ denote the normalized electronic weight of a piecewise-constant spin history with jump factors $g$ removed. On a partition of $\mathbb T_\beta$ into intervals with lengths in $[D, C_{\rm g} D]$, fix exterior spins $\eta$ outside two distinct cells $I, J$ and write $W_{ij}$ ($i,j\in\{0,1\}$ with $0\mapsto +1$, $1\mapsto -1$) for the four spin assignments on $(I,J)$. Define the cross-ratio
\begin{equation}
\Omega_{IJ}(\eta) = \frac{W_{00} W_{11}}{W_{10} W_{01}}.
\label{eq:omega_cross}
\end{equation}
Whenever the separation $R_{\rm sep} = \inf_{I\times J} d_\beta(x,y) > 0$, define the chord integral and normalized conditional interaction coefficient
\begin{align}
\mathcal I_\beta(I,J) &= \int_I\int_J \frac{dx\,dy}{\mathfrak d_\beta(x,y)^2}, \nonumber\\
c_\beta(I,J;\eta) &= \frac{\log \Omega_{IJ}(\eta)}{2\mathcal I_\beta(I,J)}.
\label{eq:c_beta}
\end{align}
We also denote by $w_{2,\beta}(L)$ the normalized two-flip electronic weight $W_\beta/W_\beta(+)$ for a single reversed interval of length $L$.

\section{Microscopic Screening in Regular and Singular Metals}
\label{sec:screening}

Our first two theorems establish nonperturbative Kondo screening in both regular finite-band metals and the singular half-filled isotropic two-dimensional square lattice, covering arbitrary fixed antiferromagnetic longitudinal coupling $J_z>0$ and nonzero transverse coupling $J_\perp\ne 0$.

\begin{theorem}[Regular metallic bands]
\label{thm:regular}
Fix a regular metal (or an even bounded measure with a positive local $C^4$ density near zero; Appendix~\ref{app:regular}, Proposition~3.15), $J_z > 0$, and $J_\perp \ne 0$.
\begin{enumerate}
\item For every fixed $1 \le C_{\rm g} < \infty$,
\begin{equation}
\lim_{H\to\infty} \sup_{\substack{D\ge H,\ R_{\rm sep}/D \ge H \\ \beta,\,\mathrm{partitions},\,I,J,\,\eta}} \big|c_\beta(I,J;\eta) - a^2\big| = 0,
\end{equation}
with rate depending only on $\mu$, $v$, and $C_{\rm g}$.
\item For some $C = C(\mu, J_z, |J_\perp|) < \infty$ and all $\beta > 0$, $0 \le \tau \le \beta$,
\begin{equation}
0 \le F_\beta^{zz}(\tau) \le \frac{C}{1+d^2}, \quad \sup_{\beta>0} \chi_{\rm loc}^{zz}(\beta) \le \pi C.
\end{equation}
\item Every ground state $\omega$ on the full impurity--CAR algebra $M_2 \otimes \operatorname{CAR}(\mathfrak h \otimes \mathbb C^2)$ satisfies $\omega(S^z) = 0$. For isotropic exchange, $\omega(\mathbf n \cdot \mathbf S) = 0$ in every direction $\mathbf n \in S^2$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Square lattice at Van Hove filling]
\label{thm:vanhove}
Let $t_1 = t_2 = t > 0$ on $\ell^2(\mathbb Z^2)$ with $J_z > 0$ and $J_\perp \ne 0$. For cells of lengths in $[D, 2D]$ and $R = R_{\rm sep}$, uniformly in the thermal circle, partition, and exterior background $\eta$,
\begin{equation}
0 \le \log\Omega_{IJ}(\eta) \le \frac{C D^2}{R^2 \log^2(e+R)} + C e^{-c R/D}
\end{equation}
whenever $D \ge D_0$ and $R/D \ge R_0$, with positive constants depending only on $t, v$. Consequently, for all $\beta > 0$ and $0 \le \tau \le \beta$,
\begin{gather}
0 \le F_\beta^{zz}(\tau) \le \frac{C(t, J_z, |J_\perp|)}{(1+d^2)\log^2(e+d)}, \nonumber\\
\sup_{\beta>0} \chi_{\rm loc}^{zz}(\beta) < \infty.
\end{gather}
Moreover, there is no two-flip Anderson orthogonality catastrophe: $\inf_{\beta > L > 0} w_{2,\beta}(L) > 0$, and
\begin{gather}
w_2(L) := \lim_{\beta\to\infty} w_{2,\beta}(L) \downarrow w_\infty(t,v) > 0, \nonumber\\
w_2(L) = w_\infty\big[1 + O_{t,v}(1/\log(tL))\big]
\end{gather}
as $L\to\infty$ (with the same positive limit along the thermal midpoint path $w_{2,\beta}(\beta/2) \to w_\infty$).
\end{theorem}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_determinant_vanhove.pdf}
\caption{\label{fig:det_vh} Deterministic numerical corroboration of Theorems~\ref{thm:regular} and \ref{thm:vanhove} (reproduced by the companion verification script; Appendix~\ref{app:verify}). (a)~Maximum deviation $\max |c_\beta(I,J;\eta) - a^2|$ over all 5,120 exterior configurations and nonadjacent separations ($N=12$, $d=2,\dots,6$, $t=1$, $v=J_z/4=0.2$) vs.~cell width $D$, illustrating convergence toward $a^2$ across all $N=12$ configurations on both the 1D chain and 3D simple cubic lattice. (b)~Opposite-cell deviation $c_{N/2} - a^2$ vs.~cell count $N=4\to 48$ for uniform and alternating exteriors on the 1D chain, illustrating the absence of cumulative $\log N$ drift. (c)~Dressed midpoint two-flip weight $w_{2,4D}(2D)$ on the half-filled isotropic 2D square lattice ($v=4$, $\beta=4D$) numerically approaching the independent continuum overlap prediction $w_{\rm ov}\approx 0.4344$ with an apparent $1/\log D$ residual across $D=10\to 10^{36}$, consistent with the theorem's strictly positive asymptote $w_\infty(t,v)>0$ (which is not analytically identified with $w_{\rm ov}$). (d)~Simultaneous $(\log D)^{-2}$ suppression of both equal- and mixed-exterior Van Hove conditional coefficients $c_2$ across $D=10\to 10^{36}$.}
\end{figure*}

\noindent\emph{Physical intuition and proof strategy.}---The mechanism underlying Theorems~\ref{thm:regular} and \ref{thm:vanhove} separates cleanly into a probabilistic bridge (Appendix~\ref{app:prob}) and two band-specific analytical engines (Appendices~\ref{app:regular} and \ref{app:vanhove}). In the Lanczos representation, each spin history produces a positive electronic weight obeying both the FKG lattice condition and Griffiths~I--II inequalities. Thinning the Poisson flip times onto narrow windows producing cell lengths in $[D,2D]$ therefore upper-bounds the physical correlator $4F_\beta^{zz}(\tau)$ by a constrained Ising model whose pairwise bond parameters $\Lambda_N(i,j)$ dominate $\tfrac12\sup_\eta \log\Omega_{IJ}(\eta)$. By a self-contained finite-set sharpness proof on the thermal circle (Theorem~2.7), any uniform conditional interaction tail strictly below the critical $1/r^2$ threshold of long-range Ising and percolation transitions~\cite{FrohlichSpencer1982,AizenmanNewman1986,AizenmanChayesChayesNewman1988,ImbrieNewman1988} (for regular bands) or bounded by $C D^2/[R^2\log^2(e+R)]+Ce^{-c'R/D}$ (for Van Hove filling) forces the corresponding asymptotic decay on $F_\beta^{zz}(\tau)$, regardless of arbitrarily strong finite short-bond intensities.

Because finite-band weights are non-pairwise, obtaining the uniform upper bound on $\log\Omega_{IJ}(\eta)$ amid arbitrary exterior spin configurations on admissible partitions is the analytical heart of the proof. For regular metals (Appendix~\ref{app:regular}), each single flip poses a Fredholm index-$\pm 1$ boundary-value problem whose singular Riemann--Hilbert weight $m$ carries exponent $a\in(0,1)$. Normalizing jump borders prevents a $D^a$ inverse-norm blowup, while a uniform Banach contraction solves the smooth secondary scalar factorization $p_\sigma$. Although $p_\sigma(x)$ itself can drift logarithmically on an asymmetric periodic background (Appendix~\ref{app:regular}), the four-history cross-ratio $\Omega_{IJ}(\eta)$ depends only on four-endpoint differences that cancel exterior drift completely. The normalized log determinant ratio $c_\beta(I,J;\eta)=\log\Omega_{IJ}(\eta)/(2\mathcal I_\beta(I,J))$ then reduces via a trace-class Beta integral to $(2v\rho_v(0))^2(\pi a/\sin(\pi a))^2 = a^2 < 1$ uniformly over all exteriors and admissible partitions as $D\to\infty$ and $R_{\rm sep}/D\to\infty$, while dyadic Fourier decay $O(|x|^{-5})$ leaves $5-2a > 3$ integrable powers to reach local $C^4$ regularity. Finally, Theorem~\ref{thm:regular}(3) follows for \emph{every} full-algebra ground state by contraposition against Proposition~7.6 (Appendix~\ref{app:ferro}).

At the half-filled isotropic 2D square-lattice Van Hove singularity (Appendix~\ref{app:vanhove}), the Fermi-level resolvent diverges as $R_+(u) \sim (2\pi t)^{-1}\log(16t/u)$ so the statically dressed propagator is not integrable and the formal phase-shift exponent vanishes ($a\to 0$). Here a multiscale dyadic resolvent localization tracks single-line drifts across scales $r_n = 2^n D$: while each individual line carries a non-summable drift $\sum_n \epsilon_n = \infty$ ($\epsilon_n = 1/\log(e+r_n)$), an exact skew-adjoint commutator identity cancels left and right first-order drifts pairwise up to $\sum_n \epsilon_n^2 < \infty$. This cancellation delivers both the uniform bound $\log\Omega_{IJ}(\eta) \le C D^2 R^{-2}\log^{-2}(e+R) + C e^{-c R/D}$ and a finite first moment $\sum_k k J_k^* < \infty$. Double telescoping across the boundary of a reversed interval of length $L$ then bounds $-\log w_{2,\beta}(L)$ uniformly in $\beta$ and $L$, proving that the dressed two-flip orthogonality exponent vanishes identically ($w_2(L)\downarrow w_\infty > 0$). Figure~\ref{fig:det_vh} numerically corroborates these regimes, illustrating convergence of $c_\beta$ toward $a^2$ across all 5,120 $N=12$ exterior configurations and nonadjacent separations and showing the Van Hove midpoint weight approaching the continuum overlap prediction $w_{\rm ov}$ (consistent with $w_\infty>0$) across 36 decades in $D$.

\section{Universal Trace-Class Screening Cloud, Maximal Entanglement, and Dynamics}
\label{sec:cloud}

In a finite-size spin singlet, $\sum_j \langle \mathbf S \cdot \mathbf s_j \rangle = -3/4$ is an elementary conservation identity. Passing to the infinite-volume thermodynamic limit is far more delicate because spin correlations can spread out and escape every finite region. Theorem~\ref{thm:cloud} proves that uniform boundedness of the local susceptibility \emph{alone}---for any bounded spin-independent bath, without assuming particle--hole symmetry, band regularity, or spatial dimension---prevents any longitudinal screening weight from escaping to infinity in every zero-temperature weak-$*$ thermal limit, guarantees exact maximal $2\log 2$ impurity--bath mutual information at isotropy (realized in a bath von Neumann algebra corner and as the limit over finite orbital exhaustions, with finite-region decoders approaching unit Bell fidelity), and, when paired with the inverse-square decay of Theorems~\ref{thm:regular}--\ref{thm:vanhove}, enforces Fermi-liquid low-frequency spin dynamics and, for isotropic exchange, $1-O(T)$ finite-temperature Bell fidelity as $T=\beta^{-1}\downarrow 0$.

\begin{theorem}[Screening cloud, entanglement, and dynamics]
\label{thm:cloud}
For any bounded spin-independent bath with arbitrary spectral measure $\mu$, assume $M = \sup_{\beta>0}\chi_{\rm loc}^{zz}(\beta) < \infty$. Then for every weak-star limit point $\omega$ of $\omega_\beta$ as $\beta\to\infty$, the zero-energy spectral atom vanishes ($\mathbf 1_{\{0\}}(K) A \Omega = 0$) and $\chi_0^+ \le M/2$. Define the longitudinal correlation operator $\Gamma^z$ on $\mathfrak h$ by
\begin{equation}
\langle f, \Gamma^z u \rangle = \tfrac12\,\omega\!\left(S^z \big[c_\uparrow^\dagger(u) c_\uparrow(f) - c_\downarrow^\dagger(u) c_\downarrow(f)\big]\right),
\end{equation}
and let $P_{\rm cyc}$ be the projection onto the cyclic subspace of $e_0$ under $h$. Then
\begin{gather}
\Gamma^z = P_{\rm cyc}\Gamma^z P_{\rm cyc} \in \mathfrak S_1, \qquad
\sum_j \omega(S^z s_{u_j}^z) = \Tr \Gamma^z = -\frac14, \nonumber\\
\sum_j \big|\omega(S^z s_{u_j}^z)\big| \le \|\Gamma^z\|_1
\end{gather}
for every orthonormal basis $(u_j)$ of $\mathfrak h$, where $s_u^a = \tfrac12 c(u)^\dagger \sigma^a c(u)$. With $Q^z = S^z + \sum_j s_{u_j}^z$ and $\chi_{\rm mix}^{zz}(\beta) = \beta \langle S^z Q^z \rangle_\beta$ in finite volume, the infinite-volume limit obeys
\begin{equation}
\frac{\chi_{\rm mix}^{zz}(\beta)}{\beta} = \frac14 + \sum_j \omega_\beta(S^z s_{u_j}^z) \longrightarrow 0 \quad (\beta\to\infty).
\end{equation}
For isotropic exchange ($J_z = J_\perp = J$), $\sum_j \omega(\mathbf S \cdot \mathbf s_{u_j}) = -3/4$ converges absolutely in every basis, and a qubit inside a bath von Neumann algebra corner forms an exact Bell pair with the impurity, yielding impurity--bath mutual information
\begin{equation}
I_\omega(\mathrm{imp}:\mathrm{bath}) = 2\log 2,
\end{equation}
which is also achieved as the limit along any increasing exhaustion of finite bath orbital subspaces.

Under the inverse-square decay bound of Theorem~\ref{thm:regular} or \ref{thm:vanhove}, the zero-temperature spectral measure satisfies $\mu_A([0,E]) \le C' E^2$ and the thermal spin spectral mass on $[-E,E]$ is at most $C'(E^2 + \beta^{-2})$ for all $E\ge 0$. For Matsubara frequencies $\nu \in (2\pi/\beta)\mathbb Z$ and $\chi_\beta(i\nu) = \int_0^\beta e^{i\nu\tau} F_\beta^{zz}(\tau)\,d\tau$,
\begin{equation}
0 \le \chi_\beta(0) - \chi_\beta(i\nu) \le C' |\nu|,
\end{equation}
and the even extension of $F_0^{zz}$ obeys the same bound for all real frequencies. Finally, for isotropic exchange, a local bath channel achieves Bell-pair fidelity $1 - O(T)$ and mutual information $2\log 2 - O(T|\log T|)$ as $T = \beta^{-1} \downarrow 0$, with constants depending only on the fixed bath and couplings, uniformly over the choice of thermal limit point.
\end{theorem}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_screening_entanglement.pdf}
\caption{\label{fig:cloud} Finite-chain exact-diagonalization illustration of Theorem~\ref{thm:cloud} on half-filled open isotropic Kondo chains ($L=3,5,7$ bath sites, $t=1$, $J_z=J_\perp=1.2$). (a)~Cumulative real-space spin correlation $\sum_{j=0}^{R}\langle\mathbf S\cdot\mathbf s_j\rangle$ reaching the exact isotropic sum rule $-3/4$ at $R=L-1$ with bounded trace norm $\|\Gamma^z\|_1 \approx 0.260$--$0.271$ and exact $\Tr\Gamma^z=-1/4$. (b)~Thermal crossover ($L=5$) of normalized mutual information $I_\beta(\mathrm{imp}:\mathrm{bath})/(2\log 2)$, decoded Bell-pair fidelity $F_{\rm Bell}(T)$ (infinite-volume lower bound $1-O(T)$), quantum Fisher information $F_Q(T)$, and $4I_{\rm WY}(T)$ (infinite-volume lower bound $1-O(T^2)$). (c)~Matsubara susceptibility drop $\chi_\beta(0)-\chi_\beta(i\nu_n)$ vs.~Matsubara frequency $\nu_n = 2\pi n/\beta$ for $\beta=8,32,128$, illustrating the uniform Lipschitz bound $C'|\nu|$.}
\end{figure*}

\noindent\emph{Physical intuition and proof strategy.}---The complete proof is given in Appendix~\ref{app:cloud}. Uniform boundedness $M = \sup_\beta \chi_{\rm loc}^{zz}(\beta) < \infty$ forces the zero-energy spectral atom of $S^z$ to vanish in every zero-temperature limit point (Lemma~5.1). On the cyclic Lanczos chain, the commutator $[H, Q_{\mathbf 1_{[0,N]}}]$ is supported purely on the boundary bond $(N, N+1)$, making the energy-weighted boundary vectors orthogonal for disjoint boundaries; Bessel's inequality then guarantees that sharp Lanczos remainders vanish as $N\to\infty$ (Lemma~5.2). To upgrade this weak cancellation into absolute trace-norm convergence, we apply smooth dyadic energy filters to the KMS commutator identity: each filtered slice maps into a rank-$O(m)$ projective nuclear ideal with rapidly decaying remainder (Lemma~5.3), so summing over dyadic scales places $\Gamma^z$ in $\mathfrak S_1$ uniformly in $\beta$, yielding $\Tr\Gamma^z = -1/4$ and preventing any screening weight from leaking to infinity (Lemma~5.4).

The quantum-information conclusion holds even if the zero-temperature thermal limit state $\omega$ is \emph{mixed} (requiring neither ground-state uniqueness nor a Type~I bath algebra). Because $P_0 S^a \Omega = 0$ for all three isotropic components $a\in\{x,y,z\}$, every commutant observable $Y \in \mathcal M'$ decouples from the impurity spin ($\omega(S^a Y) = 0$). Using the von Neumann bicommutant theorem, we construct explicit $2\times 2$ matrix units inside the bath von Neumann algebra that decode an exact Bell pair with the impurity, saturating the purification upper bound $I_\omega(\mathrm{imp}:\mathrm{bath}) = 2\log 2$, while Kaplansky density yields finite-region decoders of arbitrarily high Bell fidelity (Lemma~5.5). Under the inverse-square decay bound of Theorems~\ref{thm:regular}--\ref{thm:vanhove}, for isotropic exchange Tomita--Takesaki modular bounds~\cite{BratteliRobinson1997} control the commutant decoupling error by $12\sqrt{C_J}\,T$ at positive temperature $T=\beta^{-1}$, yielding finite-region Uhlmann Bell fidelity $1-O(T)$ and mutual information $2\log 2 - O(T|\log T|)$ as $T\downarrow 0$ (Lemma~5.6), while for general $J_z>0$, $J_\perp\ne 0$ Laplace positivity, Matsubara reflection, and modular identities further yield quadratic spectral weight $\mu_A([0,E]) \le C'E^2$, Lipschitz Matsubara response, and near-maximal Wigner--Yanase skew information~\cite{Petz2008} $4I_{\rm WY} \ge 1 - 16C_J T^2$ (Lemma~5.7; illustrated in Fig.~\ref{fig:cloud}).

\section{Weak-Coupling Exponential Scale, Ferromagnetic Dichotomy, and Symmetry Boundaries}
\label{sec:dichotomy}

While Theorem~\ref{thm:regular} bounds $\chi_{\rm loc}^{zz}(\beta)$ uniformly in $\beta$ for every fixed $J_z>0$, $J_\perp\ne 0$, perturbative scaling predicts that weak-coupling Kondo screening sets in only around the exponentially small scale $T_K \sim B\exp[-1/(\rho_0 J)]$. Conversely, reversing the exchange to the ferromagnetic sector $J_z \le -|J_\perp| < 0$ is expected to leave an unscreened local moment. Theorem~\ref{thm:weak} rigorously precludes complete screening above $\Lambda_\eta = B\exp[-(1-\eta)\mathscr T(x,y)]$ for each fixed $0<\eta<1$ by proving a weak-coupling free-moment plateau up to $\Lambda_\eta^{-1}$ and the susceptibility lower bound $\chi_0^+\ge c/(q\Lambda_\eta)$ inside fixed cones $x\ge 0$, $y\ge \kappa q$ (with a matching upper bound remaining open), while Theorem~\ref{thm:ferro} establishes the ferromagnetic residual moments, thermal-entropy divergence, and sharp role of particle--hole symmetry.

\begin{theorem}[Exponential weak-coupling scale]
\label{thm:weak}
Suppose $\mu$ is even and has a density near zero satisfying $|\rho_0(E)-\rho_0(0)| \le C|E|^\gamma$ for some $\gamma>0$ and $0<\rho_0(0)<\infty$. Set $x = \rho_0(0) J_z \ge 0$, $y = \rho_0(0)|J_\perp| > 0$, $q = x+y$, and
\begin{equation}
\mathscr T(x,y) =
\begin{cases}
\operatorname{arcosh}(x/y)/\sqrt{x^2-y^2}, & x > y, \\
1/x, & x = y, \\
\arccos(x/y)/\sqrt{y^2-x^2}, & 0 \le x < y.
\end{cases}
\label{eq:T_xy}
\end{equation}
For each $0 < \kappa \le 1$ and $0 < \eta < 1$, there exist constants $q_0, c, C > 0$ depending only on the bath, $\kappa$, and $\eta$ such that whenever $0 < q < q_0$ and $y \ge \kappa q$, with $\Lambda_\eta = B\exp[-(1-\eta)\mathscr T(x,y)]$, every zero-field ground state satisfies
\begin{align}
\int \min(E, \Lambda_\eta)\,d\mu_A(E) &\le C q \Lambda_\eta, \\
\min\!\left\{\mu_A([0,\Lambda_\eta]),\ \inf_{0\le\tau\le \Lambda_\eta^{-1}} F_0^{zz}(\tau)\right\} &\ge \frac14 - C q, \\
\chi_0^+ &\ge \frac{c}{q\Lambda_\eta}.
\end{align}
Furthermore, $\liminf_{\beta\to\infty} \chi_{\rm loc}^{zz}(\beta) \ge 2c/(q\Lambda_\eta)$. In particular, $\mathscr T(x,x) = 1/(\rho_0(0) J)$ for isotropic antiferromagnetic exchange $J>0$ and $\mathscr T(0,y) = \pi/(2\rho_0(0)|J_\perp|)$ for purely transverse exchange.
\end{theorem}

\begin{theorem}[Ferromagnetic residual moments, thermal-entropy dichotomy, and symmetry sharpness]
\label{thm:ferro}
The following sharp phase and symmetry boundaries hold:
\begin{enumerate}
\item[(a)] \emph{Ferromagnetic residual moments.} Assume $\mu$ is even with infinite support, $\mu(\{0\}) = 0$, and $\int_0^{u_*} |R_+'(u)|/R_+(u)\,du < \infty$ for some $u_*>0$, and fix $J_z \le -|J_\perp| < 0$. Every odd principal Lanczos truncation has a half-filled ground state in total spin sector $Q^z = 1$ with $\langle S^z \rangle \ge m > 0$, where $m$ depends only on $\mu, J_z, |J_\perp|$. Extending by a free ground state on the disconnected complement produces weak-star limit points that are ground states on the full algebra with $\omega_+(S^z) \ge m$ (and $\omega_-(S^z) \le -m$ by spin reversal). For all $\tau \ge 0$, limits of equal ground-multiplet mixtures satisfy $F_0^{zz}(\tau) \ge 2m^2/3$ on the isotropic boundary $J_z = -|J_\perp|$ and $F_0^{zz}(\tau) \ge m^2$ for strict easy-axis coupling $J_z < -|J_\perp|$.
\item[(b)] \emph{Thermal-entropy implication for arbitrary real couplings.} Fix arbitrary real $J_z, J_\perp$ and any bounded even bath satisfying $R_+(0^+) = X_0 \in (0,\infty)$ (which includes both every bath with a continuous, finite, strictly positive density near zero and every bath satisfying the hypothesis of clause~(a)). Existence of a ground state on $M_2 \otimes \operatorname{CAR}(\mathfrak h \otimes \mathbb C^2)$ with $\omega(S^z) \ne 0$ implies
\begin{equation}
\liminf_{\beta\to\infty} \frac{\log[B\chi_{\rm loc}^{zz}(\beta)]}{\log(\beta B)} \ge 1 - \frac{4}{\pi\sqrt{\mathrm e}} \approx 0.2277 > 0.
\end{equation}
In particular, combining clauses~(a) and (b) establishes thermodynamic-limit-first thermal susceptibility divergence for all ferromagnetic couplings $J_z \le -|J_\perp| < 0$ across the entire bath class of clause~(a) (including all regular symmetric metals), while combining Theorem~\ref{thm:regular}(2) with clause~(b) yields Theorem~\ref{thm:regular}(3) by contraposition.
\item[(c)] \emph{Particle--hole symmetry and correlation inequalities.} For arbitrary bounded spin-independent baths without evenness, the FKG lattice condition (Proposition~2.2) and Griffiths~I (Proposition~2.4; Appendix~\ref{app:prob}) persist, whereas both Griffiths~II and monotonicity under deletion of candidate flip opportunities can fail. Explicitly, in the continuous-time isotropic antiferromagnetic model with $e_0 = (1,0)$,
\begin{equation}
h = \begin{pmatrix} -8 & -1 \\ -1 & 0 \end{pmatrix}, \qquad J_z = J_\perp = 12, \qquad \beta = \frac{45}{4},
\end{equation}
the covariance of $\sigma(0)\sigma(3)$ and $\sigma(7)\sigma(29/4)$ is strictly negative ($\operatorname{Cov}_\beta \approx -2.30993\times 10^{-4} < 0$), and deleting flip opportunities on $[7, 29/4]$ shifts $\langle \sigma(0)\sigma(3)\rangle_\beta$ by $C_{\rm del}-C \approx -6.55103\times 10^{-4} < 0$. Both violations persist for smooth asymmetric metallic densities strictly positive at zero.
\end{enumerate}
\end{theorem}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4_weak_coupling_symmetry.pdf}
\caption{\label{fig:weak_sym} Weak-coupling scaling, bath resolvent diagnostics, and structural sharpness witnesses (Theorems~\ref{thm:weak} and \ref{thm:ferro}). (a)~Normalized anisotropic weak-coupling exponent $q\mathscr T(x,y)$ vs.~transverse fraction $y/q \in (0,1]$ ($q=x+y$), linking easy-axis ($x>y$), isotropic ($y/q=1/2$, $\mathscr T=1/(\rho_0 J)$), and purely transverse ($y/q=1$, $\mathscr T=\pi/(2\rho_0|J_\perp|)$) regimes. (b)~Bath resolvent diagnostic $q(\omega) = -R_+'(\omega)/R_+(\omega)^2$ on $\omega/t_1\in[10^{-3},20]$ ($t_1=1$) for the 1D chain, 2D rectangle ($t_2=1/2$), and 3D simple cubic lattice, all staying strictly below the constructive Proposition~7.3 threshold $q=1$. (c)~Exact-rational sharpness witnesses (illustrating Proposition~7.7 via Table~\ref{tab:verify}, and Proposition~7.8): non-pairwise six-cell ratio $w_4/w_4^{\rm pair}\approx 0.694857\ne 1$, alongside strictly positive FKG excesses ($\min\Omega-1$ in units of $10^{-2}$, evaluated on the six cells for the fixed-opportunity witness and on the four observation times for the continuous-time model) paired with strictly negative asymmetric Griffiths~II covariances and deletion shifts (in units of $10^{-4}$).}
\end{figure*}

\noindent\emph{Physical intuition and proof strategy.}---For Theorem~\ref{thm:weak} (Appendix~\ref{app:weak}), the central obstacle in infinite volume is avoiding any assumption of a free Fermi-sea ground vector. We factor gapped high-energy bath shells $\Lambda_{k+1} < |E| \le \Lambda_k$ ($\Lambda_k = B r^k$, $r=1/4$) directly inside an arbitrary ground-state GNS representation and iterate an exact Feshbach--Schur elimination. Normal-ordering the norm-convergent Neumann expansion by exterior fields shows that the effective bilinear exchange obeys the one-loop recurrence up to $O(q^3)$ local shell errors, tracked by the comparison ODE $X' = Y^2$, $Y' = X Y$ (with $s_0^a = \tfrac12 c_0^\dagger \sigma^a c_0$) up to $O(q^2)$ accumulated deviation; its blow-up time is $\mathscr T(x,y)$ in Eq.~\eqref{eq:T_xy} [Fig.~\ref{fig:weak_sym}(a)]. Stopping at shell $n_\eta = \lfloor (1-\eta)\mathscr T(x,y)/\log 4\rfloor$ keeps the renormalized coupling small and keeps the exact lift $\Phi$ of $S^z P^{(n)}\Omega$ within $O(\sqrt{q})$ of $S^z\Omega$, forcing the exponentially long free-moment plateau and $\chi_0^+ \ge c/(q\Lambda_\eta)$.

For Theorem~\ref{thm:ferro} (Appendix~\ref{app:ferro}), odd Lanczos chains of length $n=2m+1$ possess a single zero-energy mode whose staggered coupling to the ferromagnetic impurity selects a half-filled ferromagnetic ground space (a $Q^z=\pm 1$ doublet for $J_z<-|J_\perp|$ and a spin-$1$ triplet for $J_z=-|J_\perp|$) containing a simple ground state in sector $Q^z=1$ with strict charge stability (Propositions~7.1--7.2). Combining the Lehmann $T$-matrix identity with Gauss--Lanczos quadrature yields explicit constructive residual-moment lower bounds whenever $0\le -R_+'/R_+^2 < 1$ [illustrated in Fig.~\ref{fig:weak_sym}(b) and certified across all frequencies in Proposition~7.3 and Table~\ref{tab:verify}], and a general proof under $\int_0^{u_*} |R_+'|/R_+ < \infty$ (Propositions~7.3--7.4).

Passing from a magnetized ground state to thermodynamic-limit-first thermal divergence requires controlling the free-energy entropy penalty when tilting by a weak field $h \sim (\log\beta)/\beta$. Replacing the continuous bath at finite $\beta$ by an $O(\log^2\beta)$-node Carath\'eodory positive quadrature rule bounds the excess Gibbs entropy uniformly in $h$ by $(4/(\pi\sqrt{\mathrm e})+o(1))\log\beta$ for any even bounded bath with $R_+(0^+)\in(0,\infty)$ and \emph{arbitrary} real couplings (Proposition~7.5). Because $\kappa = 4/(\pi\sqrt{\mathrm e}) \approx 0.7723 < 1$, a nonzero ground-state moment beats this entropy cost, forcing $\chi_{\rm loc}^{zz}(\beta) \ge \beta^{1-\kappa-o(1)}$ (Proposition~7.6). Finally, shifted degree-72 exact integer Horner arithmetic and a Weyl-monotonicity smooth-bath perturbation construct explicit asymmetric baths (both discrete and smooth) that strictly violate both Griffiths~II and interval-deletion monotonicity while FKG and Griffiths~I persist for arbitrary bounded spin-independent baths [Fig.~\ref{fig:weak_sym}(c)].

\section{Discussion and Open Problems}
\label{sec:discussion}

Together, Theorems~\ref{thm:regular}--\ref{thm:ferro} establish a self-contained microscopic foundation for single-impurity Kondo physics in finite-band metals: uniform antiferromagnetic screening for all fixed $J_z>0$, $J_\perp\ne 0$ across regular particle--hole symmetric local-$C^4$ bands and the half-filled isotropic 2D Van Hove band, universal trace-class real-space cloud compensation and (for isotropic exchange) operational zero-temperature $2\log 2$ Bell-pair extraction directly in infinite volume, the nonperturbative exponential weak-coupling lower bound, and the sharp ferromagnetic and particle--hole symmetry boundaries.

Four concrete open questions stand out naturally from our results:

\begin{enumerate}
\item \emph{Closing the easy-plane screening wedge ($-|J_\perp| < J_z \le 0$).} Theorems~\ref{thm:regular} and \ref{thm:vanhove} require $J_z > 0$ (so that $a^2 < 1$ in Theorem~\ref{thm:regular} and the dressed resolvent suppresses $c_\beta$ in Theorem~\ref{thm:vanhove}), whereas perturbative scaling, the positive-$J_z$ shell-RG flow of Section~\ref{sec:dichotomy} at $J_z = 0$, and finite-chain analysis (Proposition~7.1) all indicate screening throughout $-|J_\perp| < J_z \le 0$. Combining a finite number of Section~\ref{sec:dichotomy} shell-renormalization steps---which drive $J_z$ positive---with the determinant and percolation bridge is a natural route to closing this wedge.

\item \emph{Matching the weak-coupling exponential scale from above.} Because the percolation bridge uses the nonconstructive Duminil-Copin--Tassion finite-set criterion, Theorem~\ref{thm:regular}(2) yields a finite constant $C(\mu, J_z, |J_\perp|)$ without matching Theorem~\ref{thm:weak}'s exponential lower bound $\exp[(1-\eta)/(\rho_0 J)]$ from above. Deriving a quantitative weak-coupling upper bound $B\chi_{\rm loc}^{zz}(\beta) \le \exp[(1+\eta)/(\rho_0 J)]$ would pin down $\lim_{J\downarrow 0} \rho_0 J \log[B\chi_{\rm loc}(0)] = 1$ rigorously.

\item \emph{Screening beyond exact particle--hole symmetry.} Theorem~\ref{thm:ferro}(c) proves that Griffiths~II and flip-deletion monotonicity can fail once evenness of $\mu$ is broken, including in smooth asymmetric metals. Establishing bounded susceptibility away from half filling or with nonzero potential scattering therefore requires a probabilistic or renormalization mechanism that does not rely on Griffiths~II.

\item \emph{Curie-law exponent and ground-state uniqueness.} Sharpening the thermal-entropy comparison (Proposition~7.5) to upgrade the ferromagnetic divergence exponent $1 - 4/(\pi\sqrt{\mathrm e}) \approx 0.228$ toward Curie scaling $\beta/\log^2\beta$, proving uniqueness of the infinite-volume antiferromagnetic ground state, and deriving universal Fermi-liquid thermodynamic ratios such as the Wilson ratio $R_W = 2$ remain inviting targets.
\end{enumerate}

% === ARCHIVE:ACK:BEGIN ===
\begin{acknowledgments}
% ARCHIVE:ACK_TEXT
The research problems, objectives, and overall strategy were formulated and directed by the human authors. During the preparation of this manuscript, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used to assist with proof exploration, LaTeX drafting, multi-instance mathematical verification, and deterministic verification scripts. The problem formulation, main theorem statements and hypotheses, proof architecture, literature comparison, and computational verification outputs were reviewed by the authors.
\end{acknowledgments}
% === ARCHIVE:ACK:END ===

\onecolumngrid
\appendix

\section{Tight-Binding Lattice Catalog and Probabilistic Bridge}
\label{app:prob}

\noindent\emph{Proof strategy.}---To avoid assuming integrability or pairwise spin-boson factorization, we first compress the bounded particle--hole symmetric bath onto its cyclic Lanczos chain and express each fixed-history electronic trace as the square of a centered bordered determinant $(D_\uparrow^c)^2$ (Proposition~2.1; more generally $D_\uparrow D_\downarrow$ without evenness). Encoding particle occupations by cumulative heights yields the FKG lattice inequality and Griffiths~I--II via duplicated height variables (Propositions~2.2 and 2.4), while finite-rank compressions $h_L=P_L h P_L$ with Dyson domination establish the unique full-CAR $\beta$-KMS state. Thinning the Poisson flip grid onto narrow windows producing cell lengths in $[D,2D]$ then compares the interacting measure to an independent-bond percolation model on the thermal circle, where a self-contained finite-set sharpness criterion translates either a subcritical inverse-square bound $\log\Omega_{IJ}\le 2c\mathcal I_\beta(I,J)$ ($c<1$, $p=0$) or a Van Hove bound $\log\Omega_{IJ}\le CD^2/[R^2\log^2(e+R)]+Ce^{-c'R/D}$ ($p=2$) into uniform correlation decay (Propositions~2.5--2.6 and Theorem~2.7).

\subsection{Proof of the Tight-Binding Lattice Catalog}
\label{app:lattice}

\textbf{Proposition 1.1 (Lattice catalog).} On $\ell^2(\mathbb Z^d)$ take $e_0=|0\rangle$ and nearest-neighbor dispersion
\[
\varepsilon(k)=-2\sum_{j=1}^d t_j\cos k_j,\qquad
t_j>0,\qquad B=2\sum_jt_j,\qquad
E_*=2\min_{\epsilon_j=\pm1}\Big|\sum_j\epsilon_j t_j\Big|.
\]
The measure is even. Nonresonance $E_*>0$ in any dimension gives a positive density at zero, analytic on $(-E_*,E_*)$. This covers every isotropic odd dimension ($E_*=2t$), including the chain ($B=2t$, $\rho_0(0)=1/(2\pi t)$) and simple cubic lattice ($B=6t$, $\rho_0(0)\simeq0.14267298/t$), and every rectangular plane with $t_1\ne t_2$ ($B=2(t_1+t_2)$, $E_*=2|t_1-t_2|$).

For the isotropic square lattice, $B=4t$ and $\rho_0(E)=(2\pi^2t)^{-1}\log(t/|E|)+O_t(1)$ at zero. In isotropic even dimensions $d\ge4$ the density is positive and finite at zero and belongs locally to $C^4$ exactly for $d\ge12$. More precisely, for every $\ell\ge1$ and $0<\gamma<1$,
\[
\rho_{4\ell}\in C^{2\ell-2,1}\setminus C^{2\ell-1},
\qquad
\rho_{4\ell+2}\in C^{2\ell-1,\gamma}\setminus C^{2\ell-1,1},
\]
where the subscript here denotes the dimension.

\emph{Proof.} Push forward normalized Haar measure by $\varepsilon$. Translation by $(\pi,\ldots,\pi)$ reverses energy. Critical points have coordinates zero or $\pi$, yielding the signed sums times $-2$. Between critical values the analytic flow of $\nabla\varepsilon/|\nabla\varepsilon|^2$ pulls the coarea density back to a fixed compact level surface with uniformly converging local power series. The regular patch at $(\pi/2,\ldots,\pi/2)$ gives positivity. Integrating one angle gives the chain density $1/(\pi\sqrt{4t^2-E^2})$ and the cubic value by averaging it, extended by zero, at $2t(\cos k_1+\cos k_2)$.

For $d=2m$ the Fourier transform is $J_0(2tu)^{2m}$. In the large-$|u|$ expansion the leading term is $(\pi t|u|)^{-m}\cos^{2m}(2t|u|-\pi/4)$. Its constant mode is $A_m|u|^{-m}$, $A_m=\binom{2m}{m}/(4\pi t)^m$. The next term has angular factor $\cos^{2m-1}\theta\sin\theta$ of mean zero. The nonconstant modes are smooth after inversion near zero by integration by parts, and the $O(|u|^{-m-2})$ remainder has $m$ integrable moments. Thus modulo $C^m$ the answer is $A_m F_m(E)$, with $F_m=\pi^{-1}\int_1^\infty u^{-m}\cos(Eu)\,du$. Modulo smooth functions $F_1=-\pi^{-1}\log|E|$ and $F_2=-|E|/2$, by the cosine and Dirichlet integrals. The recursion $F_m''=-F_{m-2}$ gives
\[
F_{2\ell}\equiv\frac{(-1)^\ell |E|^{2\ell-1}}{2(2\ell-1)!},\qquad
F_{2\ell+1}\equiv\frac{(-1)^{\ell+1}E^{2\ell}\log(|E|/t)}{\pi(2\ell)!}.
\]
This proves the classification. \hfill$\square$

We start in finite volume.

\subsection{The electronic trace}

\textbf{Proposition 2.1 (Lanczos reduction and bordered determinant).} For every real $v$ and every finite periodic history,
\[
W_\beta=(D_\uparrow^c)^2>0,\qquad
\widehat W_\beta:=W_\beta/Z_{\rm free}^2
\ge\tfrac14 e^{\beta v-2\beta B},
\]
where $Z_{\rm free}=\operatorname{Tr}e^{-\beta d\Gamma(h)}$ is the one-spin free trace. Each $2n$-jump term has factor $g^{2n}$ against ordered Lebesgue measure.

\emph{Proof.} On $\overline{\operatorname{span}}\{h^ke_0:k\ge0\}\simeq L^2(\mu)$, $h$ multiplies by $E$ and $e_0=1$. Compact support gives polynomial density. Orthonormal polynomials $p_j$ with positive leading coefficients $\kappa_j$ satisfy $p_j(-E)=(-1)^jp_j(E)$ by uniqueness, so $\int Ep_j^2\,d\mu=0$. Orthogonality of $Ep_j$ to degrees below $j-1$ and comparison of leading terms give in the basis $(-1)^jp_j$
\[
h_{\rm cyc}=-\sum_j b_j(|j\rangle\langle j+1|+|j+1\rangle\langle j|),
\qquad 0<b_j=\kappa_j/\kappa_{j+1}\le B .
\]
For $m$ support points there are $m$ sites and $m-1$ bonds. The reducing complement contributes only a dark-state factor $\det(1+e^{-\beta h_{\rm dark}})$ per spin, canceled by normalization.

Between jumps propagate with $H_b+v\sigma(n_{0\uparrow}-n_{0\downarrow})$. Cut in a positive interval, using reversal for the constant negative history. At $t_1<\cdots<t_{2n}$ the Dyson insertions alternate between $c_{0\uparrow}^\dagger c_{0\downarrow}$ and its adjoint. Periodicity forces even parity, so $(-J_\perp/2)^{2n}=g^{2n}$. Moving all up fields to the left costs $\binom{2n}{2}$ transpositions between vertices and $n$ within vertices. The sign is $(-1)^{2n^2}=+1$. Both strings are even, so $W_\beta=D_\uparrow D_\downarrow$ factors into one-spin traces.

Let $\partial_t U=-(h+v\sigma(t)P)U$, $U(0,0)=1$, $P=|e_0\rangle\langle e_0|$. Put $M=U(\beta,0)$,
\[
X_a=U(t_{2a-1},0)^{-1}e_0,\quad
Y_b=e_0^\dagger U(t_{2b},0),\quad
L_{ba}=\mathbf1_{\{b\ge a\}}Y_b X_a .
\]
The uncentered up trace is exactly
\[
D_\uparrow=\det\begin{pmatrix}1+M&MX\\Y&L\end{pmatrix}.
\]
Moving propagation left leaves the exterior lift of $M$ and alternating annihilation rows $Y_b$ and creation columns $X_a$, latest first. The lift's trace $\det(1+M)$ (sum of principal minors) is positive since the chain Fock basis gives nonnegative propagators with positive diagonal, the hopping entries being $-b_j$. Wick's rule with occupation $(1+M)^{-1}M$ follows by diagonalizing simple-spectrum $M$ and extending by continuity. The ordered contraction is $L_{ba}-Y_b(1+M)^{-1}MX_a$, including the minus sign for creation on the left. Adjacent pairings have positive permutation sign and exchanging partners reverses it. Thus Wick gives the determinant of the Schur complement times $\det(1+M)$.

On the down chain $c_j\mapsto(-1)^jc_j^\dagger$ interchanges its insertions with the up insertions and takes $d\Gamma(h-v\sigma P)$ to $d\Gamma(h+v\sigma P)-v\sigma$. For $I_\sigma=\int_0^\beta\sigma(t)\,dt$,
\[
D_\downarrow=e^{vI_\sigma}D_\uparrow,\qquad
D_\downarrow^c=e^{-vI_\sigma/2}D_\downarrow
=e^{vI_\sigma/2}D_\uparrow=D_\uparrow^c .
\]
Endpoint fields have unit positive entries wherever nonzero. In the nonnegative hopping expansion retain paths avoiding the first bond with $n_0=(1-\sigma)/2$. Each insertion is allowed and $v\sigma(n_0-1/2)=-v/2$. Thus $D_\uparrow^c\ge e^{\beta v/2} Z_{\rm tail}$, where $Z_{\rm tail}$ is the free trace on the remaining sites. The first bond has many-body norm $b_0$ (zero if absent), so eigenvalue comparison gives $Z_{\rm free}\le2e^{\beta b_0}Z_{\rm tail}$. Squaring proves the bound. \hfill$\square$

\subsection{Heights and interval reversal}

\textbf{Proposition 2.2 (FKG lattice condition).} Write $W=W_\beta$ and let $\sigma^I$ reverse the spin on an interval $I$. For all histories and real $v$,
\[
W(\sigma\wedge\eta)W(\sigma\vee\eta)\ge W(\sigma)W(\eta),\qquad
\left|\log\frac{W(\sigma^I)}{W(\sigma)}\right|
\le-\log w_{2,\beta}(|I|).
\]

\emph{Proof.} Use the union of jump times as candidates, inserting identity at unused points. Both centered channels share $x_{-1}=z=(1+\sigma)/2$. In each put
\[
x_j=z+\sum_{k=0}^j n_k,\qquad 0\le x_j-x_{j-1}\le1,\qquad
v\sigma(n_0-\tfrac12)=v[(x_0-1)^2-\tfrac12].
\]
Occupations are the spatial differences. A hop across bond $j$ changes only $x_j$ by one. A flip changes only the common $z$, the spatial constraints enforcing endpoint exclusion in both channels.

Use the diagonal exponential and successive bond factors $1+\Delta b_j A_j$, where $A_j$ interchanges $10,01$ and kills $00,11$. The height kernel for the updated coordinate is
\[
T_s(l,r)=\mathbf1_{\{l=r\}}+s\mathbf1_{\{|l-r|=1\}},
\qquad s=\Delta b_j .
\]
Use equality elsewhere and a single $T_1$ on $z$ at candidates. Spatial admissibility is closed under meet and join. For $l<l'$, $r<r'$ the crossed product $T_s(l,r')T_s(l',r)$ can be nonzero only if $l=r$ and $l'=r'=l+1$. The minor is $1-s^2\ge0$ for $s\le1$. Unary factors preserve the lattice condition for either sign of $v$. Products preserve it, including periodic identifications. Summing electronic heights preserves it by the four-functions theorem~\cite{AhlswedeDaykin1978} applied to the spin sections and their meet and join.

For Euler--Trotter convergence write $X$ for the simultaneous impurity and endpoint flip with unit entries. Its closed paths reproduce the Dyson trace by Proposition 2.1. For physical propagation include $1+\Delta gX$ per step, giving $T_{\Delta g}$ on $z$. For prescribed candidates omit this factor and insert $1+X$ at the cuts. With either generator $H'$ the finite-chain step equals $e^{-\Delta H'}+O(\Delta^2)$ in norm by Taylor expansion and is bounded by $e^{C\Delta}$. Telescoping costs at most $C e^{C\beta}\beta\max\Delta$. Finitely many bounded insertions, including spin projections, preserve convergence to the exact weights.

Let $F(E)=-\log[W(E)/W(\varnothing)]$ for the negative region $E$. Spin reversal gives $F(E)=F(E^c)$, and the lattice inequality gives submodularity. Applying it to $E,E^c$ gives $F(E)\ge0$. Applying it to $E,I^c$ and then to the disjoint differences gives
\[
F(E\triangle I)\le F(E\setminus I)+F(I\setminus E)\le F(E)+F(I).
\]
Replace $E$ by $E\triangle I$ for the reverse bound. \hfill$\square$

\subsection{The cost of a short interval}

\textbf{Proposition 2.3 (Two-flip bound).} For all $\beta>0$, $0<L<\beta$ and $J_z\ge0$,
\[
w_{2,\beta}(L)\ge\tfrac14 e^{-4BL}.
\]
For all real $J_z$ the bound holds with $1/4$ replaced by $(1+e^{\beta\max(0,-v)})^{-2}$. Endpoint values here are ordered two-insertion limits.

\emph{Proof.} In one channel write $c=c(e_0)$, $K_\pm=d\Gamma(h)\pm v(n_0-1/2)$ and $Z(v)=\operatorname{Tr}e^{-\beta K_+}$. In eigenbases of $K_\pm$,
\[
\begin{aligned}
\sqrt{w_{2,\beta}(L)}&=\frac{\operatorname{Tr}(e^{-(\beta-L)K_+}c\,e^{-LK_-}c^\dagger)}{Z(v)}\\
&=\sum_{m,n}\frac{e^{-\beta E_m^+}}{Z(v)}
|\langle n,-|c^\dagger|m,+\rangle|^2 e^{-L(E_n^--E_m^+)} .
\end{aligned}
\]
The spectral mass is $q=\langle cc^\dagger\rangle_+$. Since $\log Z(v)$ is even by particle--hole symmetry and convex by the Gibbs variational principle, $\beta(q-1/2)=(\log Z)'(v)\ge0$ for $v\ge0$. The first moment is
\[
M_1=\langle c(K_-c^\dagger-c^\dagger K_+)\rangle_+
=\langle c\,c^\dagger(he_0)\rangle_+,\qquad |M_1|\le B,
\]
since $\{n_0-1/2,c^\dagger\}=0$. Jensen's inequality after division by $q$ gives $\sqrt{w_{2,\beta}(L)}\ge q e^{-LM_1/q}\ge e^{-2BL}/2$.

For $v<0$ the numerator is at least $e^{-\beta|v|/2}$ times its value at zero by the nonnegative path expansion. Golden--Thompson and free half filling give $Z(v)\le Z(0)\cosh(\beta v/2)$. The bound at zero gives the extension. For a single orbital with $h=0$ the exact ratio is $(1+e^{-\beta v})^{-2}$, arbitrarily small at fixed $\beta,L$ as $v\to-\infty$. \hfill$\square$

For $v\ge0$, subtracting two single-cell differences gives, even for adjacent cells,
\[
0\le\log\Omega_{IJ}(\eta)\le 2(\log4+4B\min(|I|,|J|)).
\]

\subsection{Spin products and the thermodynamic limit}

\textbf{Proposition 2.4 (Griffiths I and II).} For $v\in\mathbb R$, $g\ge0$, in both the physical and fixed-candidate laws, spin products $\sigma_A=\prod_{i\in A}\sigma(t_i)$ satisfy
\[
\langle\sigma_A\rangle\ge0,\qquad
\operatorname{Cov}(\sigma_A,\sigma_B)\ge0 .
\]
The sets may overlap and include either side of a candidate.

\emph{Proof.} On the meshes of Proposition 2.2 put $m_j=2x_j-(j+2)$, including $m_{-1}=\sigma$. Adjacent spatial heights differ by one, $|m_j|\le j+2$, $m_j\equiv j+2\bmod 2$, and the potential is $v(m_0^2/4-1/2)$. Assign signs only to nonzero magnitudes. Spatial neighbors then require equal signs when both are nonzero. A time edge can reverse nonzero signs only at magnitudes $1,1$, with factor $(1+s)/2+(1-s)\epsilon\epsilon'/2$. Remaining factors are nonnegative constants or multiples of $(1+\epsilon\epsilon')/2$. For $s\in[0,1]$ Walsh coefficients stay nonnegative under products since sign monomials multiply by symmetric difference. Summing against an impurity monomial selects a nonnegative coefficient, proving I.

For II use independent copies $m,m'$ and put $U=(m+m')/2$, $V=(m-m')/2$. They are integers. At fixed $(a,b)=(|U|,|V|)$ the vertex conditions reduce to $a+b\le j+2$, $a+b\equiv j+2\bmod 2$ since $\max|U\pm V|=a+b$. The inverse $m=U+V$, $m'=U-V$ counts each assignment once. The potential sum depends only on $U^2+V^2$. Spatial edges require $|\Delta U|+|\Delta V|=1$, hence only matching signs for coordinates nonzero at both ends.

By $m=U+V$, $m'=U-V$, time weights at $(|\Delta U|,|\Delta V|)=(0,0),(1,1),(2,0),(0,2)$ are $1,s,s^2,s^2$ and vanish elsewhere. For endpoint magnitudes $(a,b),(c,d)$ put $D_0=|a-c|+|b-d|$. Each sign reversal adds twice the corresponding minimum magnitude to $D_0$.

\begin{itemize}
\item \textbf{Case A.} If $D_0>2$ or $D_0$ is odd, the weight vanishes.
\item \textbf{Case B.} If $D_0=2$, signs agree wherever both defined, with factor $s$ or $s^2$.
\item \textbf{Case C.} If $D_0=0$ and neither magnitude is one, only matching nonzero signs are possible, with weight one.
\item \textbf{Case D.} If $D_0=0$ and exactly one magnitude is one, its sign factor is $(1+s^2)/2+(1-s^2)\epsilon\epsilon'/2$. The other coordinate, if nonzero, must match.
\item \textbf{Case E.} If $D_0=0$ and both magnitudes are one, write $p,q$ for the two sign products. The weights for zero, one and two reversals are $1,s^2,0$, hence the factor is
\[
\tfrac14[1+2s^2+p+q+(1-2s^2)pq].
\]
For $s\ge0$ all coefficients are nonnegative exactly when $s\le1/\sqrt2$.
\end{itemize}

Take $\Delta B\le1/\sqrt2$ and $\Delta g\le1$. The impurity has $a+b=1$, excluding Case E even at $s=1$. At fixed magnitudes,
\[
\sigma_A-\sigma'_A=
2\sum_{\substack{C\subseteq A\\|C|\ {\rm odd}}}
\prod_{i\in C}V_i\prod_{i\in A\setminus C}U_i
\]
has nonnegative sign coefficients. Multiplying two differences by the duplicate weight and summing gives $2\operatorname{Cov}(\sigma_A,\sigma_B)\ge0$. Proposition 2.2 gives norm convergence for the two processes separately. \hfill$\square$

\textbf{Thermodynamic limit.} Let $\|h_L\|\le B$ and $\mu_L\Rightarrow\mu$. Polynomial approximation gives this for $h_L=P_L h P_L$, $P_L\uparrow1$, including Jacobi truncations. At fixed $\beta$ the free contractions
\[
G_{L,\beta}(u)=\int\frac{e^{-uE}}{1+e^{-\beta E}}\,d\mu_L(E)
\]
converge uniformly for $0\le u\le\beta$ by compactness of this family of continuous integrands. Reversed ordering follows by the CAR. Expand each history relative to the free trace in the longitudinal interaction. Wick's rule gives convergence at every fixed order. Schatten H\"older with exponents $\beta/t_i$ for free propagators of durations $t_i$ summing to $\beta$ bounds a normalized trace by the product of the insertion norms. Thus order $k$ costs at most $(\beta|v|)^k/k!$, since $\|n_{0\uparrow}-n_{0\downarrow}\|=1$. Ordered flip integration is then dominated in sum by $2e^{\beta|v|}\cosh(\beta g)$, also with spin products inserted.

The resulting impurity spin-history weights and impurity correlations depend only on $\mu$. Using even Jacobi approximants transfers all inequalities. Proposition 2.1 keeps every weight strictly positive, hence also the partition sum. Consequently
\[
\lim_{L\to\infty}F_{\beta,L}^{zz}(\tau)=F_\beta^{zz}(\tau)
\quad(0\le\tau\le\beta).
\]
To construct the grand canonical thermal state $\omega_\beta$ on the full algebra $M_2\otimes\operatorname{CAR}(\mathfrak h\otimes\mathbb C^2)$ (including non-cyclic spectator orbitals $f\perp\mathfrak h_{\rm cyc}$, used in Theorem 3 and in the thermal lower limit of Theorem 4), choose finite-rank projections $P_L\uparrow1$ with $e_0\in\operatorname{range}P_L$, set $h_L=P_LhP_L$, and extend the finite-volume Gibbs state $\omega_{\beta,L}$ by the tracial state on omitted modes $\operatorname{range}(1-P_L)$. Strong convergence $h_L\to h$ with $\|h_L\|\le B$ implies $p(h_L)q\to p(h)q$ for every polynomial $p$, hence $e^{zh_L}q\to e^{zh}q$ uniformly on compact $z$-sets and uniform convergence on $u\in[0,\beta]$ of every free one-particle contraction $\langle f,e^{-uh_L}(1+e^{-\beta h_L})^{-1}q\rangle$ (which equals $\tfrac12\langle f,q\rangle$ on $\ker P_L$, matching the tracial extension; reversed contractions use $\beta-u$). For any CAR--impurity polynomial $X$, expanding the free-normalized expectation in the bounded interaction $V=H-H_b$ via Dyson's series and Wick's rule gives convergence at every fixed order, while Schatten H\"older bounds the order-$k$ normalized numerator term by $\|X\|(\beta\|V\|)^k/k!$ and monotonicity of $\operatorname{Tr}e^{-\beta(\cdot)}$ bounds the relative partition denominator below by $e^{-\beta\|V\|}$. Dominated convergence and norm density yield an exhaustion-independent state $\omega_\beta$; since $e^{-ith_L}q\to e^{-ith}q$ and the Dyson series in $V$ give local norm convergence of the interacting dynamics, $\omega_\beta$ is a $\beta$-KMS state for the full algebra, uniquely determined by Araki's bounded-perturbation bijection from the unique free CAR--impurity $\beta$-KMS state~\cite{BratteliRobinson1997}.

Now normalize $W_\beta$ to one on constants, so $0<W_\beta\le1$ by Proposition 2.2.

\subsection{Poisson candidates and narrow windows}

\textbf{Proposition 2.5 (Thinning).} For finite $P$ let $Z(P)$ sum $W_\beta$ over both initial signs and even jump sets in $P$. Write $C_P=\langle\sigma(u)\sigma(t)\rangle_P$. For a Poisson process $\Pi$ of intensity $g>0$ and any measurable $P'\subseteq\Pi$,
\[
0\le4F_\beta^{zz}(t-u)=
\frac{\mathbb E[Z(\Pi)C_\Pi]}{\mathbb E Z(\Pi)}
\le\mathbb E C_\Pi\le\mathbb E C_{P'} .
\]

\emph{Proof.} Summing over $k$-point subsets gives $g^k$ times ordered integration by Poisson factorial moments, reproducing Dyson's series. Unused points act trivially, so $Z$ increases and $2\le Z(P)\le2^{|P|+1}$. Deleting $x$ conditions on $Y=\sigma(x^-)\sigma(x^+)=1$, increasing $C_P$ by
$\operatorname{Cov}_P(\sigma(u)\sigma(t),Y)/(1+\langle Y\rangle_P)\ge0$
by Proposition 2.4. Condition $Z,C$ separately on dyadic interval counts. Adding independent uniform points shows their conditional means are oppositely monotone in these independent counts. Product Harris and $L^2$ martingale convergence under refinement (using the bound on $Z$) give the result. \hfill$\square$

Fix $D>0$, $0<\varepsilon<1/4$, target block length $B_{\rm blk}=(1+\varepsilon)D$ and window width $w=\varepsilon D$. For $N=\lfloor\beta/B_{\rm blk}\rfloor\ge\lceil(1+\varepsilon)/\varepsilon\rceil$ use equal blocks of length $\ell=\beta/N\in[B_{\rm blk},(1+2\varepsilon)D]$. Center windows at $\theta+k\ell$. Choose $\theta$ modulo $\ell$ deterministically so $u,t$ avoid all closed windows, possible since $2w<\ell$. Keep only the first point of each occupied window. At each empty window place a dummy point at its center and impose equality of its two neighboring spins. The grid satisfies
\[
x_k=\theta+k\ell+u_k,\quad |u_k|\le w/2,\quad
I_k=[x_k,x_{k+1}),\quad D\le |I_k|\le (1+3\varepsilon)D<2D .
\]
Thus $u,t$ have deterministic cell indices $i,j$. Under the ordinary Poisson law the empty indicators $\xi_k$ are i.i.d. Bernoulli with mean $e^{-gw}$.

\subsection{Constrained comparison}

\textbf{Proposition 2.6 (Independent bonds).} Let $\lambda_r\ge0$, $r\ge1$, be deterministic and summable. Suppose on every complete grid, before imposing equality, all mixed differences of $f=\log W_\beta$ satisfy
\[
0\le\Delta_{ij}f=\log\Omega_{ij}\le2\Lambda_N(i,j),
\qquad\Lambda_N(i,j)=\sum_{k\in\mathbb Z}\lambda_{|j-i+kN|},\quad i\ne j .
\]
Then $4F_\beta^{zz}(t-u)\le\mathbb P_N(i\leftrightarrow j)$ for independent bonds of probabilities $1-e^{-\widehat\Lambda_N(i,j)}$, where $\widehat\Lambda_N$ periodizes
\[
\widehat\lambda_r=\lambda_r-\mathbf1_{\{r=1\}}\log(1-e^{-gw}).
\]

\emph{Proof.} Impose the same constraints on the Ising exponent $f_*(\tau)=\frac12\sum_{i<j}\Lambda_N(i,j)\tau_i\tau_j$. Draw independent $\sigma,\tau$ from the two laws and condition on $e_i=\sigma_i\tau_i$. Feasible $e$ obeys the constraints, so the conditional exponent is $f(e\tau)+f_*(\tau)$ on the same sublattice. Its unrestricted mixed differences are $e_ie_j\Delta_{ij}f$ at the transformed background plus $2\Lambda_N(i,j)$, hence nonnegative. The elementary square inequalities imply the lattice condition by telescoping. Equality indicators preserve it. Conditional FKG and reversal give $\mathbb E[\tau_i\tau_j\mid e]\ge0$, whence
$\mathbb E[\tau_i\tau_j-\sigma_i\sigma_j]=\mathbb E[(1-e_ie_j)\tau_i\tau_j]\ge0$.

Expand each Ising factor up to a constant as $1-p+p\mathbf1_{\{\tau_i=\tau_j\}}$, $p=1-e^{-\Lambda_N(i,j)}$. Forcing equality edges open, the remaining bonds have product weights times two per component. Independent fair component signs give the correlation as connectivity. Conditional on all other edges an ordinary edge opens with probability $p$ or $p/(p+2(1-p))$, so sequential sampling is dominated by independent bonds of probabilities $p$. Take these bonds independent of the windows. Each nearest-neighbor bond $\{k-1,k\}$ is then opened additionally by its own $\xi_k$. Independence persists after averaging, with closure probability $(1-e^{-gw})e^{-\Lambda_N(k-1,k)}>0$. This is exactly the stated periodization since $N>2$. Apply Proposition 2.5. \hfill$\square$

\subsection{Sharpness and decay on the thermal circle}

\textbf{Theorem 2.7 (Probabilistic bridge).} Fix an even bounded bath, $v\ge0$, $g>0$. For $p\in\{0,2\}$ assume the corresponding bound below on all circles, backgrounds and partitions with cell lengths in $[D,2D]$, $D\ge D_0$ and $R=R_{\rm sep}\ge R_0D>0$.
\[
\begin{array}{ll}
p=0:&\log\Omega_{IJ}\le2c\mathcal I_\beta(I,J),\qquad 0\le c<1,\\
p=2:&\log\Omega_{IJ}\le C D^2/(R^2\log^2(e+R))+Ce^{-c'R/D},\qquad c'>0 .
\end{array}
\]
Then for all $\beta>0$, $0\le\tau\le\beta$,
\[
0\le F_\beta^{zz}(\tau)\le C_* K_p(d_\beta(0,\tau)),\qquad
K_p(r)=\frac1{(1+r^2)\log^p(e+r)},\qquad
\sup_\beta\chi_{\rm loc}^{zz}(\beta)\le\pi C_* .
\]
Only $B,g$ and the stated bounds and thresholds enter $C_*$.

\emph{Proof.} \textbf{Choice of intensities.} Fix $D=\max(1,D_0)$. In the first case choose $\varepsilon$ small and then $r_*>R_0+2$ large so $c_1=c(1+\varepsilon)^2/(1-2/r_*)^2<1$. For $r=d_N(i,j)=\min_k|j-i+kN|\ge r_*$ the gap is at least $(r-1)D$. For $x\in I_i,y\in I_j$ on consistent lifts and $n=j-i+kN$,
\[
|y-x+k\beta|\ge\ell|n|-(\ell+w)\ge\ell|n|(1-2/r_*).
\]
Since $|I_i|\le\ell(1+\varepsilon)$ and $\mathfrak d_\beta^{-2}=\sum_k(x-y+k\beta)^{-2}$, Proposition 2.6 applies with tail $\lambda_r=c_1/r^2$. At antipodes the image sum exceeds the nearest term by a factor $\pi^2/4$. In the second case $R\ge(r-1)D$ similarly permits $\lambda_r=C_D K_2(r)$ for large $r$. For all shorter distances take $\lambda_r=\log4+8BD$ by Proposition 2.3. Write $l_r=\widehat\lambda_r$.

\textbf{Strict subcriticality on the line.} On $\mathbb Z$ use independent bonds with $p_s(r)=1-e^{-sl_r}$. We exclude percolation at some $s_*>1$. The law is ergodic by independence of distant translates of cylinder events and approximation. For $p=2$, $\sum_r rl_r<\infty$, so every cut is uncrossed with probability $\exp(-s_*\sum_r rl_r)>0$. Ergodicity gives such cuts in both directions for every finite $s_*$.

For $p=0$ choose $s_*c_1<\gamma<1$ with $s_*>1$. In $[-2m,2m]$ let $A_k$ mean that no internal open edge crosses the cut after $k$. At most $r$ edges of length $r$ cross it, and at most $(r-|k-j|)_+$ cross both cuts. Independence gives
\[
\mathbb P(A_k)\ge e^{-s_*\sum_{r\le4m}rl_r}\ge C^{-1}m^{-\gamma},\qquad
\frac{\mathbb P(A_k\cap A_j)}{\mathbb P(A_k)\mathbb P(A_j)}
\le e^{s_*\sum_{r\le4m}(r-|k-j|)_+l_r}
\le C\left(\frac m{1+|k-j|}\right)^\gamma .
\]
On each of $[-m,-m/2]$ and $[m/2,m]$ the sum of $\mathbf1_{A_k}/\mathbb P(A_k)$ has mean comparable to $m$ and second moment at most $Cm^{1+\gamma}\sum_{d=0}^{2m}(1+d)^{-\gamma}\le C'm^2$. Cauchy--Schwarz gives a uniformly positive chance of a closed cut on either side. Edges from $[-m,m]$ out of $[-2m,2m]$ have total intensity $O(m\sum_{r\ge m}r^{-2})=O(1)$. Their absence and both cut events are decreasing, so Harris gives uniformly positive probability of isolating $[-m/3,m/3]$ from infinity. If any infinite cluster existed with positive probability, ergodicity would force this growing interval to meet one with probability tending to one.

\textbf{Finite-set criterion.} Following Duminil-Copin and Tassion, set
\[
\varphi_s(S)=\sum_{x\in S,y\notin S}
\mathbb P_s(0\leftrightarrow x\text{ inside }S)\,p_s(|x-y|).
\]
Some finite $S\ni0$ has $\varphi_1(S)<1$. Indeed, collapse the exterior of $[-m,m]$ to a sink, adding parallel intensities. The probability $\theta_m(s)$ of reaching it equals that of exiting the interval. Differentiating the finite product law gives $\theta_m'=\sum_e l_e\mathbb P_s(e\text{ closed and pivotal})$ since $p_s'=l_e(1-p_s)$. Condition on the set $S$ disconnected from the sink. This fixes closure across its boundary and leaves its internal edges independent. When $0\in S$, a boundary edge from $x$ is pivotal exactly when $0$ reaches $x$ inside $S$. Expanding sink intensities back into individual summands and using $sl_r\ge p_s(r)$ yields
\[
\theta_m'(s)\ge(1-\theta_m(s))s^{-1}
\inf_{0\in S\subseteq[-m,m]}\varphi_s(S).
\]
If every $\varphi_1(S)\ge1$, monotonicity and integration give $\theta_m(s_*)\ge1-1/s_*$ for every $m$, contradicting absence of percolation as $m\to\infty$.

\textbf{Transfer and convolution.} Embed this fixed $S$ in the circle for large $N$. Write $p^{(N)}(0)=0$, $p^{(N)}(z)=1-\exp(-\sum_k l_{|z+kN|})$ otherwise. For representatives $0<|z|\le N/2$,
\[
p^{(N)}(z)\le C K_p(|z|),\qquad p^{(N)}(z)\longrightarrow p_1(|z|)\quad\text{for fixed }z,
\]
where $p_1$ is the line law. Indeed $|z+kN|\ge(2|k|-1)|z|$ for $k\ne0$. Internal connection probabilities $q_N(x)$ from zero inside $S$ converge by polynomial dependence. Total incident probability sums converge by domination, hence so do exit sums after subtracting internal edges. Thus for all sufficiently large $N$,
\[
f_N(y)=\mathbf1_{\{y\notin S\}}\sum_{x\in S}q_N(x)p^{(N)}(y-x),
\qquad \|f_N\|_1\le\rho<1,\qquad f_N(y)\le C_S K_p(d_N(0,y)),
\]
since the norm tends to $\varphi_1(S)$ and bounded shifts cost a constant.

For $G_N(z)=\mathbb P_N(0\leftrightarrow z)$ explore the internal cluster of zero in $S$. Any path to $z\notin S$ last leaves this cluster via an edge to $y\notin S$. Conditional on the cluster, these exit edges and all edges avoiding the cluster retain their independent laws. The remaining connection avoiding the cluster costs at most $G_N(z-y)$. A union bound and averaging yield
\[
G_N\le\mathbf1_S+f_N*G_N
\le\sum_{n\ge0} f_N^{*n}*\mathbf1_S ,
\]
by iteration with remainder bounded by $\rho^n$. This gives $\sum_zG_N(z)\le |S|/(1-\rho)$. By the circle triangle inequality, in $f_N^{*n}(z)$ at $r=d_N(0,z)$ one step has length at least $r/n$ and is determined by the others. Hence for $n\ge1$,
\[
f_N^{*n}(z)\le C_S n\rho^{n-1}K_p(r/n)
\le C_S n^3(1+\log n)^p\rho^{n-1}K_p(r),
\]
using $\log(e+r)\le(1+\log n)\log(e+r/n)$. Summation and bounded shifts give $G_N(z)\le C K_p(r)$ uniformly, enlarging $C$ for the finitely many smaller circles.

Finally $d_\beta(t,u)\le2D(r+1)$ for the deterministic observation cells. Proposition 2.6 transfers the bound with a fixed change of constant. The remaining bounded circumferences use $4F_\beta^{zz}\le1$. Integrating along both semicircles proves the susceptibility bound. \hfill$\square$

The inputs come from Theorem~\ref{thm:regular}(1) with $c=(1+a^2)/2$ and Appendix~\ref{app:vanhove}, respectively.

\section{Analytical Engine for Regular Metallic Bands: Proof of Theorem~1(1)--(2)}
\label{app:regular}

\noindent\emph{Proof strategy.}---Extracting the limiting interaction coefficient $a^2<1$ uniformly over inverse temperature $\beta$, admissible partitions with cell lengths in $[D,C_{\rm g}D]$ as $D\to\infty$ and $R_{\rm sep}/D\to\infty$, and arbitrary exterior spin configurations on those partitions faces two obstructions: unnormalized jump borders diverge as $D^a$, and individual secondary weights can drift logarithmically on asymmetric periodic backgrounds. We factor out the singular Riemann--Hilbert primary weight $m$ (Lemmas~3.1--3.3), prove single-flip Wiener--Hopf kernel vanishing and bordered uniform invertibility across all Bloch phases (Lemmas~3.4--3.6), and solve the residual secondary scalar factorization by a uniform Banach contraction whose four-endpoint difference cancels exterior drift completely (Lemmas~3.7--3.11). Evaluating the resulting four-determinant cross-ratio via a trace-class Fredholm determinant reduces the limit to a Beta integral giving $a^2$, and a dyadic frequency-partition Fourier-decay and Jaffard inverse-closedness argument lowers the local smoothness threshold to $C^4$ (Lemmas~3.12--3.14 and Proposition~3.15).

The normalized electron problem has a uniformly invertible local part. The remaining coupling factors through a single Hilbert transform and a smooth operator of norm $O(L^{-1/2})$ at cutoff scale $L$. The physical borders cancel the single-flip indices.

Fix an even probability measure $\mu$ supported in $[-B,B]$ with $d\mu(E)=\rho_0(E)\,dE$ in a neighborhood of zero, $\rho_0$ smooth there and $\rho_0(0)>0$. Throughout this section
\[
v=J_z/4>0,\qquad r_0=\pi\rho_0(0),\qquad
\delta=\arctan(vr_0),\qquad a=1-2\delta/\pi,\qquad b=1-a.
\]
Thus $0<a,b<1$. Constants may depend on the bath, $v$ and the fixed smooth cutoffs. They are uniform in the history, its number of flips and the circumference $\beta$ in the indicated scale ranges.

We use $\widehat f(\xi)=\int_{\mathbb R}e^{-i\xi x}f(x)\,dx$, write $\check{\,\cdot\,}$ for the inverse transform and use the same letter for a multiplier and its operator. On the line $\widehat H(\xi)=-i\operatorname{sgn}\xi$. On $\mathbb T_\beta$ the transforms on periodic scalars and antiperiodic electron lines have respective kernels
\[
H_0(x,y)=\frac1\beta\operatorname{pv}\cot\frac{\pi(x-y)}\beta,
\qquad
H_{\rm a}(x,y)=\frac1\beta\operatorname{pv}\csc\frac{\pi(x-y)}\beta.
\]
In particular $H_0^2=-1+\Pi_0$ with $\Pi_0$ the projection onto constants, and $H_{\rm a}^2=-1$. In line formulas $H$ replaces $H_{\rm a}$ and $|x-y|$ replaces the shortest arc distance $d_\beta(x,y)$.

\subsection*{Lemma 3.1 (Bath Spectral Decomposition)}

Set
\[
R_+(u)=\int\frac{u}{u^2+E^2}\,d\mu(E),\quad u>0,\qquad
R(\xi)=R_+(|\xi|).
\]
Then $R_+\in C^\infty([0,\infty))$, $R_+(0)=r_0$, and every coefficient of $u^j\log u$ in its expansion at zero vanishes. The derivative $\kappa_1:=R_+'(0^+)$ vanishes for the half-filled chain and the rectangular lattice with $t_1\ne t_2$. For the isotropic simple cubic lattice it equals $-1/(2\pi\sqrt3\,t^2)$.

There are real even functions $S_{\rm e}\in C^\infty(\mathbb R)$, $S_{\rm e}>0$, and $S_{\rm o}\in C_c^\infty(\mathbb R)$ such that
\[
\frac1{R(\xi)}=S_{\rm e}(\xi)+|\xi|S_{\rm o}(\xi).
\]
With $R_{\rm eff}=S_{\rm e}^{-1}$ and $K_{\rm odd}(\xi)=i\xi S_{\rm o}(\xi)R_{\rm eff}(\xi)$ we have
\[
\mathscr D R_{\rm eff}=-H+K_{\rm odd},\qquad
R_{\rm eff}(0)=r_0,\qquad K_{\rm odd}(0)=0,\qquad
\inf_\xi R_{\rm eff}(\xi)/R(\xi)>0.
\]
Here $\mathscr D=G_0^{-1}$. The map $R_{\rm eff}:L^2\to H^1$ is an isomorphism. Its kernel equals $-\pi^{-1}\log|x|+O(1)$ at zero and decays with all derivatives faster than any power at infinity. The kernel $\check K_{\rm odd}$ is real, odd and Schwartz.

\textbf{Proof.} Evenness gives $\widehat G_0(\xi)=\int(i\xi-E)^{-1}d\mu(E)=-i\operatorname{sgn}\xi\,R(\xi)$ and hence $d(\xi)=i\operatorname{sgn}\xi/R(\xi)$ for the symbol of $\mathscr D$ off zero. Choose an even smooth cutoff $\chi$ supported inside the density interval and equal to one on $[-h,h]$ for some $h>0$. Put $F=\chi\rho_0$ and $d\nu=(1-\chi)d\mu$. The Poisson kernel $\pi^{-1}u/(u^2+E^2)$ has Fourier transform $e^{-u|s|}$, so for $0<u<h$,
\[
R_+(u)=\frac12\int_{\mathbb R} e^{-u|s|}\widehat F(s)\,ds+
\sum_{n\ge0}(-1)^nu^{2n+1}\int E^{-2n-2}\,d\nu(E).
\]
The even local density extends smoothly across zero, with all odd Taylor coefficients zero. The first integral can be differentiated to every order up to $u=0$ by Schwartz decay. The second term is an odd analytic function by the support gap. This proves the asserted Taylor asymptotics without logarithms and gives
$R_+^{(2n)}(0)=(-1)^n\pi\rho_0^{(2n)}(0)$.
Subtracting the constant density on the whole line gives the absolutely convergent formula
\[
\kappa_1=\int_{\mathbb R}\frac{d\mu(E)-\rho_0(0)\,dE}{E^2}.
\]
Indeed the density difference is $O(E^2)$ at zero, so dominated convergence applies to $(R_+(u)-r_0)/u$.

For independent uniform angles $k_j$ let $Z=\sum_j 2t_j e^{ik_j}$, $t_j>0$. The dispersion $-\Re Z$ changes sign under a common shift by $\pi$. Its critical energies are the signed sums of $2t_j$, all nonzero here. The zero level contains $(\pi/2,\ldots,\pi/2)$. A finite partition in submersion charts on a compact neighborhood of this level gives a smooth positive density near zero. The cubic critical energies $\pm2t,\pm6t$ contribute only to the analytic far part for small $h$.

Rotational invariance of the planar walk gives, by the substitution $\tan\phi$ on a quadrant,
\[
R_+(u)=\mathbb E\frac1{2\pi}\int_0^{2\pi}
\frac{u\,d\phi}{u^2+|Z|^2\cos^2\phi}
=\mathbb E(u^2+|Z|^2)^{-1/2}.
\]
The chain has $|Z|=2t$ and the rectangle has $|Z|\ge2|t_1-t_2|$. Both expansions are even. For three equal steps of length $l=2t$, the first two have resultant radius $2l|\cos((k_1-k_2)/2)|$. Changing variables gives radial density $2/(\pi\sqrt{4l^2-r^2})$ on $(0,2l)$. Dividing by $2\pi r$ gives the planar density
\[
p_2(z)=\frac{1}{\pi^2|z|\sqrt{4l^2-|z|^2}},\qquad 0<|z|<2l.
\]
Averaging $p_2(z-le^{i\phi})$ over $\phi$ gives $p_3$, smooth near zero since the radii stay away from both singular endpoints. Thus $p_3(0)=1/(\pi^2\sqrt3\,l^2)$. Differentiating at $u>0$ gives
\[
R_+'(u)=-\int_{\mathbb R^2}\frac{u\,p_3(z)}{(u^2+|z|^2)^{3/2}}\,d^2z
\longrightarrow -2\pi p_3(0)=-\frac1{2\pi\sqrt3\,t^2}.
\]
Outside a fixed small disk the integral is $O(u)$. Inside, scaling $z=uw$ permits dominated convergence since $(1+|w|^2)^{-3/2}$ has integral $2\pi$.

To construct the split, put $A=1/R_+$ and $a_j=A^{(j)}(0)/j!$. Take a smooth even bump $\psi$ equal to one near zero. The series
\[
\sum_{j\ge0}a_{2j+1}\xi^{2j}\psi(\xi/h_j)
\]
converges in every $C^k$ upon choosing $0<h_j\le1$ so that term $j\ge1$ has $C^j$ norm at most $2^{-j}$, possible by scaling. Multiply the sum by a further even cutoff equal to one near zero to obtain $S_{\rm o}$ with $|\xi S_{\rm o}(\xi)|\le A(|\xi|)/2$. All odd derivatives of $A(u)-uS_{\rm o}(u)$ vanish at zero. Its even extension $S_{\rm e}$ is smooth and positive. Consequently
\[
R_{\rm eff}(\xi)=r_0+O(\xi^2),\qquad
K_{\rm odd}(\xi)=i\operatorname{sgn}\xi\,(R_{\rm eff}(\xi)/R(\xi)-1)
=-i(\kappa_1/r_0)\xi+O(\xi^3).
\]
The ratio is positive, continuous and one outside a compact set. Multiplication by $d$ proves the operator identity. The odd symbol is smooth and compactly supported.

At high frequency $R_{\rm eff}=R$. Expanding for $|\xi|>2B$ gives $R(\xi)=|\xi|^{-1}-|\xi|^{-3}\int E^2\,d\mu(E)+O(|\xi|^{-5})$ with termwise differentiation of all orders. Thus $R_{\rm eff}\asymp\langle\xi\rangle^{-1}$ and $|\partial_\xi^j R_{\rm eff}|\le C_j\langle\xi\rangle^{-1-j}$, where $\langle\xi\rangle=(1+\xi^2)^{1/2}$. Plancherel gives the isomorphism. Differentiating $(i\xi)^j R_{\rm eff}$ more than $j$ times gives an integrable function, proving arbitrary decay of the $j$th kernel derivative by Fourier integration by parts. Subtraction of $\mathbf1_{|\xi|\ge1}/|\xi|$ leaves a multiplier integrable with its first absolute moment. The subtracted kernel is $\pi^{-1}\int_{|x|}^\infty\cos t\,dt/t$. This proves the logarithmic singularity and $|\partial_x\check R_{\rm eff}(x)|\le C/|x|$ for $0<|x|\le1$. \hfill$\square$

\subsection*{Lemma 3.2 (Primary RH Weight and Conjugated Kernels)}

Let $\sigma$ be a piecewise constant history with values $\pm1$ and successive flips at least $D>4$ apart. Write $A_\sigma$ for the falling flips (creation), $B_\sigma$ for the rising flips (annihilation), and $Z_\sigma=A_\sigma\cup B_\sigma$. Put $b_\sigma(x)=(1+d_\beta(x,Z_\sigma))^{-1}$, zero for the empty set. For even $\varrho\in C_c^\infty((-1,1))$ with $\varrho\ge0$, $\int\varrho=1$, define the primary Riemann--Hilbert weight by
\[
\theta_\sigma=-\frac{\pi a}{2}\varrho*\sigma,\qquad
m=m_\sigma=e^{-H_0\theta_\sigma},\qquad
c=\cos\theta_\sigma,\quad s=\sin\theta_\sigma.
\]
At every flip $c=1$, $s=0$ by odd symmetry about the flip on its unit neighborhood. We have
\[
|(\log m)'(x)|\le Cb_\sigma(x),\qquad
\frac{m(y)}{m(x)}\le C(1+d_\beta(x,y))^{2a}.
\]
The conjugates $Q_e=m^{-1}R_{\rm eff}m$ and $Q_o=m^{-1}K_{\rm odd}m$ retain arbitrary-order decay off the diagonal, with the logarithmic singularity of $Q_e$ at the diagonal. Uniformly, $Q_e:L^2\to H^1$ and $Q_o:L^2\to H^k$ for every integer $k\ge0$.

\textbf{Proof.} Lift circle histories periodically to the line. For $F=H\varrho$, the principal value formula gives smoothness, $F(t)=1/(\pi t)+O(|t|^{-2})$ at infinity and $|F^{(j)}(t)|\le C_j(1+|t|)^{-1-j}$ for $j\ge1$. Define differences of $\log m$ by convolution of differences of $F$ with $(\pi a/2)\sigma$. They converge absolutely and agree with the periodic formula by the partial fraction expansion of the cotangent. This also defines $m$ up to scale on the line. Subtracting the local constant $\sigma(x)$ under $F'$, whose integral is zero, gives the derivative bound. All positive derivatives of $\log m$ are uniformly bounded. If two histories agree within radius $r$ of $x$, the same tail integral bounds the difference of logarithmic derivatives by $C/(1+r)$.

For $r=|x-y|\le1$, the $L^1$ norm of $F(x-\cdot)-F(y-\cdot)$ is at most $r\|F'\|_1$. For $r>1$, on $|x-z|\le2r$ each translate contributes at most $(2/\pi)\log(1+r)+C$ by integration up to radius $3r$. On the complement the difference is bounded by $Cr/|x-z|^2$. Multiplying by $\pi a/2$ gives the exponent $2a$, taking nearest lifts on the circle.

For $A=R_{\rm eff},K_{\rm odd}$ the line kernel is $\check A(x-y)m(y)/m(x)$. Lemma 3.1 absorbs the polynomial factor in every far-field estimate, also after differentiation. For the derivative of $Q_e$ subtract the unconjugated derivative. Besides $-(\log m)'Q_e$, the difference has kernel
\[
\check R_{\rm eff}'(x-y)\big(m(y)/m(x)-1\big).
\]
The local $O(|x-y|)$ factor cancels the principal value singularity. Schur's test and boundedness of $i\xi R_{\rm eff}(\xi)$ prove the assertion. All derivatives of $Q_o$ satisfy Schur's test. Periodization with the boundary phase preserves the integral bounds, and the unconjugated multiplier bound holds on the discrete frequencies. For $\beta\ge1$ two extra powers suffice to sum the pointwise tails. \hfill$\square$

\subsection*{Lemma 3.3 (Unified Point-Source Lifting, Jump Separation, and Border Boundedness)}

Choose a real even $P\in C_c^\infty(\mathbb R)$ with $0\le P\le1$, equal to one on $[-1,1]$ and zero outside $[-2,2]$. For $D_\tau=-i\partial_\tau$ set
\[
P_L=P(LD_\tau),\quad K_L=H_{\rm a}(1-P_L^2),\quad
J_L=-s-cK_L,\quad M_L=c-sK_L.
\]
The subscript $\infty$ denotes replacement of $K_L$ by $H_{\rm a}$. Put
\[
\Lambda_1=1-P_1^2,\qquad K_1=H_{\rm a}\Lambda_1,\qquad
j_y=c(y)K_1\delta_y-s(y)\Lambda_1\delta_y.
\]
Use the spaces
\[
X_\sigma=L^2_{\rm a}\oplus\ell^2(A_\sigma),\qquad
Y_\sigma=L^2_{\rm a}\oplus\ell^2(B_\sigma).
\]
For $X=(u_0,\alpha)$ define $E_\sigma X=u_0+\sum_{p\in A_\sigma}\alpha_p j_p$ in distributions. The normalized border coordinates are
\[
\alpha_p=u_p^{\rm phys}/m(p),\qquad
b_q^{\rm norm}=b_q^{\rm phys}/m(q).
\]
For $2\le L\le\infty$, with $\chi\in C_c^\infty((-1,1))$ even and equal to one near zero, set $\mathfrak j_y(x)=\tfrac12\chi(x-y)\operatorname{sgn}(x-y)$ in a local lift, extended antiperiodically. Then
\[
\begin{gathered}
Q_eM_LE_\sigma X=\sum_{p\in A_\sigma}\alpha_p\mathfrak j_p+
\mathcal R_{\sigma,L}X,\\
\|\mathcal R_{\sigma,L}X\|_{H^1}
+\|[Q_eM_LE_\sigma X]_{B_\sigma}\|_{\ell^2(B_\sigma)}
\le C\|X\|_{X_\sigma}.
\end{gathered}
\]
Brackets denote restriction. With $\mathcal A_\sigma=Q_o+v\sigma Q_e$, define
\[
\begin{aligned}
T_{\sigma,L}X&=
\begin{pmatrix}
(J_L+\mathcal A_\sigma M_L)E_\sigma X-\sum_{p\in A_\sigma}\alpha_p\delta_p\\
\big[Q_eM_LE_\sigma X\big]_{B_\sigma}
\end{pmatrix},\\
\mathcal B_\sigma h&=
\begin{pmatrix}
-ch-\mathcal A_\sigma(sh)\\
-[Q_e(sh)]_{B_\sigma}
\end{pmatrix}.
\end{aligned}
\]
Both maps into $Y_\sigma$ are uniformly bounded, on $X_\sigma$ and $L^2_{\rm a}$ respectively. For finite $L\ge2$,
\[
T_{\sigma,\infty}=T_{\sigma,L}+\mathcal B_\sigma P_L H_{\rm a}P_LE_\sigma,
\qquad P_LE_\sigma X=P_Lu_0.
\]

\textbf{Proof.} On the circle $h_\pm=m e^{\pm i\theta_\sigma}$ and their reciprocals have only nonnegative and nonpositive modes, respectively, by exponentiating $-H_0\theta_\sigma\pm i\theta_\sigma$. With $\Pi_\pm=(1\pm iH_{\rm a})/2$ and $u=E_\sigma X$,
\[
g=mM_\infty u=h_+\Pi_+u+h_-\Pi_-u,\qquad
-H_{\rm a}g=ih_+\Pi_+u-ih_-\Pi_-u=mJ_\infty u.
\]
Indeed the products preserve strict frequency signs on the half-integer modes. The inverse change is $u=m^{-1}(c+sH_{\rm a})g$. Thus $f=R_{\rm eff}g$ gives
\[
m^{-1}(\mathscr D+v\sigma)f=(J_\infty+\mathcal A_\sigma M_\infty)u,
\qquad m^{-1}f=Q_eM_\infty u.
\]
Dividing the physical equation with columns $-u_p^{\rm phys}\delta_p$ and traces $f(q)=b_q^{\rm phys}$ by $m$ gives the stated coordinates. The potential remains $v\sigma$.

The supports give $P_Lj_y=0$ and $K_Lj_y=-c(y)\Lambda_1\delta_y-s(y)K_1\delta_y$. This proves the last operator identity by subtraction. Write $C_y(x),S_y(x)$ for the cosine and sine of $\theta_\sigma(x)-\theta_\sigma(y)$. Expansion gives
\[
J_Lj_y=C_y\Lambda_1\delta_y-S_yK_1\delta_y,\qquad
M_Lj_y=C_yK_1\delta_y+S_y\Lambda_1\delta_y.
\]
On the line $K_1\delta_y$ is $\operatorname{pv}\frac1{\pi(x-y)}$ plus a smooth function locally, with rapid decay at infinity since its symbol has compactly supported smooth derivative. Also $\Lambda_1\delta_y-\delta_y$ is Schwartz. Since $C_y(y)=1$ and $S_y(y)=0$, both $J_Lj_y-\delta_y$ and $M_Lj_y-K_1\delta_y$ are uniformly Schwartz in $x-y$. The same holds for
\[
w_y=\frac{m}{m(y)}M_Lj_y-K_1\delta_y
\]
by Lemma 3.2 and the first-order zero of $m/m(y)-1$. For either $A=R_{\rm eff},K_{\rm odd}$ we therefore have
\[
(m^{-1}Am)M_Lj_y(x)=
\frac{m(y)}{m(x)}\big((AK_1\delta_y)(x)+(Aw_y)(x)\big).
\]
The second summand is uniformly Schwartz about $y$, as is the first for $K_{\rm odd}$. For $R_{\rm eff}$ the product symbol is $1/(i\xi)+O(|\xi|^{-3})$ at infinity, while $\widehat{\mathfrak j_0}$ has the same leading term with rapidly decreasing error by differentiation. Their difference and its product with $\xi$ are integrable, with integrable derivatives of every order. The inverse transform of the difference and its first derivative are continuous and rapidly decreasing. Finally $(m(y)/m(x)-1)\mathfrak j_y$ is compactly supported, continuous and piecewise uniformly Lipschitz. This proves the unit jump and bounds the remainder and its weak derivative by $C_N(1+|x-y|)^{-N}$.

These column bounds sum from $\ell^2$ to $L^2$ by Schur's test, since the integral in $x$ and the sum over separated centers are uniformly bounded. Periodic coefficients allow summation over signed translates of each line column, with the same estimates. Lemma 3.2 handles $u_0$ since $\|K_L\|\le1$. All creation jumps vanish near $B_\sigma$, where the disjoint unit intervals give
\[
\sum_{q\in B_\sigma}|h(q)|^2
\le C\sum_q\int_{q-1/2}^{q+1/2}(|h|^2+|h'|^2)\le C\|h\|_{H^1}^2.
\]
This proves the trace estimate and all asserted boundedness, including the corresponding line statements with $L^2$ in place of $L^2_{\rm a}$. \hfill$\square$

\textbf{Remark on unnormalized borders.} On a circle of length $2D$ take $\sigma=-1$ on $(0,D)$ and $+1$ elsewhere. For $p=0$, $q=D$, integration of the cotangent gives
\[
\log m(p)=-a\int\varrho(t)\log|\tan(\pi t/(2D))|\,dt
=a\log D+O(1),\qquad m(q)=m(p)^{-1}.
\]
Keeping the normalized bulk and raw Euclidean borders gives
$T^{\rm raw}=\operatorname{diag}(1,m(q))T_{\sigma,L}\operatorname{diag}(1,m(p)^{-1})$.
The unit creation vector has image of norm at most $CD^{-a}$. Hence $\|(T^{\rm raw})^{-1}\|\ge cD^a$ whenever the inverse exists, in particular in the range of Lemma 3.6.

\subsection*{Lemma 3.4 (Single-Flip Fredholm Index and Cut-Off Constant-Background Ellipticity)}

For either constant sign $\sigma$, the bulk symbol satisfies, for all $L>0$,
\[
\sigma\Re\tau_{\sigma,L}(\xi)\ge
\cos\delta\,\min\left(1,\inf_{\xi}\frac{R_{\rm eff}(\xi)}{R(\xi)}\right)>0.
\]
On the line with $\sigma(x)=\varepsilon\operatorname{sgn}x$, $\varepsilon=\pm1$, the full bulk operator $T_{\rm bulk}=J_\infty+\mathcal A_\sigma M_\infty$ is Fredholm of index $\varepsilon$. The bordered $T_{\sigma,\infty}$ has index zero.

\textbf{Proof.} Write $c_\delta=\cos\delta$, $s_\delta=\sin\delta$, $r=R_{\rm eff}(\xi)$, $t=r/R(\xi)$ and $\gamma=1-P(L\xi)^2$. On a constant background $c=s_\delta$, $s=-\sigma c_\delta$ and $m$ is constant. Direct multiplication gives
\[
\begin{aligned}
\mathsf A_\sigma(\xi)&=\sigma c_\delta+s_\delta(K_{\rm odd}(\xi)+v\sigma r),\\
\mathsf B_\sigma(\xi)&=v c_\delta(r-r_0)+\sigma c_\delta K_{\rm odd}(\xi),\\
\tau_{\sigma,L}(\xi)&=\mathsf A_\sigma(\xi)-i\operatorname{sgn}\xi\,\gamma \mathsf B_\sigma(\xi).
\end{aligned}
\]
Since $K_{\rm odd}(\xi)=i\operatorname{sgn}\xi\,(t-1)$,
\[
\sigma\Re\tau_{\sigma,L}=c_\delta(1-\gamma+\gamma t)+v s_\delta r.
\]
This proves the bound for $0\le\gamma\le1$ independently of the sign of $\kappa_1$. Setting $\gamma=1$ gives the exact spatial boundary symbol
\[
\begin{aligned}
\tau_\sigma(\xi)
&=(d(\xi)+v\sigma)r(s_\delta-i\sigma c_\delta\operatorname{sgn}\xi)\\
&=\sigma(c_\delta t+v s_\delta r)
+i\operatorname{sgn}\xi\,(s_\delta t-v c_\delta r).
\end{aligned}
\]
It extends continuously to $\tau_\sigma(0)=\mathsf A_\sigma(0)=\sigma/c_\delta$ since $s_\delta=vr_0c_\delta$ and $\mathsf B_\sigma(0)=0$.

For a single flip, differentiating $H\operatorname{sgn}x$ gives $2\operatorname{pv}\frac1{\pi x}$. Hence, normalizing $m(0)=1$,
\[
\log m(x)=\varepsilon a\int\varrho(t)\log\frac{|x-t|}{|t|}\,dt,
\qquad m(x)\asymp\langle x\rangle^{\varepsilon a}.
\]
Both $Q_e-R_{\rm eff}$ and $Q_o-K_{\rm odd}$ are Hilbert--Schmidt. For $|z|=|x-y|\le\langle x\rangle/2$ the kernel gains a factor $C|z|/\langle x\rangle$ by Lemma 3.2. Its square is integrable by Lemma 3.1. In the complement $|x|\le2|z|$, and rapid decay absorbs the length of this interval and the weight ratio.

Consider the unital $C^*$-algebra generated by compacts, multiplications and Fourier multipliers, the latter two with symbols in $C([-\infty,\infty])$. Modulo compacts it is commutative. Indeed for smooth functions $p(x),q(\xi)$ constant near both ends, the commutator has squared Hilbert--Schmidt norm bounded by
$\|p'\|_2^2\int |z\check q(z)|^2dz$, by integrating translations of $p'$ and using $q'\in L^2$. Uniform approximation suffices for the general case. Products $p(x)q(D_\tau)$ with both functions vanishing at infinity are compact by compactly supported approximation. Thus each character of the quotient restricts to evaluations on the two copies of $C([-\infty,\infty])$, with at least one coordinate infinite. Nonvanishing on the four boundary edges implies invertibility in the quotient by the character criterion and hence Fredholmness.

Modulo compacts replace the conjugates by their multipliers. Smoothing the step $\sigma$ near zero in $\sigma R_{\rm eff}$ gives a Hilbert--Schmidt error since $r\in L^2$. Commute the multipliers past $c,s$ modulo compacts. The coefficient of $H$ is now
\[
-c-s K_{\rm odd}-v\bar\sigma s R_{\rm eff},
\]
where $\bar\sigma$ is the smoothed step. The $K_{\rm odd}H$ symbol is continuous. Replacing $\bar\sigma s$ by $-c_\delta$ costs another Hilbert--Schmidt term. The multiplier $(-s_\delta+vc_\delta R_{\rm eff})H$ is continuous at zero. In $-(c-s_\delta)H$ one can replace $H$ by the multiplier $-i\xi/\langle\xi\rangle$, since the symbol difference is in $L^2$ and $c-s_\delta$ has compact support. This puts the operator in the stated algebra. The spatial edges are $\tau_{\sigma(\pm\infty)}$ and the frequency edges are $-s(x)\pm ic(x)$.

Interpolate linearly to
\[
T_{\rm ref}=(\partial_x+\varepsilon\tanh x)(1-\partial_x^2)^{-1/2}.
\]
Its spatial edges $(i\xi+\sigma(\pm\infty))/\langle\xi\rangle$ have the same strict real-part signs at finite $\xi$. Its frequency edges $\pm i$ have the same strict imaginary-part signs, including the corners, since $c\ge s_\delta>0$. The index is constant along this Fredholm homotopy. The last factor maps $L^2$ isomorphically onto $H^1$. The first-order operator and its adjoint have null solutions proportional to $(\cosh x)^{-\varepsilon}$ and $(\cosh x)^\varepsilon$, respectively. Counting the $L^2$ solutions gives index $\varepsilon$. The falling flip adds one domain dimension and the rising flip one target dimension. The coupling to either extra coordinate is finite rank, giving $-1+1=0$ and $1-1=0$, respectively. \hfill$\square$

\subsection*{Lemma 3.5 (Single-Flip Wiener--Hopf Kernel Vanishing)}

For $\sigma(x)=\varepsilon\operatorname{sgn}x$ and either orientation, $\ker T_{\sigma,\infty}=\{0\}$. Thus both bordered line operators are invertible.

\textbf{Proof.} Let $X$ belong to the kernel and put $u=E_\sigma X$, $g=mM_\infty u$, $k=mJ_\infty u$, $f=R_{\rm eff}g$. We claim in distributions that
\[
\widehat k(\xi)=i\operatorname{sgn}\xi\,\widehat g(\xi)
\qquad(\xi\ne0).
\]
In the upper half-plane the function
\[
h_+(z)=C_0\exp\left(\varepsilon a\int\varrho(t)\log[-i(z-t)]\,dt\right)
\]
has boundary value $m e^{i\theta_\sigma}$ by Lemma 3.4 with a suitable $C_0>0$. Indeed the boundary argument in the logarithm is $-(\pi/2)\operatorname{sgn}(x-t)$. Its reflection $h_-(z)=\overline{h_+(\bar z)}$ has the opposite phase. Both have polynomial growth up to the boundary by local integrability of the logarithm. Their boundary transforms have supports in $[0,\infty)$ and $(-\infty,0]$ respectively. Indeed for a test function supported compactly in negative frequencies one shifts the $h_+$ contour upwards, where the Fourier transform of the test function decays exponentially in height and rapidly in the horizontal variable.

With $\Pi_\pm=(1\pm iH)/2$,
\[
g=h_+\Pi_+u+h_-\Pi_-u,\qquad k=ih_+\Pi_+u-ih_-\Pi_-u.
\]
The products have the same support restrictions. Indeed $\widehat u$ is the sum of an $L^2$ function and a bounded function. Truncation away from zero and infinity followed by mollification approximates each projection in tempered distributions by functions with smooth compact Fourier support inside the open half-line. Convolution proves the assertion for these approximants, and the polynomial derivative bounds for $h_\pm$ allow passage to the limit. This proves the identity off zero. For the growing weight, especially when $a>1/2$, multiplication of $\widehat g$ by the Hilbert symbol at zero need not be defined.

With $m(0)=1$, Lemmas 3.1 and 3.3 now give, in Fourier variables away from zero,
\[
d\,\widehat f+v\varepsilon\,\widehat{(\operatorname{sgn}x)f}
=\begin{cases}\alpha_0,&\varepsilon=-1,\\0,&\varepsilon=1.\end{cases}
\]
Here $\alpha_0$ is the creation coordinate. Since $m^{-1}f=Q_eM_\infty u$, the falling flip gives $\langle x\rangle^a f\in L^2$. The rising flip gives $\langle x\rangle^{-a} f\in L^2$ and $f\in H^1_{\rm loc}$ with $f(0)=0$.

\textbf{Factorization.} Put $\lambda(\xi)=\arctan(vR(\xi))$, $\ell(\xi)=-2i\operatorname{sgn}\xi\,\lambda(\xi)$ and define
\[
q(z)=\exp\left(\frac{1}{2\pi i}\int_{\mathbb R}\frac{\ell(t)}{t-z}\,dt\right),\qquad \Im z\ne0.
\]
The integral converges absolutely. The upper and lower traces are smooth off zero and satisfy $q_U/q_L=e^\ell=(d+v)/(d-v)$ there by the Cauchy jump formula. To see the trace regularity one may localize the smooth density near any such point and differentiate the local integral by parts.

Take an even smooth cutoff $\chi$ equal to one on $[-h,h]$ and compactly supported. Pairing opposite arguments, the contribution of $-2i\delta\operatorname{sgn}t\,\chi(t)$ to $\log q$ near zero is
\[
\frac{\delta}{\pi}\big(\operatorname{Log}(-z^2)-\operatorname{Log}(h^2-z^2)\big)
\]
with principal logarithms, plus an analytic term from $|t|>h$. The remaining density $r$ is Lipschitz, and $r(t)/t$ is Lipschitz near zero by one-sided Taylor expansion. Its Cauchy integral differs from its value at zero by
\[
\frac{z}{2\pi i}\int_{\mathbb R}\frac{r(t)/t}{t-z}\,dt=O(|z|).
\]
Indeed on $(-h/2,h/2)$ subtract the value of $r(t)/t$ at $t=\Re z$. The difference quotient is uniformly bounded and the constant integrates to a bounded difference of endpoint logarithms for $|z|<h/4$. The exterior integral is absolutely bounded. Consequently
\[
q(z)=C_\lambda(-z^2)^{\delta/\pi}(1+O(|z|)),\qquad
|q(z)|\asymp |z|^b,\qquad b=2\delta/\pi,
\]
uniformly up to the punctured real axis. The constant is positive since the densities are imaginary and odd.

At $R_z=|z|\to\infty$, $\log q=O((1+\log R_z)/R_z)$ uniformly. Indeed $|\ell(t)|\le C/(1+|t|)$ and $\ell'(t)=O(|t|^{-2})$ at infinity. The tail $|t|>2R_z$ costs $O(1/R_z)$. In the remainder the denominator is bounded below by $R_z/4$ except possibly when $|\Im z|<R_z/4$ and $|t-\Re z|<R_z/4$. On this symmetric interval subtract $\ell(\Re z)$ and use the derivative bound. The constant term contributes $O(1/R_z)$ by symmetry. Thus $q\to1$ uniformly, and the Cauchy integral of $r$ is bounded up to the real axis from either side.

\textbf{Half-line transforms.} Define
\[
F_\pm(z)=\int_{\{\pm x>0\}}e^{-izx}f(x)\,dx,\qquad \pm\Im z<0.
\]
Exponential damping gives distributional Fourier traces. By Plancherel the horizontal $L^2$ norms at height $\mp\eta$, $\eta>0$, are bounded by $C$ for the falling flip and by $C(1+\eta^{-a})$ for the rising flip, using $\sup_x e^{-\eta|x|}\langle x\rangle^a\le C(1+\eta^{-a})$. These bounds are locally integrable in height since $a<1$. Matching traces below glue the pieces analytically across the punctured axis. Indeed integration by parts outside $|\Im z|<\eta$ gives cancelling boundary terms there as $\eta\downarrow0$, so the distributional $\bar\partial$ vanishes. For any such function $W$, radial averaging of the Cauchy coefficient formula gives
\[
|[z^n]W|\le C_n r^{-n-2}\int_{r<|z|<2r}|W(z)|\,d^2z.
\]

For the falling flip $(d-v)F_++(d+v)F_-=\alpha_0$ on the punctured axis. With $A=\alpha_0/(2v)$ this reads
\[
q_L(F_++A)=q_U(A-F_-).
\]
Horizontal Cauchy--Schwarz gives $\int_{r<|z|<2r}|\mathcal F|\,d^2z\le C(r^{b+3/2}+r^{b+2})$ for the glued function near zero, excluding negative powers. For the constant term the positive weight gives, on the negative imaginary axis,
\[
|F_+(-ir)|\le\|\langle x\rangle^a f\|_2
\left(\int_0^\infty e^{-2rx}\langle x\rangle^{-2a}dx\right)^{1/2}
\le C\begin{cases}
r^{a-1/2},&a<1/2,\\
(1+|\log r|)^{1/2},&a=1/2,\\
1,&a>1/2 .
\end{cases}
\]
The bounds follow by splitting at $1$ and $1/r$. Multiplication by $r^b$ gives zero in the limit in every case since $a+b=1$. Thus $\mathcal F(0)=0$, including $0<b\le1/2$. At infinity the annular integral of $|\mathcal F-A|$ is $O(r^{3/2})+o(r^2)$ by $q\to1$. All nonnegative coefficients of $\mathcal F-A$ vanish, so $\mathcal F\equiv A=0$.

For the rising flip $(d+v)F_++(d-v)F_-=0$ gives $F_+/q_L=-F_-/q_U$. The glued function $\mathcal G$ satisfies at small $r$
\[
\int_{r<|z|<2r}|\mathcal G|\,d^2z
\le Cr^{1/2-b}\int_0^{2r}(1+\eta^{-a})\,d\eta
\le Cr^{3/2-a-b}=Cr^{1/2}.
\]
At large $r$ the same argument with $1/q$ bounded gives $O(r^{3/2})$. Only the power $-1$ survives, so $F_+(z)=C_*q(z)/z$ in the lower half-plane. Continuity at zero gives the Abelian limit
\[
iC_*=\lim_{Y\to\infty}YF_+(-iY)=f(0)=0.
\]
Indeed $Ye^{-Yx}$ has mass one on the positive half-line and the contribution outside any neighborhood of zero tends to zero by weighted Cauchy--Schwarz.

In both orientations $F_\pm=0$, hence $f=0$ by Fourier uniqueness on damped slices. Applying the smooth multiplier $S_{\rm e}$ yields $g=0$. Now $M_\infty u=0$ and the original normalized equation gives $J_\infty u=0$ since the creation coordinate, if present, vanishes. The matrix with rows $(c,-s)$ and $(-s,-c)$ acting on $(u,Hu)$ has determinant $-1$. Thus $X=0$. Lemma 3.4 gives surjectivity. \hfill$\square$

\subsection*{Lemma 3.6 (Uniform Bordered Local Invertibility, Bloch Lifting, and Arbitrary-Order Block Decay)}

There exist $L_0\ge2$ and $C_*$ such that for $L\ge L_0$, $D\ge C_*L$, the line operator and all Bloch realizations of a periodically lifted history satisfy
\[
\sup_{\sigma,L,\beta}\|T_{\sigma,L}^{-1}\|_{Y_\sigma\to X_\sigma}\le C,\qquad
\|\mathbf1_{Q_i}T_{\sigma,L}^{-1}\mathbf1_{Q_j}\|
\le C_N(1+d_b(i,j))^{-N}
\]
for every $N$. Here $Q_j$ are consecutive half-open blocks of lengths between $L$ and $2L$, with each border coordinate assigned to its block, and $d_b$ is ordinary or cyclic index distance. A circle shorter than $L$ forms one block.

\textbf{Proof.} Lemma 3.4 bounds the constant models and their adjoints below. For $A=R_{\rm eff},K_{\rm odd}$ put
\[
D_A h=m^{-1}A(msh)-sAh.
\]
Its kernel is bounded by $C_N b_\sigma(x)(1+|x-y|)^{-N}$, since
\[
\left|\frac{m(y)}{m(x)}s(y)-s(x)\right|
\le C b_\sigma(x)|x-y|(1+|x-y|)^{2a+1}.
\]
Indeed integrate $(ms)'/m(x)$ along the segment using Lemma 3.2, $|s'|\le C b_\sigma$ and $b_\sigma(z)\le b_\sigma(x)(1+|x-z|)$. This gives the decomposition
\[
(\mathcal B_\sigma)_{\rm bulk}
=(-c-v\sigma r_0s)-D_{K_{\rm odd}}-v\sigma D_{R_{\rm eff}}
-sK_{\rm odd}-v\sigma s(R_{\rm eff}-r_0).
\]
The multiplication term vanishes outside unit flip neighborhoods, where $c=s_\delta$, $s=-\sigma c_\delta$. On a single flip $\|b_\sigma\|_2\le C$, so after $P_L$ the first three terms and any trace row have norm $O(L^{-1/2})$ by $\|P_L\|_{2\to\infty}\le CL^{-1/2}$ and the integrable kernel bounds. The last two have norms $O(L^{-1})$ and $O(L^{-2})$ by Lemma 3.1. Thus Lemma 3.3 gives $\|T_{\sigma,\infty}-T_{\sigma,L}\|\le CL^{-1/2}$, so by Lemma 3.5 all models and their adjoints have a common lower bound $c_*>0$ for large $L$.

\textbf{Localization.} Write $T=T_{\sigma,L}$ on the line. Its blocks satisfy
\[
\|T_{ik}\|\le C_N(1+|i-k|)^{-N}.
\]
Indeed the kernel of $K_L$ off zero is bounded by $C_N|x|^{-1}(1+|x|/L)^{-N}$ by scaling the smooth compactly supported symbol derivative of $K_1$. Use the multiplier norm on neighboring blocks and integrate this bound on separated blocks. Lemma 3.2 gives the other bulk factors and rapidly decaying $L^2$ rows for evaluation of $Q_e$ at $B_\sigma$. Lemma 3.3 gives rapidly decreasing regularized creation columns, including their sampled entries. Each block contains at most one flip. Products preserve the estimate by summable convolution, splitting the sum at half the index distance.

Put $\ell=\sqrt{LD}$ and take $D/L$ large. For an interval $I$ of radius $\ell$, let $T_*$ be the constant or single-flip model agreeing on the concentric interval $5I$. On $4I$ the logarithmic derivatives differ by at most $\kappa=C/\ell$ by Lemma 3.2, improved to $C/D$ in the single-flip case by separation. Identify the common creation and annihilation coordinates separately in this interval. We claim
\[
\|\mathbf1_{2I}(T-T_*)\mathbf1_{2I}\|
\le C_N\big(\kappa+(L/\ell)^N\big).
\]
For $x,y\in4I$, writing $w(x,y)=m(y)/m(x)$, the exponential mean value bound gives
\[
|w-w_*|\le C\kappa |x-y|(1+|x-y|)^{2a},\qquad
|\partial_y(w-w_*)|\le C\kappa(1+|x-y|)^{2a+1}.
\]
Thus restricted differences of $Q_e,Q_o$ have norm $O(\kappa)$ by Schur's test, also for any trace row by its $L^2$ kernel norm. Intermediate integrations in products may be restricted to $3I$ at cost $C_N(L/\ell)^N$ by the block tails. There $c,s$ agree, proving the claim on regular inputs.

For a common creation $p\in2I$, the difference of the two $w_p$ of Lemma 3.3 on $3I$ is $(w(p,\cdot)-w_*(p,\cdot))M_Lj_p$. The zero at $p$ cancels the pole by the displayed derivative estimate. The difference is bounded by $C_N\kappa(1+|x-p|)^{-N}$ there and has rapid tails outside. In the column formula of Lemma 3.3, convolution by $\check A$ preserves these bounds up to an $O_N(\ell^{-N})$ tail on $2I$ by its absolute moments. The exterior factor $w(x,p)$ has the displayed difference bound and multiplies a bounded rapidly decreasing column. This proves the claim including border entries. For inputs supported in $I$, outputs outside $2I$ have norm at most $C_N(L/\ell)^N$ times the input norm in each model, by block summation. The same statements apply to adjoints by taking adjoints of the compression and reversing the tail estimate.

For a real bump $\psi\in C_c^\infty((-1,1))$ positive on $[-2/3,2/3]$, divide $\psi(x/\ell-j)$ by $(\sum_k\psi(x/\ell-k)^2)^{1/2}$. The resulting $\zeta_j$ have bounded overlap and
\[
\sum_j\zeta_j^2=1,\qquad \sup_x\sum_j|\zeta'_j(x)|^2\le C\ell^{-2}.
\]
Use endpoint values on the borders. Then
\[
\left(\sum_j\|[T,\zeta_j]X\|^2\right)^{1/2}\le C(L/\ell)\|X\|.
\]
Indeed subtract the same scalar $\zeta_j(x_i)$, $x_i\in Q_i$, on both sides of each block $T_{ik}$. The $\ell^2_j$ norm of the resulting suprema on $Q_i\cup Q_k$ is bounded by $C(1+|i-k|)L/\ell$ by integrating the derivative vector over their convex hull. Block summation proves the estimate, also for $T^*$. Applying the model lower bound to each $\zeta_jX$ and taking the square sum gives
\[
c_*\|X\|\le\|TX\|+C\big(L/\ell+\ell^{-1}+(L/\ell)^2\big)\|X\|.
\]
Increasing $C_*$ absorbs the error. The identical bound for $T^*$ gives dense range, while the first gives closed range and injectivity.

\textbf{Decay and Bloch realization.} For fixed $j$ let $X_R$ multiply block $i$ in either space by $\min(|i-j|,R)$. Every iterated commutator of $T$ with $X_R$ is uniformly bounded in $R$ by the block estimate, since each difference costs at most $|i-k|$. For $\mathcal V=T^{-1}$ iterate $[X_R,\mathcal V]=-\mathcal V[X_R,T]\mathcal V$ by the product rule. The $ij$ block of the $N$th commutator is $|i-j|^N\mathcal V_{ij}$ once $R\ge |i-j|$, proving line decay.

Lift periodic coefficients and both border sets to the line. Translation by $\beta$ commutes with $T$ and hence with $\mathcal V$. Choose a repeating partition with $n=\lfloor\beta/L\rfloor$ equal blocks per period when $\beta\ge L$. For phase $\vartheta$ sum the blocks $i,j+kn$ over $k\in\mathbb Z$ with factors $e^{ik\vartheta}$, identifying translates. Both sums converge absolutely with arbitrary cyclic decay by using two extra powers. Absolute convergence permits multiplying the series, giving both inverse identities for every phase. Each periodized convolution acts by its multiplier on frequencies $(2\pi j+\vartheta)/\beta$, by integrating over the lifted line with principal values at the diagonal. Phase $\pi$ gives the antiperiodic operator. If $\beta<L$ the history is constant and Lemma 3.4 applies directly to the discrete frequencies. \hfill$\square$

\subsection*{Lemma 3.7 (Schur-Complement Operator and Kernel Estimates)}

In the range of Lemma 3.6 set
\[
\mathcal V_{\sigma,L}=T_{\sigma,L}^{-1},\qquad
U_\sigma=P_LE_\sigma\mathcal V_{\sigma,L}\mathcal B_\sigma P_L,\qquad
\epsilon_L=L^{-1/2}.
\]
Then $\|U_\sigma\|_{2\to2}\le C\epsilon_L$, and for all integers $i,j,N\ge0$,
\[
|\partial_x^i\partial_y^j U_\sigma(x,y)|
\le C_{ijN}\epsilon_L L^{-1-i-j}
(1+d_\beta(x,y)/L)^{-N}.
\]
This holds for the periodic scalar and antiperiodic electron kernels, and on the lifted line with Euclidean distance.

\textbf{Proof.} On a constant background $\sigma=\eta$ the bulk coupling has symbol
\[
\mathsf B_\eta(\xi)=v c_\delta(R_{\rm eff}(\xi)-r_0)+\eta c_\delta K_{\rm odd}(\xi).
\]
Hence $\mathcal B_{\rm bulk}\mathbf1=0$ exactly. Constants here are tested on the lift. For varying histories the decomposition in Lemma 3.6 gives $|(\mathcal B_\sigma\mathbf1)_{\rm bulk}(x)|\le Cb_\sigma(x)$ and bounded border entries.

Write $S_L(t)=L^{-1}\check P(t/L)$ for the kernel of $P_L$ and $w_N(t)=(1+|t|/L)^{-N}$. Scaling $\zeta=L\xi$ in Fourier inversion gives
\[
|\partial_t^j(K_{\rm odd}S_L)(t)|\le C_{jN}L^{-2-j}w_N(t),\qquad
|\partial_t^j((R_{\rm eff}-r_0)S_L)(t)|\le C_{jN}L^{-3-j}w_N(t).
\]
Indeed the rescaled symbols times $P(\zeta)$ are $O(L^{-1})$ and $O(L^{-2})$ in every $C^k$ on fixed support by Lemma 3.1, allowing arbitrary integrations by parts. The $L^{-2}$ bound is sharp for $\kappa_1\ne0$ since the leading kernel is $-(\kappa_1/r_0)L^{-2}\check P'(t/L)$.

Let $\mathcal N_y=\mathcal B_\sigma P_L(\cdot,y)$. Convolving the bounds for $D_A$ in Lemma 3.6 with $|\partial^j S_L|\le C_{jN}L^{-1-j}w_N$ gives
\[
\begin{aligned}
|\partial_y^j\mathcal N_y^{\rm bulk}(x)|
&\le C_{jN}(L^{-1-j}b_\sigma(x)+L^{-2-j})w_N(x-y),\\
|\partial_y^j\mathcal N_y(q)|
&\le C_{jN} L^{-1-j}w_N(q-y),\qquad q\in B_\sigma .
\end{aligned}
\]
The trace estimate uses the absolute moments of the $Q_e$ row. Each block meets at most one flip, so $\int_{Q_k} b_\sigma^2\le C$ by integrating the inverse square distance envelope for that flip and the nearest exterior flip on each side. The $L^{-2-j}$ term costs only $O(L^{-3/2-j})$ in block norm. Thus, writing $d(x,Q_k)$ for distance to a block and $\mathcal W_x=(P_LE_\sigma)(x,\cdot)$,
\[
\begin{aligned}
\|\mathbf1_{Q_k}\partial_y^j\mathcal N_y\|_{Y_\sigma}
&\le C_{jN}L^{-1-j}w_N(d(y,Q_k)),\\
\|(\partial_x^i\mathcal W_x)\mathbf1_{Q_k}\|_{X_\sigma^*}
&\le C_{iN}L^{-1/2-i}w_N(d(x,Q_k)).
\end{aligned}
\]
The second uses $P_Lj_p=0$. Integrating the square of the first at $j=0$ over $y\in Q_l$ bounds the squared Hilbert--Schmidt norm by $C_N L^{-1}(1+d_b(k,l))^{-N}$. Block summation yields $\|\mathcal B_\sigma P_L\|_{2\to Y_\sigma}\le C\epsilon_L$. Differentiating $\mathcal W_x\mathcal V_{\sigma,L}\mathcal N_y$ in row and column norms and inserting blocks on both sides of the inverse gives the line estimate by Lemma 3.6 and summable convolution.

For a periodic history the two realizations are
\[
U_\sigma^{(0)}(x,y)=\sum_{n\in\mathbb Z}\widetilde U_\sigma(x,y+n\beta),\qquad
U_\sigma^{(\rm a)}(x,y)=\sum_{n\in\mathbb Z}(-1)^n\widetilde U_\sigma(x,y+n\beta),
\]
where the tilde denotes the lift. Lemma 3.6 justifies the products under periodization. For $\beta\ge L$ summing with two extra powers proves the circle estimate. For $\beta<L$ only the periodic zero mode can pass $P_L$, and $\mathsf B_\eta(0)=0$. Schur's test now gives the norm bound.

Finally, for $T_{\sigma,\infty}X=Y$ put $\psi=P_LE_\sigma X$. Lemma 3.3 gives the equivalent system
\[
(1+U_\sigma^{(\rm a)}H_{\rm a})\psi=P_LE_\sigma\mathcal V_{\sigma,L}Y,\qquad
X=\mathcal V_{\sigma,L}(Y-\mathcal B_\sigma P_LH_{\rm a}\psi).
\]
For sufficiently large $L$ the first operator is invertible by a Neumann series. The scalar factorization uses $U_\sigma^{(0)}$. \hfill$\square$

\subsection*{Lemma 3.8 (Contraction for the secondary scalar factorization)}

Fix $0<\lambda,\nu<1$ and put $\epsilon_L=L^{-1/2}$, $w_F=(1+d_\beta(\cdot,F)/L)^{-\nu}$ for closed $F$. Use the periodic norm
\[
\|h\|_{X_L(w)}=\sup_x\frac{|h(x)|}{w(x)}
+\sup_{0<d_\beta(x,y)\le L}
\frac{|h(x)-h(y)|}{w(x)(d_\beta(x,y)/L)^\lambda},
\qquad X_L=X_L(1).
\]
For $L$ sufficiently large and $D\ge C_*L$, there is a unique small real periodic phase satisfying
\[
\sin\phi(x)=\int_{\mathbb T_\beta} U_{\rm per}(x,y)
 e^{H_0\phi(x)-H_0\phi(y)}\cos\phi(y)\,dy,
\qquad p_\sigma=e^{-H_0\phi_\sigma}.
\]
It obeys
\begin{equation}
p_\sigma\sin\phi_\sigma=U_{\rm per}(p_\sigma\cos\phi_\sigma),
\qquad \|\phi_\sigma\|_{X_L}\le C\epsilon_L,\qquad
\frac{p_\sigma(y)}{p_\sigma(x)}
\le C(1+d_\beta(x,y)/L)^{C\epsilon_L}.
\tag{3.1a}
\end{equation}
Here $U_{\rm per}=U_\sigma^{(0)}$ and $U_{\rm a}=U_\sigma^{(\rm a)}$ sum the same lifted kernel $\widetilde U_\sigma(x,y+n\beta)$ with coefficients $1$ and $(-1)^n$, respectively.

\textbf{Proof.} For $w=w_F$, or $w=1$ with $\nu=0$, and $t=d_\beta(x,y)/L$, one has
\[
|H_0h(x)-H_0h(y)|\le C w(x)\|h\|_{X_L(w)}
\begin{cases}
t^\lambda,&t\le1,\\
(1+t)^\nu[1+\log(1+t)],&t>1.
\end{cases}
\]
Scale $L$ to one. At distance $r$ the kernel and its derivative are $O(1/r)$ and $O(1/r^2)$. For $t<1/4$ subtract $h(x)$ globally. Within $2t$ of $x$, subtract also the value at $y$ at the second pole. Its kernel has bounded principal integral there by comparable boundary distances. This gives $Ct^\lambda$ in units of $w(x)\|h\|_{X_L(w)}$. The remainder is bounded by
\[
Ct\int_{2t}^1 r^{\lambda-2}\,dr+
Ct\int_1^\infty r^{\nu-2}\,dr
\]
by $w(z)\le w(x)(1+d_\beta(x,z))^\nu$. Subdivision covers $1/4\le t\le1$. For $t>1$ subtract local values within $1/4$ of each pole. Out to $3t$ the remaining integrals cost $C(1+t)^\nu[1+\log(1+t)]$, and beyond use $Ct\int_{3t}^\infty r^{\nu-2}\,dr$.

Let $\mathcal F_U$ denote the integral in the equation and $\mathcal T_U=\arcsin\mathcal F_U$ on the branch through zero. On $\|\phi\|_{X_L}\le A\epsilon_L$, the exponential is bounded by $C(1+t)^\tau$, $\tau=CA\epsilon_L$. Its relative change when $x$ moves a distance $h\le L$ is $O(A\epsilon_L(h/L)^\lambda)$. In $D\mathcal F_U(\phi)[k]$ the cosine is replaced by
\[
\cos\phi(y)[H_0k(x)-H_0k(y)]-\sin\phi(y)k(y).
\]
In units of $w(x)\|k\|_{X_L(w)}$ this costs at most $C(1+t)^\nu[1+\log(1+t)]$, and its local difference in $x$ costs $C(h/L)^\lambda$. Lemma 3.7 gives, with $r=|x-y|/L$ on the lift,
\[
|\widetilde U|+L|\partial_x\widetilde U|
\le C_N\epsilon_L L^{-1}(1+r)^{-N}.
\]
Thus the integral and difference bounds use only the integrability of $(1+r)^{-N+\tau+\nu}[1+\log(1+r)]$. Since the first two derivatives of $\arcsin$ are bounded on $[-1/2,1/2]$,
\[
\|\mathcal T_U(\phi)\|_{X_L}\le C_1\epsilon_L,\qquad
\|D\mathcal T_U(\phi)[k]\|_{X_L(w)}\le C_2\epsilon_L\|k\|_{X_L(w)}.
\]
Take $A=2C_1$, then $L$ with $\tau<1/4$ and $C_2\epsilon_L<1/2$. Banach's theorem gives the fixed point. Uniqueness extends to a fixed small ball where the growth exponent stays below $1/4$. The unweighted estimate yields (3.1a). \hfill$\square$

\subsection*{Lemma 3.9 (Weighted H\"older localization and four-endpoint relative stability)}

Let $Z_\sigma=A_\sigma\cup B_\sigma$. For the histories $00,11$ agreeing off $E=I\cup J$, put $F=\partial I\cup\partial J$. The digits $0,1$ prescribe spins $+1,-1$, respectively. Uniformly in the exterior history $\eta$,
\[
\|\phi_\sigma\|_{X_L(w_{Z_\sigma})}\le C\epsilon_L,\qquad
\|\phi_{00}-\phi_{11}\|_{X_L(w_F)}\le C\epsilon_L.
\]
The first assertion means $\phi_\sigma=0$ if $Z_\sigma$ is empty. With $t_q=d_\beta(x,q)/L$,
\begin{equation}
\left|\log\frac{p_{00}(x)}{p_{11}(x)}\right|
\le C\epsilon_L\sum_{q\in F}
\frac{1+\log(2+t_q)}{(1+t_q)^\nu},
\qquad
\sup_{\beta,\eta,x}\left|\log\frac{p_{00}(x)}{p_{11}(x)}\right|
\le C\epsilon_L .
\tag{3.1b}
\end{equation}
In particular the ratio tends uniformly to one as $d_\beta(x,F)/L\to\infty$. At two admissible successive scales,
$\|\log p_{\sigma,2L}-\log p_{\sigma,L}\|_\infty\le C\epsilon_L$.

\textbf{Proof.} For blocks $Q_i$ of length in $[L,2L]$ write $1_i=\mathbf1_{Q_i}$, $n_{ij}=1+d_b(i,j)$ and $w_i=\sup_{Q_i}w$. Assign slots and points to their blocks. In the bulk,
\[
\mathcal B_\sigma1=-c-(Q_o+v\sigma Q_e)s.
\]
Freezing $s,m$ at $x$ gives zero outside the smoothed flips by $K_{\rm odd}(0)=0$ and $\sin\delta=vr_0\cos\delta$. The error is $O((1+d_\beta(x,Z_\sigma))^{-1})$ by the primary derivative bound within half the flip distance and the first absolute kernel moment outside. The rows $-[Q_es]_{B_\sigma}$ are bounded, so sparsity gives $\|1_i\mathcal B_\sigma1\|\le C(w_{Z_\sigma})_i$. Using $w_j\le Cw_i n_{ij}^\nu$ to sum the inverse blocks against the smoothing row of norm $O(L^{-1/2})$ (derivative $O(L^{-3/2})$) gives
$\|U_{\rm per}1\|_{X_L(w_{Z_\sigma})}\le C\epsilon_L$.
Iteration from zero using the weighted derivative bound proves the first assertion.

Abbreviate $00,11$ by $0,1$ and set $T_i=T_{\sigma_i,L}$, $\mathcal V_i=T_i^{-1}$, $\mathcal W_i=P_LE_i$, $\mathcal N_i=\mathcal B_iP_L$. The maps $P_X:X_1\to X_0$, $P_Y:Y_1\to Y_0$ copy the bulk and only common creation and annihilation slots, respectively, with zeros elsewhere. Then
\[
\mathcal V_0P_Y-P_X\mathcal V_1
=\mathcal V_0(P_YT_1-T_0P_X)\mathcal V_1.
\]
Since $P_Lj_p=0$, $\mathcal W_0P_X=\mathcal W_1$. Consequently, on the lift,
\[
\widetilde U_0-\widetilde U_1
=\mathcal W_0\mathcal V_0
\big[\mathcal N_0-P_Y\mathcal N_1+
(P_YT_1-T_0P_X)\mathcal V_1\mathcal N_1\big].
\]

For $\ell=\log(m_0/m_1)$ and $r=d_\beta(x,E)\ge 4$, differentiating the cotangent integral gives
$|\ell'(x)|\le C\min(r^{-1},|E|r^{-2})$.
For $Q=Q_e$ or $Q_o$, with superscripts denoting histories,
\[
Q^{(0)}(x,y)-Q^{(1)}(x,y)=Q^{(1)}(x,y)(e^{\ell(y)-\ell(x)}-1).
\]
For $|x-y|\le r/2$ the last factor is $O(|x-y|/r)$. Otherwise use the separate tails. For the singular part $g$ of $M_Lj_p$ at a common slot, namely $K_1\delta_p$ cut off near $p$, use
\[
(Q^{(0)}-Q^{(1)})g=(e^{\ell(p)-\ell(x)}-1)Q^{(1)}g+
 Q^{(0)}[(1-e^{\ell(p)-\ell(\cdot)})g].
\]
Locally the factor in brackets cancels the principal value with a gain $O((1+d_\beta(p,E))^{-1})$. The first term multiplies the bounded jump and regular remainder by a factor vanishing at $p$. This also controls sampled rows by the local $H^1$ estimate after jump separation.

More explicitly, with $w=w_E$, these estimates give
\[
\begin{aligned}
\|1_i(P_YT_1-T_0P_X)1_j\|&\le C_N w_i n_{ij}^{-N},\\
\|1_i\partial_y^k(\mathcal N_0-P_Y\mathcal N_1)(\cdot,y)\|
&\le C_{k,N}L^{-1-k}w_i n_{iy}^{-N}.
\end{aligned}
\]
Within $4L$ of $E$ use the individual bounds. At distance $r_i>4L$ from $E$, local coefficients and slots agree within $r_i/2$ of the output block. The first absolute moments bound the local operator difference by $C/r_i$, with any fixed block power by the rapid tails. For a smoothing column of height $O(L^{-1-k})$ this gives $O(L^{-1/2-k}/r_i)$, sufficient since $\sqrt L/r_i\le Cw_i$. In products leaving this neighborhood at least one factor spans a distance $\gtrsim r_i$. Its rapid decay supplies $w_i$ with any prescribed block power left over. For a convolution spanning $R\ge L$ the column bound follows from $C_M\sqrt L R^{-M}\|\partial^k P_L(\cdot,y)\|_1\le C_{M,k}\sqrt L R^{-M}L^{-k}$. In particular the changed odd term $\sigma\cos\delta\,K_{\rm odd}P_L$ of the frozen coupling is included.

Using $w_j\le Cw_i n_{ij}^\nu$ in the resolvent formula now gives
\[
|\partial_x^h\partial_y^k(\widetilde U_0-\widetilde U_1)(x,y)|
\le C_{h,k,N}\epsilon_L L^{-1-h-k}
 w_E(x)(1+|x-y|/L)^{-N}.
\]
This estimate holds also for changes on a single arbitrary arc, since only local slot counts enter. In Lemma 3.8 replacing $U$ in the integral by this difference puts $w_E$ on the output, also for local differences by the derivative bound. Subtract the fixed point equations and absorb the $C_2\epsilon_L$ term to obtain $\|\phi_0-\phi_1\|_{X_L(w_E)}\le C\epsilon_L$. Outside $E$, $d_\beta(x,E)=d_\beta(x,F)$. Inside, $d_\beta(x,Z_{\sigma_i})\ge d_\beta(x,F)$, so the individual estimates give the $w_F$ bound. Pairs straddling an endpoint have $w_F\asymp1$.

Apply $-H_0$ to the difference, subtracting its local value within $L$. Elsewhere dominate $w_F$ by the four point weights. For $t_q\ge2$ split the scaled radius at $t_q/2,2t_q$. The three bounds are $Ct_q^{-\nu}\log t_q$, $Ct_q^{-1}\int_0^{3t_q}(1+t)^{-\nu}dt$ and $C\int_{2t_q}^\infty t^{-1-\nu}dt$. For $t_q<2$ the last estimate beyond radius four suffices. This proves (3.1b).

For scale consistency let $q_L+iw_L=p_{\sigma,L}e^{i\phi_{\sigma,L}}$ and use bars for period averages. The logarithm has only nonnegative frequencies. Hence $\bar q_L+i\bar w_L=e^{i\bar\phi_{\sigma,L}}$ and $q_L=\bar q_L-H_0w_L$. Let
\[
T_* = T_{\sigma,L}^{\rm per}+\mathcal B_\sigma P_LH_0P_LE_\sigma,
\qquad \zeta=E_\sigma T_*^{-1}\mathcal B_\sigma1 .
\]
Here $T_*$ uses the full periodic transform (zero multiplier at zero). It is scale independent and invertible by Lemma 3.7 and the small perturbation bound. From $w_L=U_{\rm per}q_L$ we obtain
\[
w_L/\bar q_L=P_L\zeta,\qquad q_L/\bar q_L=1-H_0P_L\zeta,\qquad
\tan\bar\phi_{\sigma,L}=\bar\zeta .
\]
Both sides of the first identity solve $(1+U_{\rm per}H_0)h=U_{\rm per}1$. Thus $\bar q_L$ is scale independent and $q_{2L}=P_{2L}q_L$ by $P_{2L}P_L=P_{2L}$. Integrating $q_L(y)/q_L(x)-1$ against this mass-one kernel gives $O(\epsilon_L)$ by Lemma 3.8 and $|e^u-1|\le |u|e^{|u|}$. Since $\log\cos\phi=O(\epsilon_L^2)$ the claimed bound follows and sums geometrically. \hfill$\square$

\textbf{Remark (Drift of an individual weight).} An asymmetric period can have $\bar\phi\ne0$. To see this, fix a large period $T$ and take $\sigma=1-2\mathbf1_{(0,d)}$ with both gaps large. Suppose $\bar\phi=0$. Then $\bar\zeta=0$. Set
\[
g+ik=m e^{i\theta}[\zeta+i(H_0\zeta-1)],\quad f=R_{\rm eff}g,\quad
\bar\theta=-\pi a/2+\pi ad/T .
\]
The mean of the product is $-ie^{i\bar\theta}$ by Fourier support. Thus $\bar f=r_0\sin\bar\theta$, $\bar k=-\cos\bar\theta$. The equation for $\zeta$ gives $-k+K_{\rm odd}g+v\sigma f=\Lambda\delta_0$ for a scalar $\Lambda$, and $f(d)=0$. With the periodic $\mathscr D_0$ set to zero at frequency zero, $k=H_0g+\bar k$, so
\[
(\mathscr D_0+v)f=2v\mathbf1_{(0,d)}f+\Lambda\delta_0+\bar k .
\]
Write $C_T$ for the kernel of $(\mathscr D_0+v)^{-1}$. Eliminate $\Lambda$ by averaging. For $F_d(u)=f(du)$, $0<u\le1$,
\[
\begin{aligned}
F_d(u)={}&-\cos\bar\theta/v+
T(vr_0\sin\bar\theta+\cos\bar\theta)C_T(du)\\
&+2vd\int_0^1[C_T(d(u-w))-C_T(du)]F_d(w)\,dw .
\end{aligned}
\]
On $0<t<T$ the kernel equals
\[
\frac1{vT}+\int\left(\frac{e^{-Et}}{1-e^{-ET}}-\frac1{ET}\right)d\mu_v(E),
\]
by Fourier expansion and the rank-one resolvent identity for the local measure $\mu_v$ of $h+v|e_0\rangle\langle e_0|$. The singularity at $E=0$ is removable. Bounded support gives analytic branches up to the jump. Thus the integral operator is analytic for $0<d<T$ in Hilbert--Schmidt norm and $O(d)$ at zero. Analytic Fredholm theory gives a meromorphic solution, including $F_d(1)$ by the equation itself. As $d\downarrow0$ the coefficient of $C_T(du)$ tends to zero and $F_d(1)\to-\sin\delta/v\ne0$. Thus outside a discrete set of zeros and poles, even with both gaps large, the constraint contradicts the zero-mean assumption.

Repeat such a nonzero-mean period $N$ times on half a circle, keeping the other half constant. Comparison on each half with its periodic continuation gives phase error $O((1+r/L)^{-\nu})$ at distance $r$ from the joins by the arc estimate and uniqueness. Its Hilbert integral outside radius $L$ at a join is bounded, as is the inner principal value of the actual phase. At the start of the repeated half,
$\log p_\sigma(0)=(\bar\phi/\pi)\log N+O_T(1)$.
Indeed the mean integrates against the cotangent to give the logarithm, while the mean-zero part contributes $O_T(j^{-2})$ on period $j\ge2$ by kernel differentiation. This drift cancels in (3.1b).

\subsection*{Lemma 3.10 (The second-order block algebra and the secondary inverse)}

For $t>1$ write $\|A\|_{\mathfrak A_t}=\sup_{i,j}n_{ij}^t\|1_iA1_j\|_{2\to2}$. Put $C_\phi=\cos\phi$, $S_\phi=\sin\phi$, $\mathcal U=p^{-1}U_{\rm a}p$ and $V=\mathcal U C_\phi-S_\phi$. For $f=p(C_\phi-S_\phi H_{\rm a})z$ one has
\[
\begin{aligned}
p^{-1}(1+U_{\rm a}H_{\rm a})f&=\mathcal Zz,\qquad
\mathcal Z=C_\phi+\mathcal U S_\phi+VH_{\rm a},
\\
\mathcal Z^{-1}&=1+\mathcal P,\qquad
\|\mathcal P\|_{\mathfrak A_2}\le C\epsilon_L .
\end{aligned}
\]

\textbf{Proof.} Multiplication by $pe^{i\phi}$ preserves positive antiperiodic frequencies, and its conjugate preserves negative ones. Thus $H_{\rm a}f=p(S_\phi+C_\phi H_{\rm a})z$, proving the identity. For the lifted kernel $W=p^{-1}\widetilde U p C_\phi$, (3.1a) gives $\int_{\mathbb R}W(x,y)\,dy=S_\phi(x)$. Consequently
\[
VH_{\rm a}z(x)=\int_{\mathbb R} W(x,y)
[H_{\rm a}z(y)-H_{\rm a}z(x)]\,dy
\]
in $L^2$ with antiperiodic extension. Nearby we retain the principal value in $-S_\phi H_{\rm a}$. Schur's test and $\|H_{\rm a}\|=1$ give block norm $C\epsilon_L$.

In fact it suffices that $|W(x,y)|\le C\epsilon_LL^{-1}(1+|x-y|/L)^{-t}$ for some $t>3$. At block separation $R=d_\beta(Q_i,Q_j)\ge4L$, restrict first to $|x-y|<R/2$. For input supported in $Q_j$ the two cosecant kernels differ by at most $C|x-y|/R^2$. The first moment of $|W|$ is at most $C\epsilon_LL$, giving block norm $C\epsilon_LL^2/R^2$. On the complement both Schur integrals of the periodized absolute tail are bounded by $C\epsilon_L(1+R/L)^{1-t}$, as is the subtracted row mass. Applying the $L^2$ Hilbert bound gives
\[
\|1_iVH_{\rm a}1_j\|\le C\epsilon_L n_{ij}^{-2}.
\]
The remaining terms $C_\phi-1$ and $\mathcal U S_\phi$ are $O(\epsilon_L^2)$ in $\mathfrak A_2$. For every $t>1$, $\sum_k n_{ik}^{-t}n_{kj}^{-t}\le C_t n_{ij}^{-t}$ since one distance is at least half the total and the other factor is summable. This proves the algebra bound uniformly on lines and circles. The Neumann series in $\mathfrak A_2$ proves the claim. \hfill$\square$

\subsection*{Lemma 3.11 (Recovery of the physical propagator)}

Let $G_\sigma(i,j)$ give the bulk value or creation coefficient at $i$ due to a bulk point source or unit annihilation constraint at $j$ in physical coordinates. For fixed sufficiently large $L$, put $M_\sigma=m_\sigma p_\sigma$. Then
\begin{equation}
G_\sigma^\#(i,j)=\frac{M_\sigma(j)}{M_\sigma(i)}G_\sigma(i,j),
\qquad |G_\sigma^\#(i,j)|\le\frac{C_L}{1+\mathfrak d_\beta(i,j)} .
\tag{3.2}
\end{equation}
For separated bulk points,
\begin{equation}
G_\sigma(x,y)=\frac{M_\sigma(x)}{M_\sigma(y)}
\frac{\rho_v(0)\sigma(x)\sigma(y)}
 {(\beta/\pi)\sin(\pi(x-y)/\beta)}
[1+e_\sigma(x,y)],
\tag{3.3}
\end{equation}
where, uniformly over admissible sparse histories,
\begin{equation}
\lim_{r\to\infty}
\sup_{\substack{\beta,\sigma,x,y\\
\min\{d_\beta(x,Z_\sigma),d_\beta(y,Z_\sigma),\mathfrak d_\beta(x,y)\}\ge r}}
|e_\sigma(x,y)|=0 .
\tag{3.3a}
\end{equation}

\textbf{Proof.} For $\beta<L$ the spacing condition $D\ge C_*L$ forces $\sigma$ constant (with $M_\sigma$ constant), so $|G_\sigma|\le1$ and $\mathfrak d_\beta\le L/\pi$, making (3.2) immediate; henceforth assume $\beta\ge L$. Write $\mathcal V=T_{\sigma,L}^{-1}$ and define the normalized output maps
\[
\mathcal Y_L(u_0,\alpha)=(Q_eM_LE_\sigma(u_0,\alpha),\alpha),\quad
\mathcal Y_Hh=(-Q_e(sh),0),\quad
\mathcal L=(\mathcal Y_H-\mathcal Y_L\mathcal V\mathcal B_\sigma)P_L.
\]
For a normalized unit constraint solve with $\mathcal V$ directly. For a normalized bulk source at $y$ first insert $j_y$, then apply $\mathcal V$ to
\[
\binom{\delta_y-[J_L+(Q_o+v\sigma Q_e)M_L]j_y}
 {-[Q_eM_Lj_y]_{B_\sigma}} .
\]
The first entry is regular. Use symmetric values at jumps. Write $X_j$ for the low projection $P_L$ of the reconstructed local solution and $Y^{\rm loc}_{ij}$ for its output, including $Q_eM_Lj_y$ on the bulk line. Since $P_Lj_y=0$, the full low projection solves $(1+U_{\rm a}H_{\rm a})\psi=X_j$, and the correction to the solution is $-\mathcal V\mathcal B_\sigma P_L H_{\rm a}\psi$. Woodbury substitution gives
\[
\frac{m(j)}{m(i)}G_\sigma(i,j)
=Y^{\rm loc}_{ij}+\mathcal L_iH_{\rm a}(1+U_{\rm a}H_{\rm a})^{-1}X_j .
\]
For each fixed $t>3$,
\[
|Y^{\rm loc}_{ij}|\le C_{L,t} n_{ij}^{-t},\quad
\|1_kX_j\|_2\le C_{L,t}n_{kj}^{-t},\quad
\|\mathcal L_i1_k\|\le C_{L,t} n_{ik}^{-t}.
\]
Indeed the regular source column has this decay by the lift estimates. After jump separation regular evaluation costs the local $H^1$ norm. The bounds follow by block convolution with $\mathcal V$ and the smoothing maps.

Set $z_j=\mathcal Z^{-1}[(p(j)/p)X_j]$. By (3.1a) and Lemma 3.10,
\[
\|1_kz_j\|_2\le C_L n_{kj}^{-2},\qquad
G_\sigma^\#(i,j)=\frac{p(j)}{p(i)}Y^{\rm loc}_{ij}
+\mathcal L_i\left[\frac p{p(i)}(S_\phi z_j+C_\phi H_{\rm a}z_j)\right].
\]
The single Cauchy kernel has block norm $\le C n_{ik}^{-1}$ by $L^2$ boundedness and direct integration off the diagonal. In $\sum_k n_{ik}^{-1}n_{kj}^{-2}$, blocks within half the separation of $j$ contribute $O(n_{ij}^{-1})$. Elsewhere the sum of $n_{kj}^{-2}$ alone has this bound. Convolution with the output row of exponent $t-\tau>2$ proves (3.2).

Along a sequence in (3.3a) pass to a subsequence with fixed signs. Translate to each point with consistent antiperiodic lifts. On fixed windows $\phi\to0$ and the ratios of $p,m$ to their center values tend to one by Lemmas 3.8--3.9 and the primary derivative bound. Thus $T_{\sigma,L}$ converges on fixed blocks in norm to its constant-background line model by truncating summable convolution tails. Apply the two-map identity of Lemma 3.9 with identifications restricted to a larger window. Between fixed blocks the interior difference tends to zero. Terms outside an intermediate radius $m$ are bounded by $C_L\sum_{k>m}(1+k)^{-2}$ using one inverse tail and uniform bounds on the remaining factors. This proves local inverse convergence. The same argument applies to $\mathcal Z^{-1}$ by Lemma 3.10. For $\mathcal Z$ itself first truncate $W$ by its Schur tails. On bounded differences $u$, $\beta^{-1}\csc(\pi u/\beta)-1/(\pi u)=O(|u|/\beta^2)$ after principal-value cancellation. Jump separation gives the same convergence for the source and output maps. Thus $z_y$ has a local $L^2$ limit $z^{\rm bulk}$ centered at the source and
$\sum_{d_b(k,y)>N}\|1_k z_y\|_1\le C_L/N$.

Write $R=\mathfrak d_\beta(x,y)$. From the first $N$ source blocks to fixed observation blocks the kernel divided by $H_{\rm a}(x,y)$ tends uniformly to one. The remaining blocks at distance $\ge R/2$ from $x$ contribute $O_L(1/(NR))$. Within $R/2$ of $x$ each $z_y$ block costs $O_L(R^{-2})$, giving $O_L((1+\log R)/R^2)$ locally in $L^2$ by the Hilbert block bound. Letting first $R$ and then $N$ grow yields
\[
H_{\rm a}z_y=H_{\rm a}(x,y)\left[\int_{\mathbb R}z^{\rm bulk}(u)\,du+o(1)\right]
\]
locally at $x$. After multiplication by $R$ the discarded output tail is bounded by $C_L\sum_{d_b(x,k)>N}n_{xk}^{1-t+\tau}$ since $n_{xy}\le n_{xk}n_{ky}$. Terms without $H_{\rm a}$ are $O_L(R^{-2})$ before multiplication.

For a constant sign $\eta$ we have
\[
\begin{aligned}
A_\eta(0)&=\eta(\cos\delta+vr_0\sin\delta)=\eta/\cos\delta,\\
B_\eta(\xi)&=v\cos\delta(R_{\rm eff}(\xi)-r_0)+\eta\cos\delta K_{\rm odd}(\xi),\qquad B_\eta(0)=0 .
\end{aligned}
\]
The total local response solves the unit point equation, so $\widehat X^{\rm bulk}=P(L\xi)/\tau_{\eta,L}(\xi)$ with $\tau_{\eta,L}=A_\eta+B_\eta\widehat K_L$. Since $\phi^{\rm bulk}=0$ and $\widehat U^{\rm bulk}=P(L\xi)^2 B_\eta/\tau_{\eta,L}=O(|\xi|)$, the multiplier of $\mathcal Z^{\rm bulk}$ extends to one at zero. Thus
\[
\int z^{\rm bulk}=\sigma(y)\cos\delta,\qquad
\mathcal L_x^{\rm bulk}1=-r_0s(x)=r_0\sigma(x)\cos\delta ,
\]
the inverse correction vanishing on constants. The coefficient after conversion to the signed chord is $r_0\cos^2\delta/\pi=\rho_v(0)>0$. This proves the relative asymptotic on every such sequence and hence its uniformity. \hfill$\square$

\subsection*{Lemma 3.12 (Four determinants and the continuous-time trace-class limit)}

For two nonadjacent cells the product $\mathcal K$ of the cross-cell responses is trace class and
\[
\log\Omega_{IJ}(\eta)=-2\log\det_{\rm F}(1+\mathcal K).
\]

\textbf{Proof.} Start with a finite lattice bath with even local measure and a time partition cut at all candidate flips. Set $V_\sigma=v\sigma$. Use the antiperiodic free contraction $G_0(t)=\int e^{-Et}(1+e^{-\beta E})^{-1}d\mu(E)$ for $0<t<\beta$ and $G_0(0^-)=-1/2$ for densities. The candidate creation and annihilation sets $A_*,B_*$ are disjoint since the exterior spin fixes each possible direction.

Use $k_*$ common slots, retaining the label of any moving column or row and padding absent pairs with unit entries. Let $C_\sigma$ place active delta sources, $P_\sigma$ select active rows from $B_*$ and $L_\sigma$ match inactive columns to rows, with zeros elsewhere. Write $G_B$ for $G_0$ sampled at $B_*$. With one interior node $t_j$ per interval of width $h_j$ and quadrature weights included in integration against $V_\sigma$, form
\[
\mathbb M_\sigma=
\begin{pmatrix}
1+G_0V_\sigma&0&-G_0C_\sigma\\
G_BV_\sigma&1&-G_BC_\sigma\\
0&P_\sigma&L_\sigma
\end{pmatrix}.
\]
Eliminate the middle coordinates (candidate values) and inactive slots, then expand the bulk identity by principal minors. In the order of nodes followed by active slots, a subset $S$ contributes
\[
\left(\prod_{j\in S} h_j V_\sigma(t_j)\right)
\det G_0(S\cup B_\sigma,S\cup A_\sigma)
\]
up to one ordering sign. Indeed changing signs on the active rows and columns cancels the two off-diagonal minus signs. Wick's rule gives precisely this expansion for the free-normalized ordered product of $1-h_jV_\sigma(t_j)n_0(t_j)$ and the flips, since the diagonal contracts $-n_0$. At fixed bath and $\beta$ the product error is $O(\sum_j h_j^2)$ by the bounded interaction-picture expansion.

Cut outside both cells and order like endpoints chronologically. For $k$ active pairs, grouping the alternating word into matched pairs gives Wick sign $+1$ for creation first and $(-1)^k$ for annihilation first by reversing each pair. The cut spin fixes this choice. A move preserves order. Each absent pair contributes cofactor sign $(-1)^{r+c}$ for its fixed row and column, since inactive pairs are matched in cell order. As $k$ changes additively, the signs factor by cell and cancel in the ratio.

Centering multiplies each trace by $\exp(\int V_\sigma/2)$, which cancels since $V_{00}+V_{11}=V_{10}+V_{01}$. Particle--hole symmetry gives $W_\beta=(D_\uparrow^c)^2$ in free normalization. For the changes $\Delta_I,\Delta_J$ from $00$, $\mathbb M_{11}=\mathbb M_{00}+\Delta_I+\Delta_J$. Taking determinants in $\mathbb M_{10}\mathbb M_{11}^{-1}\mathbb M_{01}=\mathbb M_{00}+\Delta_J\mathbb M_{11}^{-1}\Delta_I$ gives
\[
\frac{\det\mathbb M_{10}\det\mathbb M_{01}}
{\det\mathbb M_{00}\det\mathbb M_{11}}
=\det(1+\mathbb M_{00}^{-1}\Delta_J\mathbb M_{11}^{-1}\Delta_I).
\]

Embed the weighted bulk coordinates isometrically as step functions and extend by identity on their complement. On $L^2_{\rm a}\oplus\mathbb C^{B_*}\oplus\mathbb C^{k_*}$ the perturbations of identity converge in $\mathfrak S_2$ first as the mesh vanishes, then under weak approximation of $\mu$ by even atomic probability measures on $[-B,B]$. Here $|G_0|\le1$ gives dominated convergence for bulk kernels, rows and columns, and $A_*\cap B_*=\varnothing$ gives convergence at the fixed points. The finite traces $-\tfrac12\sum_j h_jV_\sigma(t_j)+\operatorname{Tr}(L_\sigma-1)$ converge as well. Hadamard's summable bound $C^{j+k}(j+k)^{(j+k)/2}(\beta v)^j/j!$ at order $j$ gives the bath limit of the Wick sums.

For $F$ in the bulk space plus point masses on $A_*$ and constraint data $b$, the limiting equation $\mathbb M_\sigma(f,h_*,u)=(G_0F,G_BF,b)$ reads
\[
f=G_0(F+C_\sigma u-V_\sigma f),\quad h_*=f|_{B_*},\quad
P_\sigma h_*+L_\sigma u=b .
\]
Write $A_h=\mathbb M_{\sigma,h}-1$ for the discrete and atomic approximants and $A=\mathbb M_\sigma-1$ for the limiting Hilbert--Schmidt operator. Since $A_h\to A$ in $\mathfrak S_2$ and $\operatorname{Tr}A_h\to t$, the finite identity $\det(1+A_h)=\det_2(1+A_h)e^{\operatorname{Tr}A_h}$ and $\mathfrak S_2$ continuity of $\det_2$~\cite{Simon2005} yield
\[
\det_2(1+A)=\lim_h e^{-\operatorname{Tr}A_h}\det\mathbb M_{\sigma,h}.
\]
By the Wick expansion above, the strict positivity of the electronic weights in Proposition 2.1, and the fixed ordering and centering factors, the right-hand side is strictly nonzero. Hence $\det_2(1+A)\ne0$, so $\mathbb M_\sigma=1+A$ is unconditionally invertible without requiring any sparse-grid scale restriction. Norm convergence $A_h\to A$ then gives eventual finite invertibility and operator-norm convergence $\mathbb M_{\sigma,h}^{-1}\to\mathbb M_\sigma^{-1}$.

Factor $\Delta_C=l_C r_C$ through $L^2(C)$ and the changed slots for $C=I,J$. The map $r_C$ reads the bulk restriction, relevant candidate values and column coefficients. For the physical change $(F,b)$ in potential, columns and constraints, $l_C$ returns $(G_0F,G_BF,b)$. Using interval averages for restriction gives strong convergence of $r_C$ and its adjoint with uniform bounds, while $l_C$ converges in $\mathfrak S_2$ by the kernel estimates. By finite-rank approximation
\[
r_I\mathbb M_{00}^{-1}l_J,\qquad r_J\mathbb M_{11}^{-1}l_I
\]
converge in $\mathfrak S_2$. These are physical responses since the first two equations recover the line and its values for the same source. Their product converges in trace norm to $\mathcal K$ by $\|AB-A'B'\|_1\le\|A-A'\|_2\|B\|_2+\|A'\|_2\|B-B'\|_2$. Finite-dimensional Sylvester reduction and trace-norm continuity prove the formula, with positive determinant by the ordering rule and Appendix~\ref{app:prob}. Taking the ratio before the limit leaves no diagonal trace correction. \hfill$\square$

\subsection*{Lemma 3.13 (Restoration of the four physical borders)}

For cells $I,J$ of lengths in $[D,C_{\rm g}D]$ with fixed $C_{\rm g}\ge1$ and center chord distance $R_*\gg D$, each effective border atom in a cross-cell trace has absolute weight at most $C_LD^a$ (where $C_L$ may depend on $C_{\rm g}$).

\textbf{Proof.} On entering a cell let $o,n$ denote the incoming and outgoing histories. Use the local difference $n-o$ at $I$ and its negative at $J$, since the loop passes from $00$ to $11$ at $I$ and back at $J$. In physical coordinates
\[
u_p^{\rm phys}=m(p)\alpha_p,\qquad b_q^{\rm phys}=m(q)b_q^{\rm norm}.
\]
For a physical output at $x$ sent to an input at $y$, (3.2) supplies $m_o(x)p_o(x)/(m_n(y)p_n(y))$. Write $u$ for the physical column coefficient, $f$ for the line and $\omega_{on}(x)=M_o(x)/M_n(x)$. The changes for $n-o$ are
\[
\begin{array}{c|c|c|c}
 &(\text{bulk},\text{row})&\text{surviving input}&\text{weight}\\ \hline
\text{add pair}&(-\delta_{p_n}u,f(q_n)-u)&(0,f(q_n))&\omega_{on}(q_n)\\
\text{delete pair}&(\delta_{p_o}u,u-f(q_o))&(\delta_{p_o}u,0)&\omega_{on}(p_o)\\
\text{move creation}&((\delta_{p_o}-\delta_{p_n})u,0)&(\delta_{p_o}u,0)&\omega_{on}(p_o)\\
\text{move annihilation}&(0,f(q_n)-f(q_o))&(0,f(q_n))&\omega_{on}(q_n)
\end{array}
\]
Indeed an incoming inactive slot has $u=0$, and a target inactive row changes only its decoupled coordinate. For a moved creation, the target inverse applied to $(-\delta_{p_n},0)$ in physical variables returns $(0,e_{p_n})$ exactly, since this is its own column. The other cell reads neither that coefficient nor any nonzero line. For a moved annihilation the incoming constraint gives $f(q_o)=0$ exactly. These cancellations hold between successive changes in every cyclic product. In particular neither $M_o(p_o)/M_n(p_n)$ nor $M_o(q_o)/M_n(q_n)$ occurs. The surviving normalized inputs before secondary conjugation are $m_o(q_n)f_o^{\rm norm}(q_n)/m_n(q_n)$ or $m_o(p_o)\alpha_{p_o}/m_n(p_o)$. Reversing direction interchanges addition and deletion and exchanges $o,n$ in the moving cases. Thus every atom uses $M_o/M_n$ at one position.

For either cell $[l,r]$ set $h(x)=(1+x-l)/(1+r-x)$. On that cell
\begin{equation}
\frac{M_{00}(x)}{M_{11}(x)}\asymp_L h(x)^a,\qquad
\frac{M_{00}(x)}{M_{11}(x)}+\frac{M_{11}(x)}{M_{00}(x)}
\le C_L(h(x)^a+h(x)^{-a}).
\tag{3.4}
\end{equation}
Indeed $\log(m_{00}/m_{11})=\pi aH_0[\varrho*(\mathbf1_I+\mathbf1_J)]$ and
$\pi H_0\mathbf1_{[l,r]}(x)=\log|\sin(\pi(x-l)/\beta)/\sin(\pi(x-r)/\beta)|$.
The other cell contributes $O(D/R_*)$. Smoothing replaces the endpoint logarithms by $\log(1+|x-l|)$ and $\log(1+|x-r|)$ up to bounded errors and a common constant by local integrability and chord comparability. Now apply (3.1b). At endpoints (3.4) costs $C_LD^a$, a relative $O_L(D^{-(1-a)})$ on the bulk scale $D$. \hfill$\square$

\subsection*{Lemma 3.14 (Closed loops and the limiting coefficient)}

For nonadjacent $I,J$ in grids of cell lengths in $[D,C_{\rm g}D]$ with fixed $C_{\rm g}$ and separation $R_{\rm sep}=d_\beta(I,J)$,
\begin{equation}
\lim_{\substack{D\to\infty\\ R_{\rm sep}/D\to\infty}}
\sup_{\beta,\eta,\ {\rm admissible\ grids}}
|c_\beta(I,J;\eta)-a^2|=0 .
\tag{3.5}
\end{equation}

\textbf{Proof.} Fix $L$ as above, independently of $D,\beta$. Chord comparability gives $D/R_*\to0$. On each cell $C$ take the positive measure $\mu_C$ with density $2vM_o/M_n$ and atoms equal to the absolute surviving weights of Lemma 3.13. Formula (3.4) and $a<1$ give $\mu_I(I),\mu_J(J)\le C_LD$. Each normalized cross-cell line costs $C_L/R_*$ by (3.2). In the cyclic integral for $\operatorname{Tr}\mathcal K^n$ the endpoint factors of successive lines give exactly these vertex weights up to signs. Thus for every $n\ge1$,
\[
|\operatorname{Tr}\mathcal K^n|\le
\left(\frac{C_L^2\mu_I(I)\mu_J(J)}{R_*^2}\right)^n
\le (C_L'D^2/R_*^2)^n .
\]
These integrals follow by composing Hilbert--Schmidt kernels, with absolute convergence by the same bound. The series $\sum_{n\ge1}(-1)^{n+1}z^n\operatorname{Tr}(\mathcal K^n)/n$ exponentiates to $\det_{\rm F}(1+z\mathcal K)$ near zero, hence by analyticity on a disk containing $1$ for small $D/R_*$. Terms of order at least two cost $O_L(D^4/R_*^4)$. In the first trace terms containing atoms cost $O_L((D^{1+a}+D^{2a})/R_*^2)$. Both bulk changes equal $-2v$, so
\[
\log\Omega_{IJ}=-2(2v)^2\int_I\int_J
G_{00}(x,y)G_{11}(y,x)\,dx\,dy+o(D^2/R_*^2).
\]

Put $x=l_I+u|I|$, $y=l_J+w|J|$. Uniformly $\mathfrak d_\beta(x,y)=R_*+O(D)$ and $\mathcal I_\beta(I,J)\sim |I||J|/R_*^2$. For fixed $0<u,w<1$, all distances to flips diverge. The two signed chords have opposite signs and each history has equal spins at the two points. Equations (3.3)--(3.3a) and (3.1b) thus give
\[
-R_*^2G_{00}(x,y)G_{11}(y,x)\longrightarrow
\rho_v(0)^2\left(\frac u{1-u}\right)^a\left(\frac{1-w}w\right)^a .
\]
Here $D/\beta\to0$ and the smoothing width is fixed. By (3.2) and (3.4) the left side is dominated by $C_L[u(1-u)w(1-w)]^{-\gamma}$ with $\gamma=(1+a)/2<1$. Dominated convergence and $w\mapsto1-w$ give
\[
\lim\frac{\log\Omega_{IJ}}{2\mathcal I_\beta(I,J)}
=(2v\rho_v(0))^2\left[\int_0^1u^a(1-u)^{-a}\,du\right]^2
=(2v\rho_v(0))^2\left(\frac{\pi a}{\sin(\pi a)}\right)^2=a^2 .
\]
Indeed $\mathrm B(1+a,1-a)=\Gamma(1+a)\Gamma(1-a)=\pi a/\sin(\pi a)$ and $2v\rho_v(0)=2vr_0/[\pi(1+v^2r_0^2)]=\sin(\pi a)/\pi$. This proves (3.5) along every admissible sequence. \hfill$\square$

\textbf{Completion of Theorem 1(1)--(2).} Since $v=J_z/4>0$, (3.5) gives the uniform upper bound $(1+a^2)/2<1$ at sufficiently large fixed spacing and relative separation. For $g=|J_\perp|/2>0$, Theorem 2.7 therefore yields
\[
0\le F_\beta^{zz}(\tau)\le\frac{C}{1+d_\beta(0,\tau)^2},
\qquad
\sup_{\beta>0}\chi_{\rm loc}^{zz}(\beta)\le \pi C .
\]
The second bound follows by integration on the two half-circles. In any zero-temperature limit the same decay holds on the half-line, excluding a zero-energy atom. Reflection symmetry and dominated convergence along the limit give $\chi_{\rm loc}(0)=2\chi_0^+<\infty$. \hfill$\square$

\subsection*{Proposition 3.15 (Extension to finite $C^4$ regularity)}

Theorem 1 remains valid if the even local measure has a density $\rho_0\in C^4((-E_0,E_0))$ with $\rho_0(0)>0$, under the same bounded-support hypothesis. This includes the half-filled isotropic hypercubic lattice in every even dimension $d\ge12$.

\textbf{Proof.} Fix $0<c_0<E_0$. On $[0,c_0]$ write $\rho_0(E)=\rho_0(0)+c_2E^2+c_4E^4+E^4g(E)$ with $g(E)\to0$. In $R_+(u)$ the exterior measure contributes an analytic odd function near zero. Polynomial division reduces the first three terms to odd powers and multiples of $u^{2j}\arctan(c_0/u)$, $0\le j\le2$. After subtracting the linear and cubic terms the last contribution is
\[
2u^5\int_0^{c_0}\frac{g(E)}{E^2+u^2}\,dE .
\]
Its $j$th derivative for $u>0$ is bounded by $C_ju^{4-j}\int_0^{c_0/u}|g(ut)|/(1+t^2)\,dt=o(u^{4-j})$. The same remainder bounds hold after Taylor expansion through order four of $1/R_+(u)$ by differentiation, since $r_0>0$. For its coefficients $s_j$ take $S_{\rm o}=\chi(\xi)(s_1+s_3\xi^2)$ with a small even smooth cutoff equal to one near zero, so $S_{\rm e}=1/R-|\xi|S_{\rm o}>0$. The identity $\mathscr D R_{\rm eff}=-H+K_{\rm odd}$ is exact.

After subtraction of smooth terms the low-frequency remainders of $R_{\rm eff},K_{\rm odd}$ have derivative bounds $C_j|\xi|^{\ell-j}$ with $\ell=4,5$, respectively. On $|\xi|\asymp h$ a smooth dyadic partition and $N$ integrations by parts give $C_Nh^{1+\ell}(1+h|x|)^{-N}$ for the inverse transform. Summing at $h=|x|^{-1}$ with $N>1+\ell$ gives
\[
\check R_{\rm eff}(x)=O(|x|^{-5}),\qquad
\check K_{\rm odd}(x)=O(|x|^{-6})
\]
at infinity, with one extra power per spatial derivative. At high frequency bounded support still gives $R_{\rm eff}(\xi)=|\xi|^{-1}+O(|\xi|^{-3})$ with symbol derivatives. Thus the logarithmic singularity, local smoothing and jump separation persist. By $m(y)/m(x)\le C(1+|x-y|)^{2a}$ the common block exponent is now $s=5-2a>3$ (write $s_\theta$ for $\sin\theta$ here).

For a single flip, $Q_e-R_{\rm eff}$ and $Q_o-K_{\rm odd}$ remain Hilbert--Schmidt. Within $|x-y|\le(1+|x|)/2$ the difference gains $C|x-y|/(1+|x|)$, and elsewhere its square is integrable by the exponent $s$. The Fredholm homotopy therefore applies unchanged, since $B_\eta(0)=0$ and the oriented real part is bounded below by $\cos\delta\min(1,\inf R_{\rm eff}/R)>0$. In the Wiener--Hopf argument $\arctan(vR)-\delta$ is Lipschitz and vanishes at zero, so the Cauchy integral after removal of the jump is bounded there by local subtraction. The factors retain modulus comparable to $|z|^b$ and tend to one at infinity. The weighted $L^2$ conditions are preserved by the summable conjugated kernels. Thus the same gluing proof applies, including the vanishing of the descending constant by
$r^b(\int_0^\infty e^{-2rx}(1+x)^{-2a}dx)^{1/2}\to0$
and of the ascending residue by $f(0)=0$. All Fourier divisions there are off zero. If $R_{\rm eff}g=0$, then $\widehat g$ is supported at zero, so the weighted condition allows at most a constant, which vanishes since $R_{\rm eff}(0)=r_0>0$.

On $L$-blocks $T_{\sigma,L}\in\mathfrak A_s$ uniformly. A separated $Q_e$ or $Q_o$ block is bounded by $CL(Ln_{ij})^{-s}$, and the same bound suffices for sampled rows and regularized columns by local smoothing and principal-value subtraction. For $\partial_y^j\mathcal B_\sigma P_L(\cdot,y)$ the block bound is $C_jL^{-1-j}n_{iy}^{-s}$. Indeed for convolution distances at most $L$, freeze the input at the output point. The constant term uses the flip envelope of Lemma 3.9, and the error is $O(L^{-2-j}n_{iy}^{-s})$ pointwise by the first moment and rapid decay of the differentiated cutoff. The truncation error is $O(L^{1-s}L^{-1-j}n_{iy}^{-s})$. For larger distances use $C\sqrt L L^{-s-j}n_{iy}^{-s}$ by convolving the tail with the rapidly decreasing smoothing column. Sampled rows contribute $CL^{-1-j}$ locally. Block integration in $y$ and summation give $\|\mathcal B_\sigma P_L\|\le CL^{-1/2}$. In the square partition at scale $\ell=\sqrt{LD}$ the commutator uses $\sum_n n^{1-s}<\infty$, and discarding blocks beyond $\ell$ costs $O((L/\ell)^{s-1})$. The local coefficient comparison uses only the first moment. The lower bounds for the operator and adjoint follow as before.

We prove inverse-closedness for real $s>1$. Let $S(A)$ be the larger of the maximal row and column sums of block norms. Splitting at block radius $N$ gives
\[
S(A)\le C_s(N\|A\|_{\rm op}+N^{1-s}\|A\|_{\mathfrak A_s})
\le C_s'\|A\|_{\rm op}^{1-1/s}\|A\|_{\mathfrak A_s}^{1/s}
\]
with $N$ the ceiling of $(\|A\|_{\mathfrak A_s}/\|A\|_{\rm op})^{1/s}$ for $A\ne0$, using $\|A\|_{\rm op}\le C_s\|A\|_{\mathfrak A_s}$. Splitting a product at half the separation gives $\|A^2\|_{\mathfrak A_s}\le C_s S(A)\|A\|_{\mathfrak A_s}$. For $T=T_{\sigma,L}$ choose $c'>0$ with $\|B'\|_{\rm op}\le q<1$, $B'=1-c'T^*T$. Dividing the squaring estimate by $q^{2^{j+1}}$ gives for $b_j=\|(B')^{2^j}\|_{\mathfrak A_s}/q^{2^j}$ the recursion $b_{j+1}\le C_s b_j^{1+1/s}$. Hence $\log^+ b_j=O((1+1/s)^j)$ and the dyadic powers are summable in the algebra. The product $\prod_{j\ge0}(1+(B')^{2^j})$ converges there to $(1-B')^{-1}$. Multiplication by $c'T^*$ proves the uniform inverse bound, independently of block dimensions. Absolute summability also permits the Bloch sums.

Two-sided smoothing now gives the estimate of Lemma 3.8 with $N=s$. In the comparison of Lemma 3.9 a conjugated kernel difference off the diagonal gains the factor
$\min(1,(1+|x-y|)/(1+d_\beta(x,E)))$
against the common envelope. On distances at most $L$ use the first moment as above. On longer paths transfer the weight from the changed factor to the output using
$1+d_\beta(x,E)/L\le(1+d_\beta(z,E)/L)(1+|x-z|/L)$
at each step. This reduces the decay exponent by at most $\nu$ on each traversed factor, including the changed kernel itself. Block convolution therefore gives the difference estimate with $N=s-\nu$. Choose $\tau<(s-3)/2$ in (3.1a). Both weighted contraction and the inhomogeneous difference integral converge since $s-\nu-\tau>1$. The kernel $W$ in Lemma 3.10 has exponent $s-\tau>3$, and the local rows and columns in Lemma 3.11 retain this exponent after conjugation. This proves (3.2)--(3.5) and the screening bounds. The remaining implications of Theorem 1 use no further density derivatives.

Finally, for dispersion $-2t\sum_{j=1}^d\cos k_j$ the Fourier transform of the local measure is $J_0(2tu)^d$. The one-dimensional integral is $O((1+|u|)^{-1/2})$ by removing intervals of radius $|u|^{-1/2}$ at the two stationary points and integrating by parts elsewhere. For $d\ge12$ this gives $\int |u|^4|J_0(2tu)|^d\,du<\infty$. Fourier inversion gives a $C^4$ density, even by translation of all momenta by $\pi$ and positive at zero by the regular patch through $(\pi/2,\ldots,\pi/2)$. \hfill$\square$

\section{Van Hove Singularity of the Half-Filled 2D Square Lattice: Proof of Theorem~2}
\label{app:vanhove}

\noindent\emph{Proof strategy.}---At the half-filled isotropic 2D square-lattice Van Hove singularity, the local density diverges logarithmically and the statically dressed propagator fails to lie in $L^1$, causing individual propagator lines to accumulate non-summable logarithmic drift across dyadic time scales. Using the exact elliptic resolvent and Schur-complement inverse kernel (Lemmas~4.1--4.2), we establish uniform physical-boundary invertibility and exponential Combes--Thomas localization on each dyadic shell (Lemmas~4.3--4.4). The key cancellation is a skew-adjoint commutator identity showing that left and right first-order drifts cancel pairwise up to summable $\epsilon_n^2$ remainders (Lemmas~4.5--4.6). Feeding the resulting closed-loop determinant bound $\log\Omega_{IJ}(\eta)\le CD^2/[R^2\log^2(e+R)]+Ce^{-cR/D}$ into Theorem~2.7 ($p=2$) yields super-inverse-square decay, while double telescoping of the finite first moment proves that the dressed two-flip weight stays strictly positive as $L\to\infty$ (Lemmas~4.7--4.9).

For $\varepsilon(\mathbf k)=-2t(\cos k_1+\cos k_2)$, $t>0$, the two logarithmic factors in
\[
0\le F_\beta^{zz}(\tau)\le
\frac{C_{t,v,g}}{(1+d_\beta(0,\tau)^2)\log^2(e+d_\beta(0,\tau))}
\]
come from the two oppositely directed electron lines in a conditional cross-ratio. Each line can accumulate a nonsummable first-order correction. Their cancellation in the loop also gives a strictly positive limiting two-flip weight.

We prove Theorem 2 for $e_0=|0\rangle$, $v=J_z/4>0$ and $g=|J_\perp|/2>0$. Isotropy concerns the hopping. As in Appendix~\ref{app:prob} we take the thermodynamic limit at fixed $\beta$. We use fixed microscopic time units. Electronic constants may depend on $t,v$.

\subsection*{Lemma 4.1. Free and statically dressed propagators}

With $L_\omega=\log(16t/|\omega|)$ and $\widehat G_0(\omega)=-i\operatorname{sgn}(\omega)R(\omega)$,
\begin{equation}
\begin{aligned}
R(\omega)&=\frac{2}{\pi\sqrt{\omega^2+16t^2}}
 K\left(\frac{4t}{\sqrt{\omega^2+16t^2}}\right)\\
&=\frac1{2\pi t}\left[L_\omega+
\frac{\omega^2}{64t^2}(1-L_\omega)+O((\omega/t)^4L_\omega)\right].
\end{aligned}\tag{4.1}
\end{equation}
For positive time at zero temperature,
\begin{equation}
G_0(\tau)=\frac{\log(16t\tau)+\gamma_{\rm E}}{2\pi^2t\,\tau}
+O\left(\frac{\log(t\tau)}{t^3\tau^3}\right),\qquad
G_{\pm v}(\tau)\sim\frac{2t}{v^2\tau\log(16t\tau)} .
\tag{4.2}
\end{equation}

\textbf{Proof.} Use the modulus convention $K(k)=\int_0^{\pi/2}(1-k^2\sin^2 u)^{-1/2}\,du$. The return moments of $h$ of orders $2j$ and $2j+1$ are $\binom{2j}{j}^2t^{2j}$ and zero, by counting closed walks. The series for $K$ gives
\[
m(z)=\langle e_0,(z-h)^{-1}e_0\rangle
=\frac{2}{\pi z}K(4t/z)
\]
by continuation from infinity. The imaginary-modulus transformation at $z=i|\omega|$ and the expansion
$K(\sqrt{1-u^2})=\log(4/u)+\tfrac14u^2(\log(4/u)-1)+O(u^4\log(1/u))$ give (4.1). Splitting the defining integral at $\sin u=|E|/(4t)$ gives, for $0<|E|<4t$,
\begin{equation}
\operatorname{Re}m(E+i0)=\frac{\operatorname{sgn}E}{2\pi t}K(|E|/4t),\qquad
\rho_0(E)=\frac1{2\pi^2t}K\left(\sqrt{1-E^2/(16t^2)}\right).
\tag{4.3}
\end{equation}
The real part tends to $\pm1/(4t)$ on the two sides of zero. For the potential $v|0\rangle\langle0|$ the local resolvent is $m_v=m/(1-vm)$. Thus, writing $L_E=\log(16t/|E|)$,
\begin{equation}
\rho_{\pm v}(E)=\frac{\rho_0(E)}{|1\mp vm(E+i0)|^2}
=\frac{2t}{v^2L_E}\bigl(1+O_{t,v}(L_E^{-2})\bigr).
\tag{4.4}
\end{equation}
The positive-time kernel is the Laplace transform of the positive-energy part of the local spectral measure. Any positive bound-state energy contributes exponentially little. Substituting $u=\tau E$ and using $\int_0^\infty e^{-u}\log u\,du=-\gamma_{\rm E}$ gives the free expansion and, with $\ell=\log(16t\tau)$,
\begin{equation}
G_{\pm v}(\tau)=\frac{2t}{v^2\tau}
\left(\ell^{-1}-\gamma_{\rm E}\ell^{-2}+O_{t,v}(\ell^{-3})\right).
\tag{4.5}
\end{equation}
Indeed, expand $(\ell-\log u)^{-1}$ on $|\log u|\le\ell/2$ with remainder $O(\ell^{-3}\log^2 u)$. The lower tail has length $e^{-\ell/2}$ and the upper tail is exponentially damped. Consequently
\begin{equation}
\int_2^T |G_v(\tau)|\,d\tau
=\frac{2t}{v^2}\log\log(16tT)+O_{t,v}(1),
\tag{4.6}
\end{equation}
so $G_v\notin L^1(2,\infty)$, whereas
\begin{equation}
\int_0^\infty \tau |G_v(\tau)|^2\,d\tau<\infty .
\tag{4.7}
\end{equation}
Here $R_+(0^+)=\infty$. For $\delta(\omega)=\arctan(vR(\omega))$, (4.1) gives
\begin{equation}
a(\omega)=1-2\delta(\omega)/\pi
=\frac{4t}{vL_\omega}+O_{t,v}(L_\omega^{-3}),
\tag{4.8}
\end{equation}
whence
\begin{equation}
2a(\omega)^2=\frac{32t^2}{v^2 L_\omega^2}+O_{t,v}(L_\omega^{-4}).
\tag{4.9}
\end{equation}
Lemma 4.9 determines the exponent from the weight itself. \hfill$\square$

\subsection*{Lemma 4.2. The inverse propagator and its dyadic tails}

Denote the band bound by $4t$ and use $B$ for the convolution below. In $\mathfrak h=\mathbb C e_0\oplus e_0^\perp$, write $h=\left(\begin{smallmatrix}0&u^*\\u&h_c\end{smallmatrix}\right)$. The Schur complement of $\partial_\tau+h_c$ gives $\mathscr D=G_0^{-1}=\partial_\tau+B$, where
\begin{equation}
\widehat B(\xi)=-\langle u,(i\xi+h_c)^{-1}u\rangle
=i\operatorname{sgn}\xi\left(R(\xi)^{-1}-|\xi|\right).
\tag{4.10}
\end{equation}
This bounded skew-adjoint convolution has $\widehat B(0)=0$. The spectral measure $\nu$ of $u$ for $h_c$ is even and
\begin{equation}
\frac{d\nu}{dE}=\frac{\rho_0(E)}{|m(E+i0)|^2}\sim\frac{2t}{\log(16t/|E|)}.
\tag{4.11}
\end{equation}
The real odd kernel $b$ of $B$ satisfies, for $|s|\ge1$,
\begin{equation}
|b^{(k)}(s)|\le\frac{C_k}{|s|^{k+1}\log(e+|s|)},\qquad k\ge0 .
\tag{4.12}
\end{equation}

\textbf{Proof.} The Stieltjes transform of $\nu$ is $z-1/m(z)$. Its symmetry and boundary values give (4.11) by inversion on the punctured band. Its limit at $i0^+$ is zero, excluding an atom there. Formula (4.10) follows with the Fourier convention $\widehat f(\xi)=\int e^{-i\xi s}f(s)\,ds$ and is $O(|\xi|^{-1})$ at infinity. For $s>0$,
$b(s)=-\int_{(0,\infty)}e^{-sE}\,d\nu(E)$. Differentiating and splitting at $E=s^{-1/2}$ gives (4.12) by (4.11) and exponential decay on the upper part.

Take a real, even smooth cutoff $\zeta$ equal to one on $[-1,1]$ and zero off $[-2,2]$. Put $b_r(s)=\zeta(s/r)b(s)$ and $\epsilon(r)=1/\log(e+r)$. On $\mathbb T_\beta$ use $b_r^\beta(s)=\sum_{j\in\mathbb Z}(-1)^j b_r(s+j\beta)$ and define $B^\beta$ by sampling (4.10) at $(2j+1)\pi/\beta$. Uniformly for $r\ge2$,
\begin{equation}
\begin{aligned}
\|B^\beta-B_r^\beta\|_{2\to2}&\le\|B-B_r\|_{2\to2}\le C\epsilon(r),\\
\int |s b_r(s)|\,ds&\le Cr\epsilon(r),\qquad
\int s^2|b_r(s)|^2\,ds\le Cr .
\end{aligned}\tag{4.13}
\end{equation}
The smooth and sharp cutoffs differ by $O(\epsilon(r))$ in kernel $L^1$ norm. By oddness it remains to bound the sine integral from $r$ to infinity. Up to $l=\max(r,|\xi|^{-1})$ use $|\sin(\xi s)|\le|\xi|s$. The remaining integral is bounded by $C|b(l)|/|\xi|$ by monotonicity of $-b$ on the positive axis. Both bounds are $O(\epsilon(r))$, with value zero at zero frequency. The moments follow by integration of (4.12).

Use $r_n$ locally for the dyadic lengths $2^nD$, and set $\epsilon_n=\epsilon(r_n)$. Comparison with the integral of $(\log D+s\log2)^{-2}$ gives
\begin{equation}
\sum_{n\ge0}\epsilon_n=\infty,\qquad
\sum_{n\ge0}\epsilon_n^2\le C/\log D\qquad(D\ge2).
\tag{4.14}
\end{equation}
\hfill$\square$

\subsection*{Lemma 4.3. Physical boundary conditions and uniform invertibility}

Cut $\mathbb T_\beta$ at the candidate times, with consecutive spacings in $[D,4D]$ and $\beta\ge64D$. Let $H^1_{\rm br}$ be the direct sum of interval Sobolev spaces, with the fermionic sign at the seam. For $D$ sufficiently large and $D\le r\le\infty$, the map
\[
\mathcal M_{\sigma,r}f=
\big((\partial_{\rm br}+B_r^\beta+v\sigma)f,\ \mathcal C_\sigma f\big),
\qquad B_\infty^\beta=B^\beta ,
\]
is bijective from $H^1_{\rm br}$ onto $L^2_{\rm a}\oplus\ell^2(\text{rows})$ with the uniform estimate (4.17) below. At ordinary points $\mathcal C_\sigma$ records $[f]_p=f(p^+)-f(p^-)$. It has no row at a falling flip $p\in A_\sigma$ and records both traces at a rising flip $p\in B_\sigma$.

\textbf{Proof.} The distributional derivative adds $\sum_p[f]_p\delta_p$ to $\partial_{\rm br}f$. A free jump supplies exactly the creation source. An annihilation requires continuity and zero value, hence two zero traces. Alternation makes the total number of rows equal to the number of cuts.

For a single rising flip on the line set
\[
A_s=\partial+sB+v\operatorname{sgn}x,\qquad
\operatorname{Dom} A_s=\{f\in H^1(\mathbb R):f(0)=0\},\quad 0\le s\le1 .
\]
Since $R(\xi)\le|\xi|^{-1}$,
\[
\operatorname{Re}\langle f',(\partial+sB)f\rangle
=\int |\xi|\left((1-s)|\xi|+s/R(\xi)\right)|\widehat f(\xi)|^2
\frac{d\xi}{2\pi}\ge\|f'\|_2^2.
\]
The potential contributes $-v|f(0)|^2=0$, giving
\begin{equation}
\|f'\|_2\le\|A_sf\|_2 .
\tag{4.15}
\end{equation}
Splitting at a sufficiently small fixed frequency in (4.10) gives $\|Bf\|_2\le(v/2)\|f\|_2+C_v\|f'\|_2$. Solving for the potential term and using (4.15) yields
\begin{equation}
\|f\|_{H^1}\le C_v\|A_sf\|_2 .
\tag{4.16}
\end{equation}
At $s=0$ the solution for data $F$ is $e^{-v|x|}\int_0^x e^{v|y|}F(y)\,dy$, bounded from $L^2$ into $H^1$ by exponential convolution on each half-line. Invertibility is open by norm continuity on the fixed domain and closed by (4.16) and the Neumann lemma. Thus $A_\uparrow=A_1$ is invertible.

For the adjoint, testing off the cuts first gives piecewise $H^1$ regularity. The boundary form is
\[
\sum_p\left(\overline{w(p^-)}f(p^-)-\overline{w(p^+)}f(p^+)\right).
\]
The two antiperiodic signs cancel at an uncut seam. Continuity forces continuity of $w$, zero traces leave both traces of $w$ free, and independent traces force both to vanish. Since $B^*=-B$, the falling model on $H^1(-\infty,0)\oplus H^1(0,\infty)$ is exactly $A_\downarrow=-A_\uparrow^*$. Its inverse has the same $L^2$ bound, and the equation controls the broken derivative. Constant backgrounds have multiplier modulus at least $v$.

By (4.13) all three line estimates persist for $B_D$. Choose smooth periodic $\chi_j$ with $\sum_j\chi_j^2=1$, bounded overlap, support intervals shorter than $D$ and $|\chi_j'|\le C/D$. Lift each support with its $2D$ neighborhood to the line, using the antiperiodic sign across the seam. The support meets at most one cut, and this lift contains the entire output of $B_D$ on $\chi_j f$. For homogeneous data at the cuts, multiplication preserves the conditions. The $\ell^2$ norm of $(\chi_j(x-s)-\chi_j(x))_j$ is at most $C\min(1,|s|/D)$. Minkowski's inequality gives
\[
\left(\sum_j\|[B_D^\beta,\chi_j]f\|_2^2\right)^{1/2}
\le\frac CD\int |s b_D(s)|\,ds\,\|f\|_2\le C\epsilon(D)\|f\|_2 .
\]
The derivative commutators cost $C/D$. Summing the squared line estimates and absorbing these errors gives a closed range and a uniform lower bound. The same argument on the adjoint domain excludes a cokernel. By (4.13), changing $D$ to $r$ in the convolution costs at most $C\epsilon(D)$ in operator norm. Prescribed rows lift by disjoint one-sided functions of fixed width. The local trace inequality now gives, for $\mathcal M_{\sigma,r}f=(F,b_{\rm rows})$,
\begin{equation}
\|f\|_{H^1_{\rm br}}+\|\operatorname{tr}f\|_{\ell^2}
\le C\left(\|F\|_2+\|b_{\rm rows}\|_{\ell^2}\right),
\tag{4.17}
\end{equation}
where $\operatorname{tr}$ records both traces at every cut. \hfill$\square$

\subsection*{Lemma 4.4. Localization and one-sided drift}

Let $N$ be maximal with $r_N\le\beta/32$, so $\beta/64<r_N\le\beta/32$. Write
\[
G_{\sigma,n}=(1,\operatorname{tr})^{\mathsf T}\mathcal M_{\sigma,r_n}^{-1}
\quad(0\le n\le N)
\]
for the inverse with both traces appended, and use $G_{\sigma,\infty}$ for the full inverse. The output space is $L^2_{\rm a}\oplus\ell^2(\text{traces})$. Let $P_U$ restrict outputs and $\iota_U$ insert row data and bulk sources on $U$, including endpoint coordinates. A bulk operator between inverses projects onto the bulk and inserts its result in the bulk. We use the corresponding convention for adjoints.

Only for $n<N$ put $K_n=B_{r_{n+1}}^\beta-B_{r_n}^\beta$. In a centered coordinate the kernel satisfies
\begin{equation}
K_n^*=-K_n,\qquad
\operatorname{supp}K_n\subset\{r_n\le|s|\le4r_n\},\qquad
|K_n^{(j)}(s)|\le C_j\epsilon_n r_n^{-1-j}.
\tag{4.18}
\end{equation}
The truncated inverses satisfy
\begin{equation}
\|P_U G_{\sigma,n}\iota_V\|\le C e^{-c d_\beta(U,V)/r_n}.
\tag{4.19}
\end{equation}
Their response to slowly varying inputs obeys (4.22) below.

\textbf{Proof.} Formula (4.18) follows from (4.12). Conjugate by $e^\phi$ with $\phi$ periodic and $|\phi'|\le c/r_n$, weighting each row and trace at its physical point. The derivative changes by $-\phi'$ and the convolution changes in norm by at most
$Cc\,r_n^{-1}\int |s b_{r_n}(s)|\,ds\le Cc\epsilon_n$.
By (4.17) the conjugated inverse stays bounded for small $c$. Taking $\phi=c\,d_\beta(\cdot,V)/r_n$ gives (4.19), also for the reversed adjoint blocks.

Fix a cell $I$ centered at $x$. Suppress $\sigma$ and put $G_n^R=G_{\sigma,n}^R=G_{\sigma,n}$, $G_n^L=G_{\sigma,n}^L=G_{\sigma,n}^*$, $K_n^R=K_n$, $K_n^L=K_n^*$. On the right use $P_I^R=P_I$ and on the left $P_I^L=\iota_I^*$. Take a real smooth antiperiodic $q_x$, equal to one for $|z-x|\le\beta/4$ in the centered chart, zero near its ends, with $|q_x|\le1$ and $|q_x'|\le C/\beta$. For $0<\lambda<c/8$ define
\[
\begin{aligned}
|\varphi|_{x,r}&=\operatorname*{ess\,sup}_z r e^{-\lambda d_\beta(x,z)/r}|\varphi'(z)|,\\
u_n^s&=D^{-1/2}\|P_I^sG_n^s q_x\|,\qquad
e_n^s=D^{-1/2}\sup_{\varphi(x)=0,\ |\varphi|_{x,r_n}\le1}
\|P_I^sG_n^s\varphi\|.
\end{aligned}
\]
Here $s=R,L$ and the tests are antiperiodic Lipschitz functions. Integration along shortest arcs bounds a test vanishing at $x$ by $C_\lambda e^{\lambda d_\beta(x,z)/r_n}$. Summing (4.19) over intervals of length comparable to $D$ gives $u_0^s+e_0^s\le C$.

Set $A_n^s=(K_n^sG_{n+1}^s q_x)(x)$ for $n<N$. All coefficients are real, so both inverses preserve reality and $A_n^s$ is real. Put $r=r_n$. For $h=q_x$ or $h(x)=0$ with $|h|_{x,2r}\le1$, summing (4.19) on intervals of length $r$ gives
\[
\|G_{n+1}^s h\|_{L^2(d_\beta(z,\cdot)\le4r)}
\le C\sqrt r\,e^{\lambda d_\beta(x,z)/(2r)} .
\]
For $q_x$ the exponential can be omitted. Thus $T=K_n^sG_{n+1}^s h$ satisfies $|T(x)|+|T-T(x)q_x|_{x,r}\le C\epsilon_n$ by (4.18) and Cauchy--Schwarz. In particular $|A_n^s|\le C\epsilon_n$. Inserting this decomposition into $G_{n+1}^s=G_n^s-G_n^sK_n^sG_{n+1}^s$ gives
\begin{equation}
u_{n+1}^s\le(1-A_n^s)u_n^s+C\epsilon_n e_n^s,
\tag{4.20}
\end{equation}
\begin{equation}
e_{n+1}^s\le C\epsilon_n u_n^s+(\tfrac12+C\epsilon_n)e_n^s ,
\tag{4.21}
\end{equation}
since $|\varphi|_{x,r}\le\tfrac12|\varphi|_{x,2r}$.

For large $D$ all factors in $W_n^s(\sigma,x)=\prod_{k<n}(1-A_k^s(\sigma,x))$ are positive. Then
\begin{equation}
u_n^s+e_n^s\le C W_n^s(\sigma,x),\qquad 0\le n\le N .
\tag{4.22}
\end{equation}
Indeed, after division by $W_{n+1}^s$ the diagonal coefficients in (4.20) and (4.21) are one and at most $3/4$. Iterating the second inequality and substituting into the first bounds the running maximum of $1+u_j^s/W_j^s$ by its initial value times
\[
\exp\left(C\sum_n\epsilon_n(3/4)^n+
 C\sum_{k<n}\epsilon_n(3/4)^{n-1-k}\epsilon_k\right).
\]
This is uniformly bounded by (4.14) and the convolution inequality on $\ell^2$. The second inequality then bounds $e_n^s/W_n^s$. \hfill$\square$

\subsection*{Lemma 4.5. Cancellation of the first-order drift}

For $n<N$ let $G$ denote the bulk-to-bulk block of $G_{\sigma,n+1}$ and $k_x(y)=K_n(x-y)$ in the chart centered at $x$. Then
\begin{equation}
A_n^R+A_n^L=\langle q_x,[k_x,G]q_x\rangle
\tag{4.23}
\end{equation}
and
\begin{equation}
|A_n^R+A_n^L|\le C(\epsilon_n^2+\epsilon_n/r_n).
\tag{4.24}
\end{equation}

\textbf{Proof.} The section $k_x$ vanishes near the seam by (4.18). Extend it as a periodic scalar multiplier. Since $4r_n\le\beta/8$, we have $k_x q_x=k_x$ in this chart. On real inputs skew-adjointness of $K_n$ gives
\[
A_n^R+A_n^L
=\langle k_x,Gq_x\rangle-\langle k_x,G^*q_x\rangle
=\langle q_x,k_xGq_x-Gk_xq_x\rangle .
\]
Here reality permits interchange of the arguments of the inner product. The bulk inverse $G$ solves the equation with homogeneous rows. Multiplication by $k_x$ preserves continuity, zero traces and free jumps alike. Even distributionally $[k_x f]_p-k_x(p)[f]_p=0$. Hence
\[
[k_x,G]=G\big(k_x'+[B_{2r_n}^\beta,k_x]\big)G .
\]
The potential commutes with $k_x$. With $r=r_n$, $\epsilon=\epsilon_n$, the derivative has norm at most $C\epsilon/r^2$ and the convolution commutator has norm at most
$\|k_x'\|_\infty\int |s b_{2r}(s)|\,ds\le C\epsilon^2/r$.
Both variables of the middle operator lie within $8r$ of $x$. There (4.19) bounds the $L^2$ norms of $Gq_x,G^*q_x$ by $C\sqrt r$, giving (4.24). \hfill$\square$

\subsection*{Lemma 4.6. Stability under two local changes}

Let $\sigma,\eta$ coincide outside two cells $I,J$ with disjoint closures, centered at $x,y$, and put $R=d_\beta(x,y)$. Fix $0<\theta<1/4$ and increase $D$ depending on $\theta$. Then (4.27) and (4.29) below hold at either center, uniformly in $R/r_n$.

\textbf{Proof.} Group the rows at both endpoints of each changed cell $Q$. At a cut the row count is $1+(\sigma(p^+)-\sigma(p^-))/2$. The sum at the two ends of $Q$ is independent of its interior spin. We can therefore number the rows in common, allowing a row within a group to move between endpoints. For every truncation the difference of equations factors through the local outputs as
\begin{equation}
(\mathcal M_{\eta,r}-\mathcal M_{\sigma,r})f
=(\Delta_I+\Delta_J)(f,\operatorname{tr}f),\qquad
\Delta_Q=\iota_Q d_Q P_Q,\quad \|d_Q\|\le C .
\tag{4.25}
\end{equation}
Only a potential difference and finitely many trace coefficients enter $d_Q$. Localization for a whole group is unchanged since the endpoints are at most $4D$ apart.

By $|A_k^s|\le C\epsilon_k$ we may assume
\begin{equation}
(1-A_k^s)^{\pm1}\le2^\theta,\qquad
W_n^s\le (r_n/D)^\theta .
\tag{4.26}
\end{equation}
For the response on $J$, express $q_x$ in the antiperiodic chart centered at $y$ and write
\[
q_x=q_x(y)q_y+\psi_y,\qquad
\psi_y(y)=0,\qquad \|\psi_y'\|_\infty\le C/\beta .
\]
Thus $|\psi_y|_{y,r_{n+1}}\le C$, even if $J$ meets the transition region of $q_x$. By (4.22) and (4.26),
\[
\|P_J^s G_{\eta,n+1}^s q_x\|
\le C\sqrt D\,W_{n+1}^s(\eta,y)
\le C\sqrt D\,(r_n/D)^\theta .
\]
The estimate on $I$ follows directly. Suppressing $n+1$, the difference is $G_\sigma-G_\eta=G_\sigma(\Delta_I+\Delta_J)G_\eta$. For the adjoints it is $G_\eta^*(\Delta_I^*+\Delta_J^*)G_\sigma^*$, with $\Delta_Q^*=P_Q^*d_Q^*\iota_Q^*$. Bounding the outer inverse by (4.17) and using $\|k_x\|_2\le C\epsilon_n/\sqrt{r_n}$ gives
\begin{equation}
|A_n^s(\sigma,x)-A_n^s(\eta,x)|
\le C\epsilon_n(D/r_n)^{1/2-\theta},\qquad s=R,L .
\tag{4.27}
\end{equation}
By (4.24), (4.27) and (4.14), $\sum_{k<N}|A_k^R(\sigma,x)+A_k^L(\eta,x)|\le C$. Expanding $\log(1-A)=-A+O(A^2)$ yields
\begin{equation}
W_n^R(\sigma,x)W_n^L(\eta,x)\le C .
\tag{4.28}
\end{equation}
Using (4.26) on the unmatched factors gives
\begin{equation}
W_n^R(\sigma,x)W_m^L(\eta,x)\le C\,2^{\theta|n-m|},
\qquad 0\le n,m\le N .
\tag{4.29}
\end{equation}
\hfill$\square$

\subsection*{Lemma 4.7. Cross-cell propagation and the closed-loop determinant}

Suppose $R/D$ is large. For $n<N$ set $H_{\sigma,n}=G_{\sigma,n+1}-G_{\sigma,n}$. Restore the entire remaining tail in one step by setting
\[
K_N=B^\beta-B_{r_N}^\beta,\qquad
H_{\sigma,N}=G_{\sigma,\infty}-G_{\sigma,N}.
\]
Writing $n'=n+1$ for $n<N$ and $N'=\infty$, we have
\begin{equation}
H_{\sigma,n}=-G_{\sigma,n}K_nG_{\sigma,n}
 +G_{\sigma,n}K_nG_{\sigma,n'}K_nG_{\sigma,n}.
\tag{4.30}
\end{equation}
Uniformly for $0\le n\le N$ the trace norm satisfies
\begin{equation}
\|P_I H_{\sigma,n}\iota_J\|_1
\le C\epsilon_n\frac D{r_n}e^{-cR/r_n}
 W_n^R(\sigma,x)W_n^L(\sigma,y).
\tag{4.31}
\end{equation}
The initial inverse satisfies
\begin{equation}
\|P_I G_{\sigma,0}\iota_J\|_{\rm HS}\le C e^{-cR/D}.
\tag{4.32}
\end{equation}

For a fixed exterior $\eta$ let $00,10,01,11$ index the two choices of spin on each of $I,J$, using $0=+1,\ 1=-1$ as defined in Section~\ref{sec:model}. Use $G_{ab}=G_{ab,\infty}$ and take $\Delta_I,\Delta_J$ in (4.25) for the changes from $00$ to $10,01$, respectively. On the local output space of $I$ define
\[
\mathcal K_I=(P_I G_{00}\iota_J)d_J(P_J G_{11}\iota_I)d_I .
\]
Then $\Omega_{IJ}(\eta)=W_{00}W_{11}/(W_{10}W_{01})=\det_{\rm F}(1+\mathcal K_I)^{-2}$. In particular, for $\|\mathcal K_I\|_1<1$, as will hold at large separation,
\begin{equation}
\log\Omega_{IJ}(\eta)=-2\log\det_{\rm F}(1+\mathcal K_I).
\tag{4.33}
\end{equation}

\textbf{Proof.} Applying the resolvent identity in both orders gives (4.30). We first prove (4.31) for $n<N$, writing $r=r_n$ and suppressing $\sigma$. Localize each variable of $K_n$ by a bounded-overlap smooth partition into windows of length comparable to $r$ with centers spaced comparably to $r$. Only pairs $a,b$ at distance $O(r)$ occur. Rescale each pair to a fixed box and extend periodically in a larger box where the kernel vanishes near the boundary. Integration by parts using (4.18) gives
\[
K_{n,ab}=\frac{\epsilon_n}{r}\sum_{p,q\in\mathbb Z}
 c_{abpq}\,\varphi_{ap}\otimes\psi_{bq}^*,\qquad
|c_{abpq}|\le C_M(1+|p|+|q|)^{-M}.
\]
Here the exponentials are cut off again on the larger windows in local fermionic charts. They have bounded amplitude, $L^2$ norm $O(\sqrt r)$ and derivatives bounded by $C(1+|p|)/r$ or $C(1+|q|)/r$.

If the enlarged window $a$ misses $x$, its test vanishes at $x$ and
\[
|\varphi_{ap}|_{x,r}
\le C(1+|p|)e^{-\lambda d_\beta(x,\operatorname{supp}\varphi_{ap})/r}
\le C(1+|p|)e^{-c_1d_\beta(I,a)/r}.
\]
If it contains $x$, subtract $\varphi_{ap}(x)q_x$ and bound the remaining seminorm by $C(1+|p|)$. Thus (4.22) itself gives the product estimate
\[
\|P_I G_n\varphi_{ap}\|\le
 C\sqrt D(1+|p|)W_n^R(\sigma,x)e^{-c_1d_\beta(I,a)/r}.
\]
The adjoint estimate at $J$ contains $W_n^L(\sigma,y)$. Each rank-one norm is the product of its vector norms. Taking $M>4$ sums the Fourier indices. For the first term of (4.30) the sum over allowed window pairs of the product of the endpoint exponentials is $O(e^{-cR/r})$ by the triangle inequality, reserving half the exponent for summation. In the second term (4.19) gives
\[
|\langle\psi_{bq},G_{n+1}\varphi_{a'p'}\rangle|
\le Cr e^{-c d_\beta(b,a')/r}.
\]
The extra window sums are bounded by the same geometric summation with a smaller $c$, and the extra factor is $O(\epsilon_n)$. This proves (4.31) on ordinary scales.

For the last step, $K_N$ is the antiperiodic image sum of $(1-\zeta(\cdot/r_N))b$. On $|s|\le\beta/2$ the central term satisfies the derivative bounds in (4.18). For order zero the other images on each side form alternating series bounded by their first terms, by monotonicity of $|b|$ on the positive axis. Derivatives of order $j\ge1$ are absolutely summable by (4.12). Thus $\|K_N^{(j)}\|_\infty\le C_j\epsilon_N r_N^{-1-j}$ in local charts. There are only $O(1)$ windows at this scale and $R/r_N\le32$. In the single expansion
\[
G_\infty-G_N=-G_NK_NG_N+G_NK_NG_\infty K_NG_N
\]
use (4.22) at the ends and (4.17) in the middle. This proves (4.31) at $N$ with bounded cost for the exponential. There is no drift recursion for $K_N$.

For (4.32) take a periodic $\chi$ equal to one on $I$ and zero on $J$, with transitions of width $D$ midway along both intervening arcs and $|\chi'|\le C/D$. Commuting through the inverse gives
\[
P_I G_{\sigma,0}\iota_J
=P_I G_{\sigma,0}\big(\chi'+[B_D^\beta,\chi]\big)G_{\sigma,0}\iota_J .
\]
The boundary rows commute with pointwise multiplication. The squared Hilbert--Schmidt norm of the convolution commutator is bounded by
$\|\chi'\|_2^2\int s^2|b_D(s)|^2\,ds\le C$.
On the transition intervals the broken $H^1\hookrightarrow L^2$ embedding has Hilbert--Schmidt norm $O(\sqrt{1+D})$, by summing $(1+(\pi j/l)^2)^{-1}$ on each piece of length $l$. Only boundedly many pieces occur. Thus $\chi'G_{\sigma,0}$ has uniformly bounded Hilbert--Schmidt norm by (4.17). Both middle terms have output supported at distance $\gtrsim R$ from $I$, giving (4.32) by (4.19).

To identify the determinant, start with a finite Jacobi bath. Cut also at an ordinary seam $0$. Impose ordinary matching on all cavity orbitals. The one-particle matrix on each interval is $h_\sigma=h+v\sigma|0\rangle\langle0|$. Use the common coordinates $(F,a)=(\partial_{\rm br} f,f_{\rm left})$, with all interval initial values in $a$. Thus $f=VF+Ea$, where $V$ integrates from each left endpoint and $Ea$ is piecewise constant. In these coordinates the full equation is
\[
T_\sigma=
\begin{pmatrix}
1+h_\sigma V & h_\sigma E\\
C_\sigma & D_\sigma
\end{pmatrix},
\]
with the exact matching rows on the bottom. Subdivide each interval into ordered pieces $Q_j$ of mesh tending to zero and replace $V$ in the top block by
\[
(V_mF)(s)=\sum_{k<j}\int_{Q_k}F(u)\,du,\qquad s\in Q_j .
\]
The error is supported on the diagonal squares and tends to zero in Hilbert--Schmidt norm. The finite-rank $h_\sigma V_m$ is strictly lower triangular in time, so $\det(1+h_\sigma V_m)=1$. The determinant of $T_{\sigma,m}$ is consequently the finite determinant of
\[
D_\sigma-C_\sigma(1+h_\sigma V_m)^{-1}h_\sigma E .
\]
Its limit is the matching matrix for the homogeneous evolution $U(s,u)$ obtained by multiplying the interval propagators $e^{-l h_\sigma}$.

Restore each deleted matching row by adjoining a free jump variable. Replace each pair of zero-trace conditions by continuity and evaluation. These operations preserve the absolute determinant. Eliminating successive initial values with unit pivots leaves
\[
\begin{pmatrix}
1+U(\beta,0)&(U(\beta,p)e_0)_p\\
(e_0^*U(q,0))_q&
(\mathbf1_{\{q>p\}}e_0^*U(q,p)e_0)_{qp}
\end{pmatrix},\qquad p\in A_\sigma,\quad q\in B_\sigma .
\]
The upper left block has determinant equal to the Fock trace without insertions, positive by the Jacobi chain representation. Its Schur complement has entries
\[
\mathbf1_{\{q>p\}}e_0^*U(q,p)e_0
-e_0^*U(q,0)(1+U(\beta,0))^{-1}U(\beta,p)e_0 .
\]
These are precisely the time-ordered contractions, so Wick's rule identifies the absolute determinant with the single-channel trace including all insertions, up to the centering factor $\exp((v/2)\int\sigma)$. This factor cancels in the mixed ratio. The two channels related by particle--hole symmetry give the square.

The four approximants have the affine form $M,M+U_1,M+U_2,M+U_1+U_2$ in common coordinates by (4.25). Since
\[
(M+U_1)T_{11,m}^{-1}(M+U_2)=M+U_2T_{11,m}^{-1}U_1 ,
\]
the ratio of the $10,01$ determinants to the $00,11$ determinants equals $\det(1+M^{-1}U_2T_{11,m}^{-1}U_1)$. Here each perturbation of the identity is finite rank. For invertible limits the inverses converge in operator norm, and the two differences converge in Hilbert--Schmidt norm. The product therefore converges in trace norm.

Eliminating the common cavity equation gives exactly $\mathcal M_{\sigma,\infty}$ for the finite bath, since the changes act only at $e_0$. At fixed $\beta$ the cavity multipliers converge in norm under Jacobi exhaustion. Indeed weak spectral convergence gives convergence at each nonzero Matsubara frequency by (4.10), and the tails are uniformly $O(1/|\xi|)$. Hence (4.17) ensures invertibility for all sufficiently large baths, justifying the preceding limit. The reduced inverses converge into $H^1_{\rm br}$ in operator norm and, after adjoining traces, in Hilbert--Schmidt norm by the fixed-circle embedding. The electronic weights converge by Appendix~\ref{app:prob}.

At finite bath size let $L$ take the full initial-value coordinates to the local orbital function and its traces, and let $\iota$ insert the corresponding source and row data. At $m=\infty$ the two differences are $\iota\Delta_Q L$, and $LT_{ab}^{-1}\iota$ is the reduced $G_{ab}$ by cavity elimination. Cycling $L$ through the determinant therefore gives $\mathcal K=G_{00}\Delta_JG_{11}\Delta_I$. Writing
\[
X=G_{00}\iota_J d_J P_JG_{11}\iota_I d_I,
\qquad \mathcal K=XP_I,\qquad \mathcal K_I=P_I X ,
\]
we have $\det_{\rm F}(1+\mathcal K)=\det_{\rm F}(1+\mathcal K_I)$ by Sylvester's identity. At fixed $\beta$ the two Hilbert--Schmidt inverses make both products trace class. The compression forces the output back to $I$ and hence requires two crossings. The real determinant is positive for $\|\mathcal K_I\|_1<1$ by continuity along $1+s\mathcal K_I$, $0\le s\le1$. This proves (4.33). \hfill$\square$

\subsection*{Lemma 4.8. Finite first moment and super-inverse-square decay}

For large $R/D$ the cross-ratios satisfy (4.36) uniformly in $\beta,\eta$. The resulting correlation bound (4.42) holds for all $\beta>0$.

\textbf{Proof.} Expand both factors in $\mathcal K_I$ by $G_{\sigma,\infty}=G_{\sigma,0}+\sum_{n=0}^N H_{\sigma,n}$. The trace norm of each product is bounded by the product of the two Hilbert--Schmidt norms times $C$. For the increments (4.31) gives the weight
\[
W_n^R(00,x)W_n^L(00,y)W_m^R(11,y)W_m^L(11,x)
\le C2^{2\theta|n-m|}
\]
by (4.29) at both centers. Terms containing an initial inverse are $O(e^{-cR/D})$ by (4.32), (4.26) and $\sum_n 2^{-(1-2\theta)n}<\infty$. Hence
\begin{equation}
\|\mathcal K_I\|_1\le C e^{-cR/D}
+C\sum_{n,m=0}^N
\frac{D^2\epsilon_n\epsilon_m}{r_nr_m}
e^{-cR/r_n-cR/r_m}2^{2\theta|n-m|}.
\tag{4.34}
\end{equation}
Choose $n_*$ with $2^{n_*}D\le R<2^{n_*+1}D$, even if $n_*>N$. For $j=n-n_*$ the ratio of $\epsilon_n\,(R/r_n)e^{-cR/r_n}$ to $\epsilon(R)$ is bounded by $C2^{-j}$ for $j\ge0$ and by $C(1+|j|)2^{|j|}e^{-c2^{|j|}}$ otherwise. Both bounds remain summable after multiplication by $2^{2\theta|j|}$. Splitting $|n-m|\le|n-n_*|+|m-n_*|$ gives
\begin{equation}
\|\mathcal K_I\|_1\le
\frac{CD^2}{R^2\log^2(e+R)}+C e^{-c'R/D}.
\tag{4.35}
\end{equation}
For $R/D$ large this is below $1/2$. The logarithm series bounds $|\log\det_{\rm F}(1+\mathcal K_I)|$ by $2\|\mathcal K_I\|_1$. By (4.33) and the FKG lattice condition of Appendix~\ref{app:prob},
\begin{equation}
0\le\log\Omega_{IJ}(\eta)\le
\frac{CD^2}{R^2\log^2(e+R)}+C e^{-c'R/D}.
\tag{4.36}
\end{equation}
Since $\mathfrak d_\beta$ is comparable to $d_\beta$, $\mathcal I_\beta(I,J)\asymp D^2/R^2$ here. In particular
\begin{equation}
\lim_{D\to\infty,\ R/D\to\infty}\ \sup_{\beta,\eta}
c_\beta(I,J;\eta)=0 .
\tag{4.37}
\end{equation}

For short separations let $F(A)=-\log(W(A)/W(\varnothing))$, with negative spin on $A$. By FKG and spin reversal $F$ is symmetric and submodular. Applying submodularity to $A,Q^c$ gives $F(A\setminus Q)+F(Q\setminus A)\le F(A)+F(Q)$. Subadditivity on disjoint sets and reversal of the change give
\begin{equation}
|F(A\triangle Q)-F(A)|\le F(Q).
\tag{4.38}
\end{equation}
For a reversed interval of length $L$ the normalized electronic weight is $w_{2,\beta}(L)=\mathcal A_\beta(L)^2$, where in finite volume, with $c_0=c(e_0)$, $n_0=c_0^\dagger c_0$ and $H_\pm=d\Gamma(h)\pm v(n_0-\tfrac12)$,
\[
\mathcal A_\beta(L)=
\frac{\operatorname{Tr}(e^{-(\beta-L)H_+}c_0 e^{-LH_-}c_0^\dagger)}
{\operatorname{Tr} e^{-\beta H_+}} .
\]
Inserting both eigenbases yields a positive measure on energy differences with Laplace transform $\mathcal A_\beta(L)$. Its mass $\langle c_0c_0^\dagger\rangle_+$ is at least $1/2$ by evenness and convexity of $\log\operatorname{Tr}e^{-\beta H_+}$ in $v$. Its first moment has modulus at most $\|h\|$ since $H_-c_0^\dagger-c_0^\dagger H_+=c^\dagger(he_0)$. Jensen's inequality and the thermodynamic limit give
\begin{equation}
w_{2,\beta}(L)\ge\tfrac14 e^{-4\|h\|L}.
\tag{4.39}
\end{equation}
Thus $\log\Omega_{IJ}\le2\log4+8\|h\|\min(|I|,|J|)$ even for adjacent cells. Fix $D$ now. For index distance $k$ the centers have $kD\le R\le4kD$. By (4.36)--(4.39) we can choose deterministic Ising couplings satisfying
\begin{equation}
\begin{gathered}
4J_k^*\ge\sup_\eta\log\Omega_{IJ}(\eta),\qquad
0\le J_k^*\le C_D\,\kappa(k),\\
\kappa(r)=\frac1{(1+r^2)\log^2(e+r)},\qquad
\sum_{k\ge1}kJ_k^*<\infty .
\end{gathered}
\tag{4.40}
\end{equation}

Because (4.36) holds on all partitions with cell lengths in $[D,4D]$ (hence in particular on $[D,2D]$ partitions) and $R_{\rm sep}$ is the shorter of the two complementary gaps on $\mathbb T_\beta$ (so $2R_{\rm sep}+|I|+|J|\le\beta$, giving the exact circle identity $R_{\rm ctr}=R_{\rm sep}+(|I|+|J|)/2\le\beta/2$), Theorem 2.7 in its $p=2$ logarithmic case applies directly to yield, with $d=d_\beta(0,\tau)$,
\begin{equation}
\begin{gathered}
0\le F_\beta^{zz}(\tau)=\langle S^z(\tau)S^z(0)\rangle_\beta
\le\frac{C}{(1+d^2)\log^2(e+d)},\\
\sup_{\beta>0}\chi_{\rm loc}^{zz}(\beta)
\le 2C\int_0^\infty\kappa(s)\,ds<\infty .
\end{gathered}
\tag{4.42}
\end{equation}
The bound $|F_\beta^{zz}|\le1/4$ covers $\beta<64D$. \hfill$\square$

\subsection*{Lemma 4.9. Vanishing Anderson orthogonality exponent of the dressed two-flip weight}

The zero-temperature normalized electronic weight satisfies
\[
w_2(L)=w_\infty\left(1+O_{t,v}\big(1/\log(tL)\big)\right),
\qquad w_\infty>0 .
\]

\textbf{Proof.} For an interval $A$ of length $L$ with $L,\beta-L\ge D$, divide the two arcs into $\lfloor L/D\rfloor$ and $\lfloor(\beta-L)/D\rfloor$ equal cells, respectively. Both flips are now cell endpoints and each spacing lies in $[D,2D]$. Put $f=\log W$. By spin reversal and double telescoping over the cells of $A$ and $A^c$,
\begin{equation}
\begin{aligned}
2F(A)&=f(\varnothing)+f(\mathbb T_\beta)-f(A)-f(A^c)\\
&\le\sum_{i\in A,\ j\notin A}\sup_\eta\log\Omega_{ij}(\eta)
\le 8\sum_{k\ge1} kJ_k^* .
\end{aligned}\tag{4.43}
\end{equation}
Indeed, each mixed difference is evaluated in the exterior formed by the preceding cells, and at most $2k$ pairs at distance $k$ cross the two ends. By (4.39) and symmetry for shorter arcs or bounded $\beta$ we obtain
\begin{equation}
w_{2,\beta}(L)=e^{-F(A)}\ge e^{-C_D}>0 .
\tag{4.44}
\end{equation}

For fixed $L$ expand the local perturbation $H_- - H_+$ in the $H_+$ state by Duhamel's formula. On $[0,L]$ the evolved local fields have norms at most $e^{L(\|h\|+v)}$, giving a summable factorial majorant. The Wick contractions converge as $\beta\to\infty$ since the measure of $m_v$ has no atom at zero by (4.1) and the rank-one formula. Thus $w_2(L)=\lim_{\beta\to\infty}w_{2,\beta}(L)$ exists. The spectral representation gives log-convexity, and particle--hole symmetry and cyclicity give $\mathcal A_\beta(L)=\mathcal A_\beta(\beta-L)$. Hence the weight decreases up to $\beta/2$, so $w_2(L)\downarrow w_\infty>0$ by (4.44).

Set $F_m=-\log w_2(mD)$. On a uniform mesh take two test cells $m$ steps apart with precisely the intervening $m-1$ cells negative in the exterior. The four reversed lengths are $(m-1)D,mD,mD,(m+1)D$. Letting $\beta\to\infty$ through multiples of $D$ in (4.36) gives for large $m$
\[
0\le 2F_m-F_{m-1}-F_{m+1}\le
\frac{C_D}{m^2\log^2(e+m)} .
\]
Since $F_m$ increases to $F_\infty=-\log w_\infty$, its increments tend to zero. Summing twice from infinity yields
\begin{equation}
0\le F_m-F_{m-1}\le\frac{C_D}{m\log^2(e+m)},\qquad
0\le F_\infty-F_m\le\frac{C_D}{\log(e+m)} .
\tag{4.45}
\end{equation}
Monotonicity interpolates between mesh points. Exponentiating proves the assertion since $D$ depends only on $t,v$. In particular $-\lim_{L\to\infty}\log w_2(L)/\log(tL)=0$.

The thermal midpoint path $w_{2,\beta}(\beta/2)$ shares the same limit $w_\infty$: for $\beta=2ND'$ with $D'\in[D,2D]$, set $F_{\beta,m}=-\log w_{2,\beta}(mD')$ and $a_m=F_{\beta,m}-F_{\beta,m-1}$. Choosing $m_0$ sufficiently large for the separation threshold of (4.36), the same four-weight bound gives $0\le a_m-a_{m+1}\le C_D/[m^2\log^2(e+m)]$ for $m_0\le m\le N$, while midpoint symmetry gives $a_{N+1}=-a_N$. Summing backward from $N$ yields $0\le a_m\le C_D/[m\log^2(e+m)]$ and hence $0\le F_{\beta,N}-F_{\beta,m}\le C_D/\log(e+m)$ for all $m_0\le m\le N$. Taking $\beta\to\infty$ at fixed $m\ge m_0$ (using monotonicity to bracket $mD'$ between $mD$ and $2mD$) and then $m\to\infty$ gives $\lim_{\beta\to\infty}w_{2,\beta}(\beta/2)=w_\infty$. Together with (4.42) this completes the proof of Theorem 2. \hfill$\square$

\section{Universal Trace-Class Screening Cloud, Maximal Entanglement, and Dynamical Bounds: Proof of Theorem~3}
\label{app:cloud}

\noindent\emph{Proof strategy.}---In an infinite gapless bath, it is a priori nontrivial that uniform boundedness of the local susceptibility prevents spatial screening weight from escaping to infinity. Assuming only $M=\sup_{\beta>0}\chi_{\rm loc}^{zz}(\beta)<\infty$ for an arbitrary bounded spin-independent bath, we first show that in every zero-temperature weak-$*$ thermal limit $\omega$ the zero-energy spectral atom vanishes ($P_0 S^z\Omega=0$) and sharp Lanczos boundary remainders are controlled via Bessel's inequality (Lemmas~5.1--5.2), then decompose $\Gamma^z$ into dyadic energy filters whose projective nuclear norms sum absolutely, proving $\Gamma^z\in\mathfrak S_1$, $\operatorname{Tr}\Gamma^z=-1/4$, and $\chi_{\rm mix}^{zz}(\beta)/\beta\to0$ (Lemmas~5.3--5.4). For isotropic exchange, Borchers--Arveson decoupling builds $2\times 2$ matrix units in the bath von Neumann algebra extracting an exact Bell pair with $I_\omega(\mathrm{imp}:\mathrm{bath})=2\log2$ (equaling the limit along increasing finite orbital exhaustions), while Kaplansky approximation yields finite-region decoders of arbitrarily high Bell fidelity (Lemma~5.5). Under the additional inverse-square decay bound of Theorems~\ref{thm:regular}--\ref{thm:vanhove}, Tomita--Takesaki modular bounds extend isotropic Bell decoding to finite temperature with fidelity $1-O(T)$ and $I_\beta=2\log 2-O(T|\log T|)$ as $T=\beta^{-1}\downarrow 0$ (Lemma~5.6), while for general $J_z>0$, $J_\perp\ne 0$ Laplace positivity, Matsubara reflection, and modular identities yield the quadratic spectral mass, Lipschitz Matsubara response, and Wigner--Yanase / quantum Fisher bounds (Lemma~5.7).

A uniform bound on the longitudinal susceptibility implies absolute screening with sum $-1/4$ in every orbital basis. For a bounded bath with single-orbital exchange $V=H-H_b$ assume
\[
M=\sup_{\beta>0}\chi_{\rm loc}^{zz}(\beta)<\infty.
\]
Let $\omega$ be any zero-temperature weak-$*$ limit of the zero-field states $\omega_\beta$. Spin reversal gives $\omega_\beta(A)=\omega(A)=0$ for $A=S^z$. Inner products are linear in the second entry.

\subsection{Quenching of the zero-energy spectral weight}

\textbf{Lemma 5.1.} For the ground-state generator $K$ and $P_0=\mathbf1_{\{0\}}(K)$,
\begin{equation}
P_0 A\Omega=0,\qquad
\|K^{-1/2}A\Omega\|^2=\chi_0^+\le M/2.
\tag{5.1}
\end{equation}

\emph{Proof.} Let $\mu_{A,\beta}$ be the spectral measure of the Liouvillian $L_\beta$ in $A\Omega_\beta$, of mass $1/4$. The KMS condition gives
\[
d\mu_{A,\beta}(-E)=e^{-\beta E}d\mu_{A,\beta}(E)\quad(E>0),\qquad
F_\beta^{zz}(\tau)=\int e^{-\tau E}\,d\mu_{A,\beta}(E)
=F_\beta^{zz}(\beta-\tau).
\]
Along a weak-$*$ convergent subsequence, convergence of the real-time characteristic functions gives weak convergence of the measures. For $X\Omega_\beta$, detailed balance with $X^*\Omega_\beta$ bounds the mass below $-a<0$ by $e^{-\beta a}\|X\|^2$. Hence $K\ge0$ by cyclicity. The corresponding Laplace tail for $A$ is bounded by $e^{-(\beta-\tau)a}/4$. Continuous truncation thus gives $F_\beta^{zz}(\tau)\to F_0^{zz}(\tau)$ for fixed $\tau$. Reflection and Fatou's lemma yield
\[
2\int_{[0,\infty)} E^{-1}\,d\mu_A(E)
=2\int_0^\infty F_0^{zz}(\tau)\,d\tau
\le\liminf_j\chi_{\rm loc}^{zz}(\beta_j)\le M.
\]
An atom at zero makes the integral infinite. This proves (5.1) and $\mu_A([0,E])\le ME/2$. At positive temperature, integration over $[0,1/(4\epsilon)]$ gives
\[
\mu_{A,\beta}([-4\epsilon,4\epsilon])\le4eM\epsilon
\qquad(\beta\epsilon\ge1),
\]
since the exponential on this spectral interval is at least $e^{-1}$. \hfill$\square$

\subsection{Orthogonality at Lanczos boundaries}

\textbf{Lemma 5.2.} The sharp Lanczos remainders satisfy
\begin{equation}
\sum_{N\ge0}\left|\frac14+\sum_{n=0}^N
\omega(S^z s_n^{z,\rm Lan})\right|^2\le\frac{BM}{8}.
\tag{5.2}
\end{equation}

\emph{Proof.} Orthogonalizing $h^ne_0$ gives the Lanczos basis $(e_n)$ of $\mathfrak h_{\rm cyc}$ with hopping $b_n\le B$. Write $a_{n\sigma}=c_\sigma(e_n)$, $s_n^{z,\rm Lan}=\frac12\sum_{\sigma=\pm1}\sigma a_{n\sigma}^\dagger a_{n\sigma}$ and
\[
H_n=b_n\sum_\sigma(a_{n\sigma}^\dagger a_{n+1,\sigma}
+a_{n+1,\sigma}^\dagger a_{n\sigma}).
\]
For finitely supported real $f$ set $Q_f=f(0)A+\sum_n f(n)s_n^{z,\rm Lan}$ and $\nabla f(n)=f(n)-f(n+1)$. Since $[V,A+s_0^z]=0$ and each directed hop has $Q_f$-charge $\pm\sigma\nabla f(n)/2$, the CAR give
\[
[Q_f,[H,Q_g]]=-\tfrac14\sum_n\nabla f(n)\nabla g(n)H_n.
\]
Diagonal terms commute with $Q_f$. The expectation on the left equals $2\operatorname{Re}\langle K^{1/2}Q_f\Omega,K^{1/2}Q_g\Omega\rangle$. Disjoint boundary gradients give mutually orthogonal vectors $v_N=K^{1/2}Q_{\mathbf1_{[0,N]}}\Omega$ over the reals, with $\|v_N\|^2=-\omega(H_N)/8\le B/4$ since $\|H_N\|\le2b_N$. By (5.1) their real inner products with $K^{-1/2}A\Omega$ are exactly the remainders in (5.2). Bessel's inequality proves the claim. At a finite chain end the boundary vector vanishes and the remainder stays zero. \hfill$\square$

\subsection{The universal trace-class correlation operator}

Define the self-adjoint operator $\Gamma^z$ by
\[
\langle g,\Gamma^z f\rangle=\tfrac12\sum_{\sigma=\pm1}\sigma\,
\omega(Ac_\sigma^\dagger(f)c_\sigma(g)),
\]
and use $\omega_\beta$ for $\Gamma_\beta^z$. For one spin write $C(f)=c_\sigma^\dagger(f)$. With $\alpha_t$ the interacting dynamics and smooth $p$ supported in $[-2,2]$, put
\[
C_{p,\epsilon}(f)=\int\widehat p(t)\alpha_{t/\epsilon}(C(f))\,\frac{dt}{2\pi},
\qquad D_{p,\epsilon}(f)=C_{p,\epsilon}(f)-C(p(h/\epsilon)f).
\]
Write $\nu(D)$ for the infimum of $\sum_j\|w_j\|\|X_j\|$ over expansions $D(f)=\sum_j\langle w_j,f\rangle X_j$ in the observable algebra $\mathcal A$.

\textbf{Lemma 5.3.} Uniformly for bounded families of these test functions,
$\nu(D_{p,\epsilon})\le C/\epsilon$. There is a common projection $P_{m,\epsilon}$ with $\operatorname{rank}(1-P_{m,\epsilon})\le2m$ such that
\[
\nu(D_{p,\epsilon}P_{m,\epsilon})\le C_N\epsilon^{-1}m^{-N}
\qquad(m,N\ge1).
\]

\emph{Proof.} The single interacting orbital gives $[H,C(f)]=C(hf)+W\langle e_0,f\rangle$, where $W=[V,C(e_0)]$. For any orthogonal projection $P$, Duhamel's formula represents $D_{p,\epsilon}P$ by the Bochner integral
\[
i\int\widehat p(t)\frac{dt}{2\pi}\int_0^{t/\epsilon}
\overline{Pe^{-ish}e_0}\otimes\alpha_{t/\epsilon-s}(W)\,ds
\quad\text{in }\overline{\mathfrak h}\widehat\otimes_\pi\mathcal A.
\]
Norm continuity and the projective norm bound give
\[
\nu(D_{p,\epsilon}P)\le\|W\|\int|\widehat p(t)|\frac{dt}{2\pi}
\int_{[0,t/\epsilon]}\|Pe^{-ish}e_0\|\,|ds|
\le\frac{\|W\|}{2\pi\epsilon}\int |t\widehat p(t)|\,dt.
\]
The inner interval here is unoriented. Let $P_{<} =\mathbf1_{|h|\le4\epsilon}$, $P_{>} =1-P_{<}$ and $R_\epsilon=h^{-1}P_{>}$ with zero extension. Take $P=P_{m,\epsilon}$ projecting off the span of
\[
P_{<}h^je_0\quad(0\le j<m),\qquad R_\epsilon^je_0\quad(1\le j\le m).
\]
It commutes with the two spectral cuts. Taylor's integral remainder bounds $\|PP_{<}e^{-ish}e_0\|$ by $\min(1,(4\epsilon|s|)^m/m!)$. For $|t|\le cm$, $4ec<1$, this is at most $(4ec)^m$ throughout the inner interval. The complementary Fourier tail is rapidly decreasing in $m$, giving the claim on $P_{<}$.

Filtering the commutator by parts gives $\epsilon C_{up,\epsilon}(f)=C_{p,\epsilon}(hf)+W_{p,\epsilon}\langle e_0,f\rangle$, with $u$ the multiplier variable and $W$ filtered in the same way. For $f\in PP_{>}\mathfrak h$ iteration gives
\[
C_{p,\epsilon}(f)=\epsilon^m C_{u^mp,\epsilon}(R_\epsilon^mf)
-\sum_{j=1}^m\epsilon^{j-1}W_{u^{j-1}p,\epsilon}
\langle R_\epsilon^je_0,f\rangle .
\]
The sum vanishes by orthogonality and both free filters vanish by support. For $g_m(u)=u^mp(u)$, Cauchy--Schwarz and Plancherel give
\[
\int|t\widehat g_m(t)|\,dt
\le\|t/(1+t^2)\|_2\|(1+t^2)\widehat g_m\|_2
\le C\|g_m-g_m''\|_2\le C(1+m)^22^m
\]
by the product rule on $[-2,2]$. Consequently
$\nu(D_{p,\epsilon}PP_{>})\le4^{-m}\nu(D_{g_m,\epsilon})\le C\epsilon^{-1}(1+m)^22^{-m}$. This proves the lemma for arbitrary spectral measures. \hfill$\square$

\textbf{Lemma 5.4 (Universal trace-class screening).} With $P_{\rm cyc}$ the projection onto $\mathfrak h_{\rm cyc}$,
\begin{equation}
\Gamma^z=P_{\rm cyc}\Gamma^zP_{\rm cyc}\in\mathfrak S_1(\mathfrak h),\qquad
\operatorname{Tr}\Gamma^z=-\tfrac14,\qquad
\sup_{\beta>0}\|\Gamma_\beta^z\|_1<\infty.
\tag{5.3}
\end{equation}

\emph{Proof.} For either state $\varphi$ let $\langle g,T_{p,q}^{(\epsilon)}f\rangle=\varphi(AXY)$, where $X=C_{p,\epsilon}(f)$ and $Y=C_{q,\epsilon}(g)^*$. Choose a smooth cutoff $\ell$ supported in $[-2,2]$, equal to one on $[-1,1]$, and put $r(u)=\ell(u)-\ell(2u)$. For $T_\epsilon=T_{\ell,\ell}^{(\epsilon)}$,
\[
\Delta_\epsilon=T_\epsilon-T_{\epsilon/2}
=T_{r,\ell}^{(\epsilon)}+T_{\ell(2\cdot),r}^{(\epsilon)}.
\]
Multiply the filters of $X,Y$ by $f_{\beta\epsilon}$, $f_a(u)=(1+e^{au})^{-1}$, to define $X',Y'$. Opposite energy transfers give $Y'+\alpha_{i\beta}(Y')=Y$ and $X'+\alpha_{-i\beta}(X')=X$. KMS cyclicity gives
\[
\begin{aligned}
q=r:\quad\omega_\beta(AXY)&=\omega_\beta(\{AX,Y'\}),\\
p=r:\quad\omega_\beta(AXY)&=\omega_\beta(\{X',AY\})+\omega_\beta([A,X]Y).
\end{aligned}
\]
The second anticommutator gives $\omega_\beta(XAY)$. On the support of $r$, $|f_a^{(j)}|\le C_j a^j e^{-a/2}$ for $j>0$. Thus $rf_a\to r\mathbf1_{u<0}$ in $C_c^\infty$, giving the zero-temperature identities by norm convergence.

The purely free terms vanish since the CAR anticommutator is scalar and the mean of $A$ is zero. Moreover $[A,X]=[A,D_{p,\epsilon}(f)]$. Each surviving product contains a nuclear map. For instance, a rank-one expansion and Riesz representation on the other leg bound the trace norm of the form $\varphi(AD(f)Z(g)^*)$ by $\|A\|\nu(D)\|Z\|$, in any order. Fourier integrability bounds the other leg uniformly. Thus for any projection $P$
\[
\|P\Delta_\epsilon P\|_1\le C\sum_j\nu(D_{p_j,\epsilon}P)
\]
with finitely many uniformly smooth filters. This cancellation uses only spin reversal and the CAR.

Fourier inversion limits the energy transfer of each field to $[-2\epsilon,2\epsilon]$, hence that of $XY$ to $[-4\epsilon,4\epsilon]$. Lemma 5.1 gives $\|T_{p,q}^{(\epsilon)}\|\le C\sqrt{M\epsilon}$ at zero temperature and for $\beta\epsilon\ge1$. With $P=P_{m,\epsilon}$, both terms on the right of $\Delta-P\Delta P=(1-P)\Delta+P\Delta(1-P)$ have rank at most $2m$. Lemma 5.3 gives
\[
\|\Delta_\epsilon\|_1\le Cm\sqrt{M\epsilon}+C_N\epsilon^{-1}m^{-N}.
\]
For $\epsilon\le1$ choose $m=\lceil\epsilon^{-\delta}\rceil$, $0<\delta<1/2$, $N\delta\ge3/2$. For $\epsilon\ge1$ take $P=1$ in the nuclear bound. The dyadic bounds are $C_\delta\epsilon^{1/2-\delta}$ and $C/\epsilon$, respectively. These are summable. At zero temperature $T_\epsilon\to0$ in norm as $\epsilon\downarrow0$ and the fields converge in norm to the original fields as $\epsilon\to\infty$. Telescoping recovers the correlation in trace norm.

At positive temperature stop at the dyadic $\epsilon_*$ with $1\le\beta\epsilon_*<2$. Apply the right KMS identity to $T_{\epsilon_*}$ with the uniformly smooth $\ell f_{\beta\epsilon_*}$. The same bounds apply, proving uniformity in $\beta$.

If $f\perp\mathfrak h_{\rm cyc}$, Duhamel's formula gives $\alpha_t(C(f))=C(e^{ith}f)$. Setting $f_\beta=(1+e^{\beta h})^{-1}f$, we have
\[
\omega_\beta(AC(f)C(g)^*)=\omega_\beta(\{C(f_\beta),AC(g)^*\})
=\langle g,f_\beta\rangle\omega_\beta(A)=0.
\]
Self-adjointness and passage to the limit give cyclic support at both temperatures. The trace in the Lanczos basis is now $-1/4$ by (5.2). \hfill$\square$

Trace duality against finite diagonal phase matrices gives absolute summability in every basis. In particular,
\[
\sum_{x\in\Lambda}|\omega(S^zs_x^z)|\le\|\Gamma^z\|_1<\infty,\qquad
\sum_{x\in\Lambda}\omega(S^zs_x^z)=-\tfrac14 .
\]
Every exhaustion gives the same sum. For $J_z=J_\perp=J>0$, rotation invariance gives the absolutely convergent vector sum $\sum_x\omega(\mathbf S\cdot\mathbf s_x)=-3/4$.

\textbf{Uniform field.} Suppose $P_R h^j e_0=0$ for $j<R$ with $P_R$ an orthogonal projection. The bound $\|P_Re^{-ish}e_0\|\le\min(1,(B|s|)^R/R!)$ in Lemma 5.3, splitting at $|t|=cR\epsilon$ with $ecB<1$, bounds each compressed dyadic term, including the last thermal term, by
\[
C_N\epsilon^{-1}\big[e^{-c'R}+(1+cR\epsilon)^{-N}\big]
\]
in trace norm. Below $\epsilon_0\asymp R^{-1+\gamma}$ sum the uncompressed estimates to get $O_\delta(\epsilon_0^{1/2-\delta})$. Above it the sum is $O_N(\epsilon_0^{-1}[e^{-c'R}+(R\epsilon_0)^{-N}])$. Taking $\gamma,\delta>0$ small and then $N$ large gives, for each $\eta>0$,
\[
\sup_\beta\|P_R\Gamma_\beta^zP_R\|_1+\|P_R\Gamma^zP_R\|_1
\le C_\eta R^{-1/2+\eta}.
\]
This applies to the Lanczos tail and, for finite-range hopping, to sites beyond $R$ hopping steps.

In finite volume conservation of $Q^z=A+\sum_xs_x^z$ gives $\chi_{\rm mix}^{zz}/\beta=1/4+\operatorname{Tr}\Gamma_\beta^z$. At fixed $\beta$, $h_L\to h$ strongly under compression, so $e^{-ish_L}e_0$ have uniformly vanishing spatial tails at each $s$. Dominated convergence in Lemma 5.3 on finitely many scales and summation of $C/\epsilon$ above them justify the limit of the trace.

The uniform field derivative also passes through the limit. Spin conservation makes the free interaction picture $V(\tau)$ field independent. Differentiating a Wick expectation selects a single one-particle covariance operator $(1+e^{-\beta(h_L-\sigma\lambda/2)})^{-1}$ with derivative norm $\le\beta/8$ and leaves an expectation bounded by the remaining field norms. Bounded bandwidth thus bounds the differentiated Dyson terms, including the impurity contribution, by $C_\beta(1+n^2)(\beta C_\beta)^n/n!$. The partition function ratio is at least $e^{-\beta\|V\|}$ by the variational principle.

Along each convergent thermal subsequence the finite Lanczos diagonals converge, with uniformly vanishing tails. Consequently
\[
\lim_{\beta\to\infty}\frac{\chi_{\rm mix}^{zz}(\beta)}{\beta}
=\frac14+\operatorname{Tr}\Gamma^z=0.
\]
For $J_z>0$, $J_\perp\ne0$, Theorems 1 and 2 give unconditional screening for the chain, rectangular and isotropic square lattices, simple cubic lattice and, in all $d\ge1$, the nonresonant lattices of Proposition 1.1. The implication from $M<\infty$ is independent of dimension and LDOS regularity.

\subsection{Maximal quantum-information screening}

Write $\mathcal M=\pi(\mathcal A)''$. The impurity factor gives $\mathcal H=\mathbb C^2\otimes\mathcal K$, $\mathcal M=M_2\overline\otimes\mathcal M_b$ and $\mathcal M'=1\otimes\mathcal M_b'$, with the ordinary commutant. Mutual information is relative entropy to the product of marginals, in nats~\cite{Petz2008}.

\textbf{Lemma 5.5.} In an isotropic zero-temperature limit, finite bath regions yield Bell pairs of arbitrarily high fidelity. Moreover,
\begin{equation}
I_\omega(\mathrm{imp}:\mathrm{bath})
=\lim_{R\to\infty}I_\omega(\mathrm{imp}:\Lambda_R)=2\log2 .
\tag{5.4}
\end{equation}

\emph{Proof.} Put $U(t)=e^{itK}$. For $Y\in\mathcal M'$ and $X\in\mathcal M$,
\[
\begin{aligned}
\langle Y\Omega,U(t)X\Omega\rangle
&=\langle\Omega,\alpha_t(X)Y^*\Omega\rangle\\
&=\langle X^*\Omega,U(-t)Y^*\Omega\rangle .
\end{aligned}
\]
The common Fourier measure is supported on $[0,\infty)\cap(-\infty,0]=\{0\}$ by positivity of $K$. Constancy and cyclicity imply $U(t)Y\Omega=Y\Omega$, hence $\mathcal M'\Omega\subset\ker K$. Now $U(t)YX\Omega=\alpha_t(X)Y\Omega=YU(t)X\Omega$, so $e^{itK}\in\mathcal M$.

Decoupling uses $P_0S^a\Omega=0$ for all three components, supplied by (5.1) and $\mathrm{SU}(2)$ symmetry. Thus $\omega(S^aY)=0$ for all $Y\in\mathcal M'$, and Pauli expansion yields $\omega(XY)=\tfrac12\operatorname{Tr}(X)\omega(Y)$ for impurity matrices $X$. Writing $\Omega=2^{-1/2}\sum_{i=0}^1|i\rangle\otimes\xi_i$ gives
$\langle\xi_i,Y\xi_j\rangle=\delta_{ij}\omega(Y)$ for $Y\in\mathcal M_b'$. The spaces $\mathcal K_i=\overline{\mathcal M_b'\xi_i}$ are orthogonal. Define
\[
E_{ij}Y\xi_j=Y\xi_i,\qquad E_{ij}|_{\mathcal K_j^\perp}=0.
\]
The inner product formula makes these maps isometries on their initial spaces. They intertwine $\mathcal M_b'$. Thus $E_{ij}\in\mathcal M_b$, $E_{ij}^*=E_{ji}$ and $E_{ij}E_{kl}=\delta_{jk}E_{il}$.

The column $v=(E_{00},E_{01})^{\mathsf T}$ has $v^*v=E_{00}+E_{11}\le1$. For any contractive column $w$ the map
\[
\mathcal D_w^*(X)=w^*(X\otimes1)w+\tfrac12\operatorname{Tr}(X)(1-w^*w)
\]
is unital completely positive, so its predual is completely positive and trace preserving. For $w=v$ the output is $\Phi=(|00\rangle+|11\rangle)/\sqrt2$ by the matrix unit identities. Apply Kaplansky density to the self-adjoint dilation with off-diagonal blocks $v,v^*$ to approximate $v$ by contractive columns in the strong-$*$ topology. Norm approximation by local columns followed by rescaling to contractions preserves convergence. The decoded matrices tend entrywise and in trace norm to $|\Phi\rangle\langle\Phi|$. Data processing and entropy continuity give the lower bound. Purification bounds mutual information by twice the impurity entropy. Region monotonicity proves (5.4), also for mixed states. \hfill$\square$

\textbf{Lemma 5.6.} Let $T=\beta^{-1}$ and use $F_\beta^{aa}(\tau)\le C_J/(1+d_\beta(0,\tau)^2)$ from Theorems 1 and 2 for all three isotropic components. Label the impurity subsystem $A$ and a finite bath region $B_R$. Then
\[
\sup_{R,\mathcal D_R}\langle\Phi|(\mathrm{id}\otimes\mathcal D_R)
(\rho_{AB_R})|\Phi\rangle\ge1-12\sqrt{C_J}\,T,\qquad
I_\beta(\mathrm{imp}:\mathrm{bath})\ge2\log2-O_J(T|\log T|)\quad\text{as }T\downarrow0,
\]
with the matching upper bound $I_\beta(\mathrm{imp}:\mathrm{bath})\le2\log2$.

\emph{Proof.} In the KMS representation $\Delta=e^{-\beta L_\beta}$ is the modular operator. Set $f_a=F_\beta^{aa}(\beta/2)=\|\Delta^{1/4}S^a\Omega_\beta\|^2$. For $Y\in\mathcal M'$ the commutant Tomita relation and Cauchy--Schwarz give
\[
\|\Delta^{-1/4}Y\Omega_\beta\|^2
\le\|Y\Omega_\beta\|\,\|\Delta^{-1/2}Y\Omega_\beta\|
=\|Y\Omega_\beta\|\,\|Y^*\Omega_\beta\|\le\|Y\|^2.
\]
Pairing the two quarter powers gives $|\omega_\beta(S^aY)|\le\sqrt{f_a}\|Y\|$. Let $\ell$ be the vector state on $\mathcal B(\mathcal H)$ minus $I_2/2$ tensored with its $\mathcal K$ marginal. Each Pauli coefficient $\tfrac12\operatorname{Tr}_A(\sigma^a X)$ of a contraction is contractive. Thus
\[
\delta_\infty=\|\ell|_{M_2\overline\otimes\mathcal M_b'}\|
\le2\sum_a\sqrt{f_a}\le12\sqrt{C_J}\,T.
\]
This predual norm measures decoupling from the purifying commutant.

For increasing local matrix algebras $\mathcal B_R$ generating $\mathcal M_b$, the algebras $\mathcal N_R=M_2\overline\otimes\mathcal B_R'$ decrease to $M_2\overline\otimes\mathcal M_b'$. Hence $\delta_R=\|\ell|_{\mathcal N_R}\|\downarrow\delta_\infty$. An ultraweak cluster point of maximizing contractions lies in the intersection and attains the limit by normality. Factor $\mathcal K=\mathcal H_{B_R}\otimes\mathcal H_{C_R}$, so $\delta_R=\|\rho_{AC_R}-I_2/2\otimes\rho_{C_R}\|_1$. Purity gives $\operatorname{rank}\rho_{C_R}\le2\dim\mathcal H_{B_R}$. On this finite support the fidelity inequality and Uhlmann's theorem yield an isometry from $B_R$ to a qubit and an enlarged ancilla with overlap $\ge1-\delta_R/2$ against $\Phi$ times a purification of $\rho_{C_R}$. Tracing out the ancilla gives Bell probability $\ge(1-\delta_R/2)^2\ge1-\delta_R$.

For Bell error $p$, averaging the output over $U\otimes\overline U$ gives eigenvalues $1-p,p/3,p/3,p/3$ and maximally mixed marginals. Concavity bounds the original conditional entropy above by that of this average, by local unitary invariance. Since the impurity is maximally mixed, data processing gives $I_\beta\ge2\log2-h_2(p)-p\log3$ with binary entropy $h_2$. Since $p\mapsto h_2(p)+p\log3$ is increasing on $[0,3/4]$ (valid for $12\sqrt{C_J}\,T\le3/4$), letting $p$ approach its infimum gives the lower bound as $T\downarrow0$. The matching upper bound $I_\beta(\mathrm{imp}:\mathrm{bath})\le2\log2$ holds by the purification bound of Lemma 5.5 applied to $\Omega_\beta$. \hfill$\square$

\subsection{Spectral and dynamical bounds}

\textbf{Lemma 5.7.} Suppose the inverse-square estimate in Lemma 5.6 holds for $A=S^z$. Then
\begin{equation}
\mu_A([0,E])\le e C_J E^2,\qquad
\mu_{A,\beta}([-E,E])\le eC_J(E^2+4T^2),\qquad
w_\beta=\mu_{A,\beta}(\{0\})\le4C_JT^2 .
\tag{5.5}
\end{equation}
The Matsubara susceptibility is uniformly Lipschitz.

\emph{Proof.} Use positivity at $\tau=1/E$ at zero temperature and at $\tau=\min(1/E,\beta/2)$ on the circle. The atom is bounded by the midpoint value. Integrating the detailed-balance formula at $\nu_n=2\pi n/\beta$ gives
\[
\chi_\beta(i\nu_n)=\beta w_\beta\mathbf1_{n=0}
+2\int_{(0,\infty)}\frac{E(1-e^{-\beta E})}{E^2+\nu_n^2}\,d\mu_{A,\beta}(E).
\]
By reflection,
\[
0\le\chi_\beta(0)-\chi_\beta(i\nu_n)
=2\int_0^{\beta/2}(1-\cos\nu_n\tau)F_\beta^{zz}(\tau)\,d\tau
\le\pi C_J(1-e^{-|\nu_n|})\le\pi C_J|\nu_n|.
\]
The half-line argument gives the same bound for $\chi(i\nu)=2\int E(E^2+\nu^2)^{-1}d\mu_A(E)$. For frequencies $0<s<t$ either spectral formula bounds the difference at $s,t$ by $(1-s^2/t^2)$ times that at $0,t$, hence by $2\pi C_J(t-s)$.

For $\overline A_t=t^{-1}\int_0^t\alpha_s(A)\,ds$ the spectral multiplier squared is bounded by $\min(1,4/(Et)^2)$. For $t\ge1$, split at $1/t$ and $1$. Each intermediate dyadic annulus starting at $2^j/t$ contributes $O_J(t^{-2}+4^{-j}T^2)$ by (5.5). Thus
\[
\|\overline A_t\Omega_\beta\|^2\le C'_J\big[T^2+t^{-2}(1+\log t)\big],
\qquad \lim_{t\to\infty}\|\overline A_t\Omega_\beta\|^2=w_\beta
\]
by dominated convergence. At zero temperature take $T=0$ and $\Omega$ instead. Also $|\omega(A\overline A_t)|\le2\chi_0^+/t$ by the unsquared multiplier.

For rotations of the full state generated by $A$, the Wigner--Yanase information is
$I_{\rm WY}=\|A\Omega_\beta\|^2-\|\Delta^{1/4}A\Omega_\beta\|^2=1/4-F_\beta^{zz}(\beta/2)$.
The symmetric logarithmic derivative quantum Fisher information is
\[
F_Q=\sup_{X=X^*,\,\omega_\beta(X^2)\le1}|i\omega_\beta([A,X])|^2
=4\int\tanh^2(\beta E/2)\,d\mu_{A,\beta}(E).
\]
Indeed the supremum is four times the squared norm of the real projection of $i\zeta$, $\zeta=A\Omega_\beta$, onto $\overline{\mathcal M_{\rm sa}\Omega_\beta}=\operatorname{Fix}S$, by symmetrizing the core of the Tomita operator $S$. Put $f(v)=v/(1+v)$. Since $Sg(\Delta)\zeta=\overline g(\Delta^{-1})\zeta$, $i(1-2f(\Delta))\zeta$ is fixed by $S$. Also $S^* f(\Delta)\zeta=\Delta f(\Delta^{-1})\zeta=f(\Delta)\zeta$, so $f(\Delta)\zeta$ has real inner products with $\operatorname{Fix}S$. Thus the remainder $2if(\Delta)\zeta$ is real-orthogonal to this space. Detailed balance gives $\int\operatorname{sech}(\beta E/2)d\mu_{A,\beta}=F_\beta^{zz}(\beta/2)$. Hence
\[
1-16C_JT^2\le4I_{\rm WY}\le F_Q\le1.
\]
This completes Theorem 3. \hfill$\square$

\section{Nonperturbative Weak-Coupling Exponential Scale: Proof of Theorem~4}
\label{app:weak}

\noindent\emph{Proof strategy.}---For even bounded bands with a positive H\"older-continuous density near zero, to avoid relying on a free Fermi-sea reference vector in infinite volume we factor gapped high-energy bath shells directly inside an arbitrary ground-state GNS representation (Lemmas~6.1--6.2). Fixing $0<\kappa\le 1$ and $0<\eta<1$ inside the cone $x\ge 0$, $y\ge \kappa q$ at sufficiently weak coupling ($0<q<q_0$), we iterate an exact Feshbach--Schur reduction scale by scale, normal-order the norm-convergent Neumann expansion by exterior fields, reset the scalar ground energy, and track the renormalized exchange flow in the full bilinear tensor space down to $\Lambda_\eta=B\exp[-(1-\eta)\mathscr T(x,y)]$ (Lemmas~6.3--6.6). Lifting $S^z P^{(n)}\Omega$ back to the physical Hilbert space bounds the truncated spectral moment and enforces the long-time free-moment plateau and exponential susceptibility lower bound for every zero-field ground state (Lemmas~6.7--6.8).

We bound the local susceptibility from below using the energy scale
\[
\Lambda_\eta=B\exp[-(1-\eta)\mathscr T(x,y)],\qquad 0<\eta<1 .
\]
For $H=H_b+J_zS^zs_0^z+J_\perp(S^xs_0^x+S^ys_0^y)$ take $x=\rho_0J_z\ge0$, $y=\rho_0|J_\perp|>0$, $q=x+y$, $y\ge\kappa q$ with $\kappa>0$ fixed. A rotation of the impurity about $z$ makes $J_\perp$ positive. Constants may depend on the bath and are uniform in the ground state. The comparison time is
\[
\mathscr T(x,y)=
\begin{cases}
\operatorname{arcosh}(x/y)/\sqrt{x^2-y^2},&x>y,\\
1/x,&x=y,\\
\arccos(x/y)/\sqrt{y^2-x^2},&x<y.
\end{cases}
\]

\subsection{Normalization and shell times}

\textbf{Lemma 6.1.} Suppose $\|h\|\le B$ and the even per-spin measure $\mu$ has density $\rho_0(E)$ near zero with $\rho_0=\rho_0(0)>0$ and $|\rho_0(E)-\rho_0|\le C|E|^\gamma$ for some $\gamma>0$. Set $r=1/4$, $\Lambda_k=Br^k$, $\ell_*=\log(1/r)$ and $\mu_k(I)=\mu(\Lambda_k I)/(\rho_0\Lambda_k)$ on $(0,1]$. Then
\begin{equation}
\sup_k\mu_k((0,1])<\infty,\quad
\lambda_k=\int_{(r,1]}u^{-1}\,d\mu_k(u),\quad
\sum_{k<n}\lambda_k=n\ell_*+O(1).
\tag{6.1}
\end{equation}

\emph{Proof.} On shells inside the density interval,
\[
|\lambda_k-\ell_*|\le\int_{\Lambda_{k+1}}^{\Lambda_k}
|\rho_0(E)/\rho_0-1|\,dE/E .
\]
The errors are summable under the Dini condition $\int_0^{E_*}|\rho_0(E)/\rho_0-1|\,dE/E<\infty$. This integral also bounds $|\mu_k((0,1])-1|$ for $\Lambda_k<E_*$. The remaining scales use only finiteness of $\mu$. Thus $\sup_k\lambda_k<\infty$. \hfill$\square$

The chain and nonsquare rectangle have regular Fermi surfaces. In every $d\ge3$ the hypercubic dispersion $-2\sum_jt_j\cos k_j$ with $t_j>0$, including equal hoppings, gives
\[
|\widehat\mu(s)|=\left|\prod_{j=1}^d J_0(2t_js)\right|
\le C(1+|s|)^{-d/2}.
\]
Indeed the Fourier integral separates, and splitting the cosine integral within $|s|^{-1/2}$ of its stationary points and integrating by parts elsewhere gives the Bessel bound. Thus $|s|^\gamma\widehat\mu\in L^1$ for $0\le\gamma<\min(1,d/2-1)$. Fourier inversion with $|e^{isE}-1|\le2|sE|^\gamma$ yields H\"older continuity. The regular patch at $(\pi/2,\ldots,\pi/2)$ gives positivity by coarea. The logarithmic square-lattice singularity lies outside this finite-density hypothesis.

On the cyclic subspace the excitation energy $|E|/\Lambda_k$ has measure $\mu_k$ for both particles and holes. For each spin and species the CAR fields on $L^2(\mu_k)$ satisfy
\[
\|a_k^\#(f)\|\le C\|f\|_\infty,\qquad
a_k^\#(\mathbf1_{(0,r]}f)=\sqrt r\,a_{k+1}^\#(f(r\,\cdot)).
\]
Indeed $d\mu_k(ru)=r\,d\mu_{k+1}(u)$. At scale zero $c_\sigma(e_0)=\sqrt{\rho_0B}\,[a_{0,p\sigma}(1)+a_{0,h\sigma}^\dagger(1)]$. Normal ordering produces no constant in the spin density since $\operatorname{Tr}\sigma^a=0$. Dividing by $B$ leaves the electron exchange tensor
$L_0=(xS^z\sigma^z+y(S^x\sigma^x+S^y\sigma^y))/2$.

\subsection{Gapped shells in an infinite-volume representation}

\textbf{Lemma 6.2.} In any ground-state GNS representation put $D_{\rm f}=K-V-\inf\sigma(K-V)$, $V=H-H_b$. For any particle and hole shell with one-body energy $h_{>}\ge a>0$,
\begin{equation}
\mathcal H\simeq\mathcal F_-(\mathfrak h_{>})\otimes\mathcal H_{\rm rest},
\qquad D_{\rm f}=d\Gamma(h_{>})\otimes1+1\otimes D_{\rm rest},
\qquad\inf\sigma(D_{\rm rest})=0.
\tag{6.2}
\end{equation}
On unit vectors approaching the free spectral bottom through shrinking spectral intervals, every nonconstant normally ordered monomial of the remaining cyclic fields has vanishing expectation.

\emph{Proof.} Bounded perturbation by $-V$ undoes the interaction Dyson expansion, so $D_{\rm f}$ implements free dynamics and commutes with the impurity. A shell annihilator transfers energy at most $-a$ by free covariance. Thus a product of more than $R/a$ such annihilators kills $\mathbf1_{[0,R]}(D_{\rm f})$. Let $\mathcal H_{\rm rest}$ be their common kernel. The map from wedges tensored with vectors in this kernel to the corresponding creation products is isometric by the CAR. Its range is complete and reduces the shell fields and the free group. In a nonzero orthogonal complement take a nonzero bounded-energy vector and apply a longest string of shell annihilators with nonzero result. This produces a nonzero vector in the common kernel, a contradiction. Free covariance on the wedges gives (6.2), including the spectral bottom. Remaining odd fields carry the shell parity factor and commute with the shell vacuum projection.

For $\xi_\delta$ in the bottom interval $[0,\delta]$ of the remaining generator, free energy transfer gives $\|a(f)\xi_\delta\|\le\|\mathbf1_{[0,\delta]}f\|_2$ in matching units. This tends to zero since the cyclic measure has no atom at zero. Apply this to the rightmost annihilator or the adjoint of the leftmost creator. Domination extends this to absolutely summable kernels with bounded intervening heat factors. Finite shell factorization requires no global free Fermi-sea vector. \hfill$\square$

\subsection{Normal ordering by sets of exterior fields}

Let $\mathsf H_k$ be the remaining free generator in units of $\Lambda_k$, starting at $D_{\rm f}/B$. For $0<c_0<r/4$ and real $|z|\le c_0$ use
\[
F_k(z)=(\mathsf H_k-z)[1+g_k(\mathsf H_k-z)]+V_k(z),
\qquad g_k(v)=\int_0^\infty e^{-sv}\,d\gamma_k(s),\qquad
G_k=\int e^{c_0s}d|\gamma_k|(s).
\]
Initially $g_0=0$, $V_0=V/B$. The interaction is a sum of integrals of even normally ordered terms
\[
Z\,a^\dagger(f_1)\cdots a^\dagger(f_j)e^{-s(\mathsf H_k-z)}
a(f_{j+1})\cdots a(f_m),\qquad m\ge2,
\]
with impurity matrix $Z$, species labels suppressed and $f_i\in C^1[0,1]$. Define $N^{[m]},D^{[m]}$ by summing over labels and integrating the respective weights against absolute coefficient measures
\[
K_0^m e^{c_0s}\|Z\|
\left\{\begin{array}{l}
\prod_i\|f_i\|_\infty,\\
s\prod_i\|f_i\|_\infty+\sum_i\|f_i'\|_\infty\prod_{j\ne i}\|f_j\|_\infty .
\end{array}\right.
\]
Write $N=N^{[2]}$, $D=D^{[2]}$, $U=\sum_{m\ge4}(N^{[m]}+D^{[m]})$, $T=N+D+U$. Index these totals by scale $k$ for the chosen representation. Initially $N_0\le C_0q$, $D_0=U_0=G_0=0$.

Let $P$ project onto the vacuum of the shell $(r,1]$ and $Q=1-P$. Then $\mathsf H_k\ge r$ on $Q$, and for large $K_0$, $\|V_k(z)\|\le CT_k$. For small $G_k+T_k$,
$QF_kQ\ge[(r-c_0)(1-G_k)-CT_k]Q\ge(r/2)Q$. Form
\[
\mathfrak F_k=PF_kP-PV_kQ(QF_kQ)^{-1}QV_kP.
\]
On $Q$ the scalar inverse has Laplace measure $R=du*\sum_{j\ge0}(-\gamma_k)^{*j}$ by geometric expansion. Submultiplicativity of $(1+u)e^{-ru/2}$ under convolution gives
\[
\int(1+u)e^{-ru/2}\,d|R|\le C,\qquad
\int(1+u)e^{-ru/2}\,d|R-du|\le CG_k.
\]

\textbf{Lemma 6.3.} The $p$-vertex contribution of the norm-convergent Neumann expansion, $p\ge2$, obeys
\begin{equation}
\|\mathfrak F_k^{(p)}\|_{\rm ker}\le C_1^pT_k^p .
\tag{6.3}
\end{equation}
The norm sums rescaled interaction weights and unscaled $e^{c_0s}$-weighted scalar variation.

\emph{Proof.} Fix a product $\mathcal W$ between vacuum projections with $p$ vertices and gaps $Qe^{-u_j(\mathsf H_k-z)}Q$. Let $m$ count field positions and $w=\sum s_i+\sum u_j$. Retain a subset $I=I_+\cup I_-$ of low creators and annihilators. Let $b_i$ be the total propagation time to the left of a retained creator or to the right of a retained annihilator and $f_i^I(v)=\mathbf1_{v\le r}e^{-b_iv}f_i(v)$. On $P$, with $\mathsf H_{<}=r\mathsf H_{k+1}$, the identity is
\[
\mathcal W=\sum_I\epsilon_I Z_1\cdots Z_p\,c_I
\prod_{i\in I_+}a^\dagger(f_i^I)\,
e^{-w(\mathsf H_{<}-z)}\prod_{i\in I_-}a(f_i^I).
\]
Here $\epsilon_I$ is the stable permutation sign moving the retained fields to the ends. Compute $c_I$ as the auxiliary free vacuum expectation after deleting these fields and the matrices, setting $z=0$ and keeping all projections and heat factors.

Indeed, split the fields into high and low parts. Low fields commute with $P,Q$ and anticommute with high fields. Free covariance gives $e^{-t\mathsf H_k}a^\dagger(f)=a^\dagger(e^{-tv}f)e^{-t\mathsf H_k}$ and the adjoint identity. At each CAR interchange the scalar branch deletes both positions and the exchanged branch changes sign. Group by the final undeleted low positions. Removing these first with sign $\epsilon_I$ leaves precisely all complete low contractions of the residual string, since its terms with remaining normal fields vanish in the auxiliary vacuum. High fields still occur in their original order between the projections. This proves the identity in every remaining representation, and gives directly
\[
|c_I|\le C^{m-|I|}e^{-r\sum u_j}\prod_{i\notin I}\|f_i\|_\infty .
\]
This bounds all signed pairings together.

Under $z=-b+rz'$ with $b\ge0$ we have $e^{-bw}\le1$. Each exterior shape becomes $\sqrt r\,e^{-rb_iv}f_i(rv)$ with derivative bounded by $r^{3/2}(\|f_i'\|_\infty+b_i\|f_i\|_\infty)$. Summing subset weights gives $(C+K_0\sqrt r)^m=K_0^m\theta^m$ with $\theta<1$ for large $K_0$. Input derivatives use $D^{[m]}$. Remaining factors are bounded using $\sup_m(1+m)\theta^m<\infty$ and
\[
(1+w)e^{c_0rw-r\sum u_j}\le C e^{c_0\sum s_i-(r/2)\sum u_j}.
\]
With no exterior fields use $e^{c_0w}$ directly since $r-c_0>r/2$. Integrating the $p-1$ gaps against $|R|$, summing vertex weights and including the fixed rescaling $r^{-1}$ proves (6.3). \hfill$\square$

\subsection{Resetting the scalar energy}

\textbf{Lemma 6.4.} There are shifts $0\le b_k\le CT_k^2$ such that
\begin{equation}
F_{k+1}(z')=r^{-1}\mathfrak F_k(-b_k+rz'),\qquad
G_{k+1}\le G_k+CT_k^2 .
\tag{6.4}
\end{equation}

\emph{Proof.} Write $c(\mathsf H_{<}-z)$ for the generated scalar term. The axial rotations and joint $\pi$ spin flip preserve every shell reduction, so its impurity matrix is scalar. Adjoint pairing preserves self-adjointness for real $z$. Lemma 6.3 gives $\|c\|_{c_0}\le CT_k^2$ in weighted Laplace variation. All nonconstant normal terms have zero expectation on the auxiliary vacuum $\xi_{\rm vac}$ with any unit impurity spinor. The full Schur complement at $z=0$ gives
\[
c(0)=-\|(QF_k(0)Q)^{-1/2}QV_k(0)\xi_{\rm vac}\|^2\le0 .
\]
The function $v[1+g_k(v)]+c(v)$ has derivative $1+O(G_k+T_k^2)$ near zero by the exponential moments. It thus has a unique small root $b=b_k\in[0,CT_k^2]$. After rescaling,
\[
g_{k+1}(v)=g_k(b+rv)+
\frac{b[g_k(b+rv)-g_k(b)]+c(b+rv)-c(b)}{rv}.
\]
The first term has norm at most $G_k$. The divided difference of $e^{-sv}$ at $b,b+rv$ is $-e^{-bs}\int_0^s e^{-trv}dt$, of norm at most $s e^{c_0rs}\le C e^{c_0s}$. This proves (6.4). For small $T_k$ the new window $|z'|\le c_0$ maps into the old one. \hfill$\square$

\subsection{Reorganization of the bilinear kernels}

Set bilinear shapes to their endpoint values at zero and vertex times to zero. Collect coefficients in a normal basis, antisymmetrizing like legs. The resulting tensor $L_k$ belongs to the full finite-dimensional space $\mathcal E$ of particle and hole bilinears with arbitrary spin, creation and annihilation labels and impurity matrices. Thus $\|L_k\|\le CN_k$.

\textbf{Lemma 6.5.} Suppress scale $k$ on the right and put $\mathcal R=TD+GT^2+TU+T^3$. One can choose a representation with
\begin{equation}
\begin{aligned}
D_{k+1}&\le rD+CT^2,& U_{k+1}&\le rU+C(TU+T^3),\\
N_{k+1}&\le N+C\|L\|^2+C\mathcal R,&
L_{k+1}&=L+\lambda_k\mathcal B(L,L)+O(\mathcal R).
\end{aligned}
\tag{6.5}
\end{equation}
The bilinear map $\mathcal B$ contracts one high leg between two ordered static vertices, including the Schur sign.

\emph{Proof.} Linear restriction multiplies $m$-leg weights by at most $r^{m/2-1}$, with another $r$ on a derivative or time. Its static error is bounded by $b_kD$ since $1-e^{-b_ks}\le b_ks$. At second order two bilinears need a high contraction across $Q$, leaving at most two legs. Lemma 6.3 bounds higher-order terms and quadratic terms involving a many-body vertex by $C(T^3+TU)$.

For the remaining bilinear output separate $R-du$, contributing $O(GT^2)$. There is exactly one high line of energy $w\in(r,1]$ crossing the gap $u$, with one low leg at each vertex. The high-energy annihilator lies to the right of the first vertex heat factor and the high-energy creator to the left of the second. Thus only $u$ damps the high line. Set $s=s_1+s_2$, $t=u+s$, $k_s(t)=\mathbf1_{t\ge s}e^{-w(t-s)}$. With $a_*=c_0r$ the shifted measure satisfies
\[
\begin{aligned}
I(s,w)&=\int_0^\infty e^{a_*t}|k_s(t)-k_0(t)|\,dt\\
&=\int_0^s e^{-(w-a_*)t}\,dt+
\frac{e^{a_*s}(1-e^{-ws})}{w-a_*}\le Cs e^{c_0s}.
\end{aligned}
\]
The estimate persists with $1+t$ inserted, by $a_*<c_0$ and $w-a_*\ge r-a_*>0$.

Let $\Xi_s$ contain the shape factors, including exterior damping, and $\Xi_0$ their values for constant input shapes $f_i(0)$ and zero input times at the same total $t$. Retain the common output heat factor and $e^{-b_kt}$. Use the exact decomposition
\[
k_s\Xi_s=k_0\Xi_0+(k_s-k_0)\Xi_0+k_s(\Xi_s-\Xi_0).
\]
Retain the signed measure difference and telescope the tensor difference, treating each difference as one shape. Shape replacement is bounded by $\|f_i'\|_\infty$. A left creator or right annihilator sees zero time. A left annihilator sees $t-s_1$, a right creator $t-s_2$, in place of $t$. For $t_1,t_2\ge0$,
\[
\sup_{0\le v\le1}|e^{-rvt_1}-e^{-rvt_2}|\le r|t_1-t_2|.
\]
Thus the $N$ error is $O(TD)$. For $D$ the damping difference has derivative bounded by $r(1+rt_2)|t_1-t_2|$. Shape differences have derivative bounded by the original derivative times $r$ before damping. The $1+t$ moment above and $\int(1+t)e^{a_*t}k_s(t)dt\le C(1+s)e^{a_*s}$ give a total $D$ bound of $CT^2$.

Combine all $k_0\Xi_0$ terms before taking variation. For fixed species and positions the remaining propagation and damping depend only on $w,t$. Like legs at one vertex have identical propagation rules, so exchanging them implements exactly the normal basis signs. Summing the two input coefficients independently therefore gives the two copies of $L$. The gap bounds the resulting finite sum by $C\|L\|^2$. Static evaluation removes exterior damping. Replacing $e^{-b_kt}$ by one incurs error $O(b_kT^2)$, and $\int_0^\infty e^{-wt}dt=1/w$ gives $\lambda_k$ for either species. The two $\sqrt r$ factors cancel $r^{-1}$. This proves both estimates in the same representation. \hfill$\square$

\subsection{Exchange flow and closure in the full tensor space}

\textbf{Lemma 6.6.} Put $n_\eta=\lfloor(1-\eta)\mathscr T(x,y)/\ell_*\rfloor$. For sufficiently small $q$,
\begin{equation}
\sup_{k\le n_\eta}
\left[\frac{T_k+G_k}{q}+\frac{D_k}{q^2}+\frac{U_k}{q^3}\right]
\le C_{\eta,\kappa}.
\tag{6.6}
\end{equation}

\emph{Proof.} For $L=\sum_a\ell_a S^a\sigma^a$ with $\ell_x=\ell_y=\ell_\perp$, the particle contraction leaves the electron matrices in order $\sigma^a\sigma^b$ with Schur sign $-$. The hole contraction leaves the external annihilator before the creator. Their interchange reverses the sign and gives $\sigma^b\sigma^a$ in the bilinear, with impurity order unchanged. Equal shell measures and the Pauli commutators yield
\[
\begin{aligned}
\mathcal B(L,L)&=-\sum_{a,b}\ell_a\ell_b S^aS^b[\sigma^a,\sigma^b]\\
&=2\ell_\perp^2S^z\sigma^z+
2\ell_z\ell_\perp(S^x\sigma^x+S^y\sigma^y),
\end{aligned}
\]
since pairing $a,b$ replaces $S^aS^b$ by $[S^a,S^b]=i\epsilon_{abc}S^c$ for distinct indices. Thus $X=2\ell_z$, $Y=2\ell_\perp$ follow the comparison flow
\[
\frac{dX}{d\ell}=Y^2,\qquad \frac{dY}{d\ell}=XY,\qquad (X(0),Y(0))=(x,y).
\]
Conservation of $X^2-Y^2$ gives the blow-up time $\int_x^\infty( u^2+y^2-x^2)^{-1}du=\mathscr T(x,y)$ by elementary integration. In particular $\mathscr T(x,x)=1/(\rho_0J)$ and $\mathscr T(0,y)=\pi/(2\rho_0|J_\perp|)$.

Rescale the solution by $q^{-1}$ and time by $q$. Compactness of the normalized initial data with $y/q\ge\kappa$ gives $\mathscr T\asymp_\kappa q^{-1}$ and $X+Y\le C_{\eta,\kappa}q$ up to $(1-\eta/2)\mathscr T$. By (6.1) all $t_k=\sum_{i<k}\lambda_i$ through $n_\eta$ lie in this interval for small $q$. The tensor $\bar L_k$ with coefficients $X(t_k)/2,Y(t_k)/2$ satisfies the static recurrence in (6.5) with error $O_{\eta,\kappa}(q^3)$ by Taylor's formula, since its second time derivative is $O(q^3)$.

Stop at $n_\eta$ or the first $T_k>M_*q$, whichever comes first. Through this index the preceding steps give $G_k=O_{M_*}(q)$ by summing (6.4) over $O(q^{-1})$ steps, $D_k=O_{M_*}(q^2)$ and $U_k=O_{M_*}(q^3)$ by geometric summation with $r+CM_*q<1$. Thus each preceding $\mathcal R$ is $O_{M_*}(q^3)$. Since $\|L_i\|\le CT_i$, bilinearity on all of $\mathcal E$ gives
\[
e_{i+1}\le(1+C_{M_*}q)e_i+C_{M_*}q^3,\qquad
e_i=\|L_i-\bar L_i\|,\quad e_0=0.
\]
Iteration yields $e_i=O_{M_*}(q^2)$, including all directions outside the exchange plane. Consequently
\[
T_k\le C_0q+C\sum_{i<k}\|\bar L_i\|^2+O_{M_*}(q^2)
\le C'_{\eta,\kappa}q+O_{M_*}(q^2).
\]
Choose $M_*>2C'_{\eta,\kappa}$ first and then $q$ small. This excludes a first crossing and keeps $G_k+T_k$ within the reduction domain throughout. \hfill$\square$

\subsection{The physical spectral parameter and the lift}

\textbf{Lemma 6.7.} At the physical parameters $|z_k|\le CT_k$. If $P^{(n)}$ denotes the joint vacuum projection of the first $n\le n_\eta$ shells, the exact lift $\Phi$ of $\phi\in P^{(n)}\mathcal H$ satisfies
\begin{equation}
P^{(n)}\Phi=\phi,\qquad
\|(1-P^{(n)})\Phi\|^2\le C_{\eta,\kappa}q\|\phi\|^2 .
\tag{6.7}
\end{equation}

\emph{Proof.} Set $z_0=\inf\sigma(D_{\rm f}+V)/B$. Then $|z_0|\le\|V\|/B=O(q)$ and $F_0(z_0)=K/B$. Suppose $|z_k|\le c_0$, $F_k(z_k)\ge0$ and $F_k(z_k)\psi_k=0$ with $\psi_k\ne0$. Near the free bottom Lemma 6.2 makes the expectation of $V_k(z_k)$ tend to zero. Positivity implies $-z_k[1+g_k(-z_k)]\ge0$, hence $z_k\le0$. The kernel vector then gives $(1-G_k)|z_k|\le CT_k$. Thus $z_{k+1}=(z_k+b_k)/r$ lies inside the fixed window by (6.6) before using any spectral assertion at scale $k+1$.

Write $F=F_k(z_k)$ and define $\mathcal L_k v=v-(QFQ)^{-1}QFPv$ for $Pv=v$. Completing the square in the $Q$ component gives
\[
\langle\mathcal L_kv,F\mathcal L_kv\rangle
=r\langle v,F_{k+1}(z_{k+1})v\rangle
=\min_{Qw=w}\langle v+w,F(v+w)\rangle
\]
on the form domain. The off-diagonal block is bounded and the inverse maps into the operator domain. Positivity and a nonzero kernel therefore persist at the next scale, with $\psi_{k+1}=P\psi_k\ne0$ and $\psi_k=\mathcal L_k\psi_{k+1}$. This closes the induction from $\psi_0=\Omega$.

The correction is orthogonal to $v$ with norm $\le(2/r)\|V_k\|\|v\|\le Cq\|v\|$. Hence $\Phi=\mathcal L_0\cdots\mathcal L_{n-1}\phi$ projects to $\phi$ and its excess squared norm is at most $[(1+Cq^2)^n-1]\|\phi\|^2$, proving (6.7). In particular $\|(1-P^{(n)})\Omega\|^2\le Cq$. \hfill$\square$

\subsection{Truncated spectral moment and the free-moment plateau}

\textbf{Lemma 6.8.} For every ground state,
\begin{equation}
\int_{[0,\infty)}\min(E,\Lambda_\eta)\,d\mu_A(E)
\le C_{\eta,\kappa}q\Lambda_\eta .
\tag{6.8}
\end{equation}

\emph{Proof.} Take $n=n_\eta$, $\psi=P^{(n)}\Omega$, $\phi=A\psi$ with $A=S^z$ and lift $\phi$ as above. Since $[A,P^{(n)}]=0$, (6.7) gives $\|\Phi-A\Omega\|^2\le Cq$. Iterating the form identity and using $F_n(z_n)\psi=0$ yields
\[
\langle\Phi,K\Phi\rangle
=\Lambda_n\langle A\psi,[V_n(z_n),A]\psi\rangle
\le Cq\Lambda_\eta ,
\]
since the scalar part commutes with $A$ and $\Lambda_\eta\le\Lambda_n<\Lambda_\eta/r$. For $D_\eta=\min(K,\Lambda_\eta)$,
\[
\|D_\eta^{1/2}A\Omega\|^2
\le2\langle\Phi,K\Phi\rangle+2\Lambda_\eta\|\Phi-A\Omega\|^2 ,
\]
which proves (6.8). \hfill$\square$

Both $\mathbf1_{E>\Lambda_\eta}$ and $1-e^{-\tau E}$ for $0\le\tau\le\Lambda_\eta^{-1}$ are bounded by $\min(E,\Lambda_\eta)/\Lambda_\eta$. Since the total mass is $1/4$,
\[
\mu_A([0,\Lambda_\eta])\ge\tfrac14-Cq,\qquad
\inf_{0\le\tau\le\Lambda_\eta^{-1}}F_0^{zz}(\tau)\ge\tfrac14-Cq .
\]
On $[0,\Lambda_\eta]$, Cauchy--Schwarz gives $\mu_A([0,\Lambda_\eta])^2\le Cq\Lambda_\eta\chi_0^+$ by (6.8). Thus $\chi_0^+\ge(1/4-Cq)^2/(Cq\Lambda_\eta)$, with value $+\infty$ allowed for an atom at zero.

Finally take the thermodynamic limit at fixed $\beta$ as in Appendix~\ref{app:prob}. Choose temperatures realizing the lower limit of the susceptibility and then a weak-$*$ convergent subsequence with ground state $\omega_*$. Reflection and Fatou's lemma as in Lemma 5.1 give
\[
\liminf_{\beta\to\infty}\chi_{\rm loc,\infty}^{zz}(\beta)
\ge 2\chi_0^+(\omega_*)\ge
\frac{c_{\eta,\kappa}}{q\Lambda_\eta}
=\frac{c_{\eta,\kappa}}{qB}\exp[(1-\eta)\mathscr T(x,y)] .
\]
Let $\chi$ denote either $\chi_0^+$ or the thermal lower limit. Sending $\eta\downarrow0$ after $q\downarrow0$ gives
$\liminf_{q\downarrow0,\,y\ge\kappa q}q[\log(B\chi)-\mathscr T(x,y)]\ge0$.
This proves Theorem 4.

\section{Ferromagnetic Phase Dichotomy, Thermal-Entropy Theorem, and Structural Sharpness: Proof of Theorem~5 and Theorem~1(3)}
\label{app:ferro}

\noindent\emph{Proof strategy.}---For ferromagnetic coupling $J_z\le -|J_\perp|<0$ on even baths, odd principal Lanczos truncations combine Perron--Frobenius simplicity, height-modulus FKG, and reflection-positivity charge stability to select a half-filled ferromagnetic ground space (doublet for $J_z<-|J_\perp|$ or triplet for $J_z=-|J_\perp|$) containing a simple $Q^z=1$ ground state with positive impurity moment (Propositions~7.1--7.2). Combining Lehmann $T$-matrix identities with Gauss--Lanczos quadrature yields constructive residual-moment lower bounds under $0\le -R_+'/R_+^2<1$ (including the 1D chain and 3D cubic lattice) and a general contradiction proof for infinite-support even baths with $\mu(\{0\})=0$ and $\int_0^{u_*}|R_+'|/R_+<\infty$, producing magnetized infinite-volume ground states (Propositions~7.3--7.4). For any even bounded bath with $R_+(0^+)\in(0,\infty)$ and arbitrary real couplings, comparing baths via Carath\'eodory positive quadrature bounds the excess Gibbs entropy by $(4/(\pi\sqrt{\mathrm e})+o(1))\log\beta$ uniformly in the field (Propositions~7.5--7.6), passing from magnetized ground states to thermodynamic-limit-first thermal divergence while simultaneously proving Theorem~1(3) by contraposition. Finally, coalescing-flip limits and exact integer-arithmetic Horner certificates prove non-pairwise impossibility and separate FKG/Griffiths~I from Griffiths~II and candidate-flip deletion monotonicity off particle--hole symmetry (Propositions~7.7--7.8).

On odd Lanczos sections the crossing is at $-J_z=|J_\perp|$. In Theorem~\ref{thm:ferro}(a)--(b) the residual moment forces divergent local susceptibility with the thermodynamic limit taken first.

\subsection{Odd Lanczos sections and the finite-volume crossing}

Set $\ell=-J_z$, $r=|J_\perp|=2g>0$. Rotate the impurity about $z$ to make $J_\perp=-r$, preserving $S^z$ and $Q^z=S^z+(N_\uparrow-N_\downarrow)/2$. Total spin refers to this basis. For even $\mu$, Lanczos gives zero diagonal by polynomial parity. Choose phases giving negative hoppings.

\textbf{Proposition 7.1.} For an odd Jacobi chain $h_n$ ($n=2m+1$) with zero diagonal, hoppings $-b_j<0$ and contact at site $0$, the half-filled ground space is
\[
\begin{array}{c|c}
\ell>r & \text{a doublet with }M=Q^z=\pm1\\
\ell=r & \text{one spin-one triplet}\\
0<\ell<r & \text{a single state with }M=0 .
\end{array}
\]
The easy-plane ``singlet'' means a single state without a total-spin assignment. Also
\[
\langle S^z\rangle_{M=1,\ell,r}\ge
\langle S^z\rangle_{M=1,r,r}\qquad(\ell\ge r).
\]

\textbf{Proof.} Order up modes from $n-1$ to $0$, then down modes from $0$ to $n-1$. Hops and exchange join adjacent modes with nonpositive entries. Hops connect each block of fixed spin counts. If both impurity orientations occur at fixed $N,M$, the counts permit a down electron and an up vacancy at the contact for the up impurity, joining the blocks. Perron--Frobenius gives simple sector minima $E_M$.

The endpoint is cyclic by recurrence. Staggering gives spectral symmetry, hence a unique zero orbital $\varphi$ with $w_n=|\varphi(0)|^2>0$. At $N=n$ and zero exchange negative levels are full and $\varphi$ singly occupied. First-order splitting $Jw_n\mathbf S\cdot\mathbf s_\varphi$ selects spin one for $J<0$, zero for $J>0$. Every multiplet contains $M=0$, whose simplicity excludes crossings on either isotropic ray.

Relabel down occupations as holes and denote the two species by $a,b$. With $s=S^z$ define
\[
H_{-1}^\alpha=s,\qquad H_j^\alpha=s+\sum_{i=0}^j(n_i^\alpha-1/2),
\qquad H_{n-1}^\alpha=M\quad(\alpha=a,b).
\]
Spatial steps have modulus $1/2$. Each hop changes just one height by a unit, and exchange changes only the common left boundary. Since $H_0^\alpha\in\{0,2s\}$,
\[
S^zs_0^z=(U-1)/4,\qquad U=|H_0^a|+|H_0^b|.
\]

Use periodic Euler--Trotter steps of length $\epsilon$, each with a diagonal exponential and a fixed sequence of single-height updates $I+\epsilon c F$. Here $F$ makes allowed unit moves, $c=b_j$ or $r/2$, $\epsilon c\le1$. Freeze all other heights. For moduli $u=|H|$ the spatial indicators and time kernels
\[
K_c(u,u')=\mathbf1_{u=u'}+\epsilon c\,\mathbf1_{|u-u'|=1}
\]
are totally positive of order two. Crossed spatial pairs on staggered grids force both uncrossed pairs, and competing time products give $1-(\epsilon c)^2\ge0$.

Assign signs $\xi$ to strictly half-integral heights. On updated time edges their equal and unequal weights are $1,\epsilon c$ independent of $u$, with equality forced on frozen edges. Each nonzero integer inherits and equates both neighboring signs. At a positive right boundary use a fixed positive neighbor $\star$. An integer remaining nonzero cannot reverse sign since one neighbor stays fixed. At a half-integral update any nonzero integer neighbor fixes the sign through its other neighbor. Such a constraint exists if either modulus exceeds $1/2$. Thus signs can change only at unchanged modulus $1/2$ with zero neighbors. Each move costs exactly one factor $\epsilon c$.

Let $Z_{\rm sign}(A)$ sum these sign weights with active equalities $A=A(u)$ labeled by integer vertex. For a new edge the ratio
\[
\frac{Z_{\rm sign}(A\cup\{ij\})}{Z_{\rm sign}(A)}
=\frac{1+\langle\xi_i\xi_j\rangle_A}{2}
\]
is increasing in $A$ by Ising Griffiths II (take infinite coupling limits and fix $\star$ by global reversal). Multiplication proves log-supermodularity. Join and meet induce union and intersection of the labels. All diagonal factors are single-site, proving FKG for the moduli.

Include $M\in\{0,1\}$ as common boundary variable. Association gives $\langle U\rangle_1\ge\langle U\rangle_0$. At $M=1$ the conditional mean $\langle\xi_{\rm imp}\xi_\star\rangle_{A(u)}/2$ increases with $u$. Increasing $\ell$ tilts by an increasing exponential of the time sum of $U$, proving the moment comparison. Take the product limit then $\beta\to\infty$. Hellmann--Feynman gives
\[
\partial_\ell(E_1-E_0)=-(\langle U\rangle_1-\langle U\rangle_0)/4\le0.
\]
The difference is real analytic for all real $\ell$ by simplicity, vanishes at $r$ and is positive at $-r$ by the antiferromagnetic result after rotation. A second zero would give an interval of zeros.

For higher sectors fix the path $s$ and retain signed heights. The two species give identical independent sums $D_M[s]$ with identical update order. Each has longitudinal factor proportional to $\exp[(\ell/2)\sum\epsilon s H_0]$, log-supermodular for $\ell\ge0$. At impurity moves the spatial constraints force $H_0=0$. Marginalizing by the four-functions theorem yields
\[
D_{M+1}[s]D_M[+]\le D_M[s]D_{M+1}[+]
\]
for the constant upper path $+$. Square and sum with the impurity weights. At $+$ one fills $m+M$ levels of $h_n-\ell |0\rangle\langle0|/4$. Its eigenvalues $\lambda_1<\dots<\lambda_n$ interlace strictly with the eigenvalues $\lambda_1^{(0)}<\dots<\lambda_n^{(0)}$ of $h_n$ by cyclicity for $\ell>0$ (so $\lambda_{m+M+1}>\lambda_{m+M}^{(0)}\ge0$ for $M\ge1$). Hence after both limits $E_{M+1}-E_M\ge2\lambda_{m+M+1}>0$ for existing neighbors with $M\ge1$. Apply spin reversal. \hfill$\square$

\subsection{Charge stability and Gauss--Lanczos quadrature}

\textbf{Proposition 7.2.} For the chains of Proposition 7.1, $E_{\rm gc}=E_{N=n}<E_{N\ne n}$. For odd Lanczos sections of a fixed infinite even bath with $\mu(\{0\})=0$, put $X=R_+$ and let $X_n$ be its finite analogue. Then
\[
D_n(\omega)=X_n(\omega)-X(\omega)=\frac{w_n}{\omega}f_n(\omega^2),
\quad 0\le-D_n'(\omega)\le\frac{2w_n}{\sqrt{\mathrm e}\,\omega^2},
\]
where $f_n$ is completely monotone with $f_n(0)=1$. If $X'\le0$, the upper bound improves to $w_n/\omega^2$.

\textbf{Proof.} With $p=N_a+s+1/2$, $q=N_b+s+1/2$, one has $N=n+p-q$. Write a normalized real sector ground vector as matrices $C_-,C_+$ between exterior powers of degrees $q,p$ and $q-1,p-1$, respectively. Set $L_\pm=(C_\pm C_\pm^t)^{1/2}$, $R_\pm=(C_\pm^t C_\pm)^{1/2}$. The normalized pairs $L,R$ reproduce the diagonal energy on averaging by species symmetry. For endpoint annihilation $D_p$ on degree $p$ in increasing site order, exchange contributes $-r\operatorname{Tr}C_+^tD_p C_-D_q^t$. In singular vector bases apply $2xy\le x^2+y^2$ to corresponding left and right endpoint entries weighted by products of singular values. Thus
\[
E_{p,q}\ge\tfrac12(E_{p,p}+E_{q,q}).
\]

At a global minimum both pairs are ground vectors. Their nonempty square blocks are positive definite. Indeed, for $L$ the equations, absorbing constants into $d_\pm$, are
\[
F_\pm L_\pm+L_\pm F_\pm-\tfrac r2 D_\pm L_\mp D_\pm^t=d_\pm L_\pm,
\qquad D_+=D_p,\quad D_-=D_p^t,
\]
where $F_\pm$ are free Hamiltonians plus endpoint potentials. Testing on kernels gives $D_\pm^t\ker L_\pm\subset\ker L_\mp$, then invariance under $F_\pm$. Composing endpoint maps gives invariance under $n_0$, hence under the free Hamiltonian. Repeated commutation and cyclicity give all creators and annihilators between kernels. Their products act irreducibly on each exterior power by occupation projections and hops. One full kernel would force both, contradicting normalization. A lone extreme block is scalar. Likewise for $R$, so simultaneous full rank forces
$\binom np=\binom nq$ and $\binom n{p-1}=\binom n{q-1}$, including zeros outside the range. Consecutive ratios give $p=q$.

Write the monic orthogonal polynomial $P_n(E)=E\prod_{k=1}^m(E^2-E_{k,n}^2)$ with increasing positive roots. Apply Gaussian exactness through degree $2n-1$ to $(P_n(z)^2-P_n(E)^2)/(z-E)$ at $z=i\omega$ and to $l_0(E)^2$, $l_0=P_n(E)/(EP_n'(0))$. Evenness and $\int l_0^2d\mu=w_n$ give
\[
f_n(s)=\prod_k(1+s/E_{k,n}^2)^{-2}
\int\frac{d\eta_n(E)}{1+s/E^2},\qquad
d\eta_n=l_0^2\,d\mu/w_n .
\]
This is a probability mixture of products of exponential and gamma Laplace transforms. In its Bernstein representation $f_n(s)=\int e^{-us}d\lambda_n(u)$, the multiplier for $-\omega^2D_n'/w_n$ is $(1+2us)e^{-us}\le2/\sqrt{\mathrm e}$, $s=\omega^2$. In particular $X\le X_n\le X+w_n/\omega$.

If $X'\le0$, then $-D_n'\le-X_n'\le w_n/\omega^2$ below the first positive node by differentiation of each summand, everywhere for $n=1$. Above that node remove $(1+y)^{-2}$, $y=s/E_{1,n}^2\ge1$, from $f_n$. For the remaining probability transform the new multiplier is
$(1+4y/(1+y)+2us)e^{-us}/(1+y)^2$, decreasing in $us$, hence at most $(1+5y)/(1+y)^3\le3/4$. \hfill$\square$

\subsection{Quantitative residual moments}

\textbf{Proposition 7.3.} If $0\le Q=-X'/X^2<1$ on $(0,\infty)$ in Proposition 7.2, the $M=1$ moment for $\ell\ge r$ is uniformly positive. Set $\Omega=2(B+3r/4)$, $x_\Omega=\Omega/\sqrt{\Omega^2+4t^2}$. Chain and simple cubic lower bounds are respectively
\[
\frac{1-x_\Omega}{8},\qquad
\frac2{25}\min\left\{\frac{9-5\sqrt3}{72},\frac{1-x_\Omega}{2}\right\}
\]
with $B=2t,6t$.

\textbf{Proof.} Work at $\ell=r$ by Proposition 7.1. For one spin write $G_b=(z-h_n)^{-1}$, $V=H-H_b$, $F=[c_0,V]$. The anticommutator Green matrix satisfies
\[
G=G_b+G_b|0\rangle T_n\langle0|G_b,\qquad
T_n(z)=\langle\{F,c_0^\dagger\}\rangle+\int\frac{d\nu_F(E)}{z-E}.
\]
Weight transitions $i,j$ by $p_i+p_j$ for stationary probabilities $p_i$, with $E=E_j-E_i$. Applying $(E-h_n)c_{ij}=|0\rangle F_{ij}$ on both sides of the Lehmann resolvent gives this formula with $\nu_F$ the weighted $|F_{ij}|^2$ measure and real contact term, also in a Gibbs state at nonzero local field. By the CAR the electronic fields are orthonormal, so resolvent compression gives $-\operatorname{Im}G\ge\omega G^\dagger G$ at $i\omega$. Using $G|0\rangle=G_b|0\rangle(1-iX_nT_n)$ and $\omega\|G_b|0\rangle\|^2=X_n$ yields
\[
-\operatorname{Im}T_n\ge X_n|T_n|^2,\qquad
|\operatorname{Re}T_n|\le(2X_n)^{-1}.
\]

For up spin, taking real parts gives
\[
\big(\operatorname{Re}\operatorname{Tr}(G-G_b),\operatorname{Re}G_{00},
\operatorname{Re}G_{\varphi\varphi}\big)
=(X_n',-X_n^2,-w_n/\omega^2)\operatorname{Re}T_n.
\]
Write $d\lambda=d\omega/\pi$ on $(0,\infty)$. For every unit orbital $f$, $\int|\operatorname{Re}G_{ff}|d\lambda\le1/2$ by integrating $|E|/(\omega^2+E^2)$. The signed integral is its occupation minus $1/2$ by strict charge stability, which excludes zero-energy addition and removal. The free trace is purely imaginary by symmetry. Consequently
\[
1-\langle S^z\rangle=\langle N_\uparrow\rangle-n/2
=\int\operatorname{Re}\operatorname{Tr}(G-G_b)d\lambda
\le\tfrac12+\int q_n|\operatorname{Re}G_{00}|d\lambda,
\qquad q_n=-X'/X_n^2\le Q,
\]
using Proposition 7.2 for the zero orbital.

The second moment of the contact spectrum is at most $2\|[c_0,H]\|^2\le2(B+3r/4)^2$. At least half the mass thus has $|E|\le\Omega$, contributing at most $1/4$ per unit mass above $\Omega$. The tail integral is therefore at most $3/8$. If $\gamma=\sup_{(0,\Omega]}Q<1$, use $q_n\le\gamma+(1-\gamma)\mathbf1_{\omega>\Omega}$ to get the moment bound $(1-\gamma)/8$.

Pointwise strictness allows supremum one. Since $1/X-\omega$ is positive decreasing, $X\le C=(1/X(\Omega)-\Omega)^{-1}$ below $\Omega$. The disk bounds $q_n|\operatorname{Re}G_{00}|$ there by $|X'|/(2X)\le C/2$. Choose $\epsilon$ so its integral below $\epsilon$ costs at most $1/16$. With $\gamma=\max_{[\epsilon,\Omega]}Q<1$, use $q_n\le\gamma+(1-\gamma)q_n\mathbf1_{\omega\notin[\epsilon,\Omega]}$. The moment is at least $(1-\gamma)(1/2-3/8-1/16)=(1-\gamma)/16$.

For nearest-neighbor hypercubic baths, averaging the common angle of independent uniform phases yields
\[
X(\omega)=\mathbb E\left(\omega^2+4\left|\sum_j t_je^{i\theta_j}\right|^2\right)^{-1/2}.
\]
Thus $X'<0$, and in one dimension $Q=\omega/\sqrt{\omega^2+4t^2}$. For the simple cubic case put $u=\omega/(2t)$, $x=u/\sqrt{1+u^2}$,
$T=|1+e^{i\theta}+e^{i\phi}|^2$, $Z=[x^2+(1-x^2)T]^{-1/2}$. Then $Q_{\rm sc}(u)=x\mathbb EZ^3/(\mathbb EZ)^2$.

The distribution $F_T(s)=\mathbb P(T\le s)$ satisfies
\[
s/6\le F_T(s)\le s/4\quad(0\le s\le1),\qquad F_T(1)=1/4 .
\]
Indeed the two-step walk has radius $2\cos\alpha$ with $\alpha$ uniform on $[0,\pi/2]$, giving conditional probability $\alpha/\pi$ at $s=1$. Its planar density $f(z)=1/(\pi^2|z|\sqrt{4-|z|^2})$ is subharmonic for $0<|z|<2$, by the positive expansion in powers $|z|^{2k-1}$ and $\Delta |z|^p=p^2|z|^{p-2}$. Thus $F_T'(s)$, equal to $\pi$ times the circular mean about $-1$ at radius $\sqrt s$, increases from $1/(\pi\sqrt3)>1/6$. Convexity gives both bounds.

Write $y=\mathbb E[Z\mathbf1_{T\le1}]$, $m'=\mathbb EZ-y$. Integrating by parts using $\int_0^1 Z(s)ds=\int_0^1 xZ(s)^3ds=2/(1+x)$ gives
\[
\tfrac14+\frac{1-x}{6(1+x)}\le y\le\frac1{2(1+x)},\qquad
x\mathbb E[Z^3\mathbf1_{T\le1}]\le\frac1{2(1+x)}.
\]
Since $\mathbb ET=3$, Jensen gives $m'\ge3/(4\sqrt{4-3x^2})\ge3/8$. On $T>1$, $d=(9-8x^2)^{-1/2}\le Z\le1$. The secant of $z^3$ gives
$\mathbb E[Z^3\mathbf1_{T>1}]\le(1+k)m'-3k/4$ for $0\le k\le d+d^2$.

For $x\le9/10$ take $k=4/9+20x^2/81$ by binomial expansion. Then $x(1+k)\le37/25<3/2$. Applying $z^2\ge3z/2-9/16$ to $z=y+m'$ and using the lower bounds on both terms gives
\[
(\mathbb EZ)^2-x\mathbb EZ^3\ge1/8-5x/24+5x^3/54
\ge(9-5\sqrt3)/72 .
\]
For $x\ge9/10$, $d+d^2\ge1$. Take $k=1$, use $y\ge1/4$ and minimize the quadratic in $m'$ to obtain
\[
(\mathbb EZ)^2-x\mathbb EZ^3
\ge5x/4-x^2-1/[2(1+x)]
=\frac{(1-x)(4x^2+3x-2)}{4(1+x)}\ge(1-x)/2 .
\]
Since $\mathbb EZ\le5/4$, these bounds give $0<Q_{\rm sc}(u)<1$ for $u>0$ and the stated constants. \hfill$\square$

\subsection{The residual moment for general baths}

\textbf{Proposition 7.4.} For a bounded even bath with nonterminating Jacobi recurrence, no atom at zero and
\[
\int_0^{\epsilon_0}|X'|/X\,d\omega<\infty ,
\]
the odd principal sections at $\ell\ge r>0$ satisfy $\inf_n\langle S^z\rangle_{M=1,\ell,r}>0$. They yield magnetized ground states of the original infinite bath.

\textbf{Proof.} At $\ell=r$ let $|M\rangle$ denote triplet vectors and $m_n=\langle1|S^z|1\rangle$. Rotational covariance compresses $\mathbf S$ to $m_n\mathbf Q$, so $\langle1|S^+|0\rangle=\sqrt2m_n$ in ladder phases. Perron--Frobenius positivity and the nonnegative entries of $S^+$ exclude zero. Continuity from weak exchange gives $m_n>0$.

Suppose $m_n\to0$ on a subsequence. Let $O^+$ on a fixed prefix $\Lambda$ preserve charge and raise $M$ by one. Cutting the outgoing bond gives $H_\Lambda+H_{\rm out}$. Its heat kernel is dominated entrywise by the uncut kernel by the exponential series after a scalar shift. Also
\[
|O^+|_{\rm entrywise}\le C_s e^{-sH_\Lambda}S^+e^{-sH_\Lambda},\qquad s>0.
\]
Indeed at fixed local charge each pair of adjacent sectors permits a down impurity in the lower sector to be raised into the upper one. Both sector heat kernels are strictly positive and the prefix is fixed. Insert uncut kernels around $S^+$ between positive ground vectors and compare to obtain
\[
|\langle1|O^+e^{-2sA_n}|0\rangle|\le C_s\sqrt2m_n,\qquad A_n=H_{\rm out}-E_{\rm gc}.
\]
Since $\|H_n-H_{\rm out}\|\le C$, $A_n\ge-C$ and $\|A_n|0\rangle\|\le C$, giving $\|(e^{-2sA_n}-1)|0\rangle\|\le2sCe^{2sC}$. Taking $n\to\infty$ then $s\downarrow0$ gives $\langle1|O^+|0\rangle\to0$.

For local charge- and $M$-preserving $A$ odd under spin reversal, $\langle0|A|0\rangle=0$ and
$\langle1|[Q^+,A]|0\rangle=-\sqrt2\langle1|A|1\rangle$.
The commutator is local, so $\langle1|A|1\rangle\to0$. Apply this to the spin difference of $\{c_{0\sigma}(t),c_{0\sigma}^\dagger\}$ on a prefix. The fermionic Lieb--Robinson error is $Ce^{c|t|-c'|\Lambda|}$ uniformly by bounded nearest-neighbor couplings. For fixed $t$ pass to arbitrarily long prefixes, then integrate against $-ie^{-\omega t}$ on $t>0$ by domination to get $G_{00,\uparrow}-G_{00,\downarrow}\to0$. The symmetry
\[
(c_{j\uparrow},c_{j\downarrow})\mapsto(-1)^j(c_{j\downarrow}^\dagger,-c_{j\uparrow}^\dagger)
\]
fixes spin densities and the half-filled $M=1$ sector. It therefore preserves its unique ground state and exchanges addition and removal of opposite spins. Hence $G_{00,\uparrow}=-\overline{G_{00,\downarrow}}$ on the imaginary axis. As $X_n\to X>0$ by polynomial exactness, $\operatorname{Re}T_n(i\omega)\to0$ for each $\omega>0$.

Now $\int|D_n'\operatorname{Re}T_n|d\lambda\le1/\sqrt{\mathrm e}$ by the zero-orbital identity and Proposition 7.2. The integral with $X'$ instead tends to zero. The disk bounds its integrand by $|X'|/(2X)$ near zero and on compact intervals. Above $B$, $|X'|\le\omega^{-2}$ and $X_n\ge\omega/(\omega^2+B^2)$ bound it by $4|\operatorname{Re}G_{00}|=O(\omega^{-2})$ uniformly by the second moment. The trace identity would give $1=\lim(1-m_n)\le1/\sqrt{\mathrm e}$. This contradiction and Proposition 7.1 give a common lower bound $m_0>0$.

Cut the infinite Jacobi chain after $n$ sites and tensor with even free ground states on the tail and noncyclic complement. Strong one-body convergence with uniform bounds gives norm convergence of dynamics on CAR polynomials locally uniformly in time, also after bounded perturbation. By time smearing, weak-star limits preserve ground-state spectral support. They retain moment $\ge m_0$, with the opposite sign by reversal. For equal ground-space mixtures, compression gives
\[
F_0^{zz}(\tau)\ge
\begin{cases}
2m_0^2/3&\ell=r,\\
m_0^2&\ell>r
\end{cases}
\qquad(\tau\ge0),
\]
from the ground projection alone. Weak convergence of real-time spectral measures transfers the bounds by testing with $e^{-\tau E}$ on $E\ge0$. \hfill$\square$

A density $\rho_0(E)=\rho_0+O(|E|^\alpha)$ with $\rho_0,\alpha>0$ suffices. Subtract the constant near zero and bound the differentiated kernel by $(\omega^2+E^2)^{-1}$, integrable against $|E|^\alpha dE\,d\omega$ locally. For the hypercubic baths monotonicity reduces the condition to $X(0^+)<\infty$. This follows in one dimension and for every nonsquare rectangle by the radial formula, and in $d\ge3$ from
$X(\omega)=\int_0^\infty e^{-\omega s}\prod_j J_0(2t_js)\,ds$
by Fourier averaging and $J_0(2t_js)=O(s^{-1/2})$ for $t_j>0$. In $d\ge3$ this integrable characteristic function gives continuous density by inversion. In the chain and nonsquare rectangles the conditional arcsine laws have radii bounded away from zero. In each case $\pi\rho_0=X(0^+)>0$. The half-filled square has divergent $X(0^+)$.

\textbf{Remark on truncation geometry.} Reflection in a centered open chain $L=4m+1$ reproduces the odd Lanczos section of $n=2m+1$ sites with a decoupled even-length spectator, whereas in $d\ge 2$ geometric open boxes do not preserve the uniform zero-node quadrature derivative bound of Proposition 7.2; accordingly, odd principal Lanczos sections of the infinite-lattice spectral measure are used throughout $d\ge 2$.

\subsection{Thermal-entropy comparison and the ground-state theorem}

In pressure and energy arguments $h$ denotes the local field. Write $k$ for the bath operator. Starting with finite baths, set
\[
p_\beta(h)=\log\frac{\operatorname{Tr}e^{-\beta(H_b+V-hS^z)}}{\operatorname{Tr}_b e^{-\beta H_b}},
\qquad e(h)=\lim_{\beta\to\infty}-p_\beta(h)/\beta .
\]

\textbf{Proposition 7.5 (Thermal-entropy comparison).} For two even baths put $b_i=R_{+,i}$ and $\omega_j=(2j+1)\pi/\beta$. Uniformly in $h$ and for arbitrary real couplings $J_z,J_\perp$,
\[
\begin{aligned}
|p_\beta^{(1)}(h)-p_\beta^{(2)}(h)|
&\le4\sum_{\omega_j>0}|\log(b_1/b_2)(\omega_j)|,\\
|e_1(h)-e_2(h)|&\le\frac2\pi\int_0^\infty|\log(b_1/b_2)(\omega)|\,d\omega .
\end{aligned}
\]
If $\mu$ satisfies $R_+(0^+)=X_0\in(0,\infty)$ (in particular, if $\mu$ has a continuous, finite, strictly positive density near zero with $X_0=\pi\rho_0$, or if $\mu$ satisfies the integral condition $\int_0^{u_*}|R_+'(u)|/R_+(u)\,du<\infty$ of Proposition 7.4), then in fixed energy units, with $L=\log\beta$,
\[
-o(L)\le p_\beta(h)+\beta e(h)\le(\kappa+o(1))L,\qquad
\kappa=\frac4{\pi\sqrt{\mathrm e}}<1 .
\]

\textbf{Proof.} In the direct sum rotate the contact through $\cos\theta\,e_1+\sin\theta\,e_2$ for $0\le\theta\le\pi/2$. Spectators cancel. In a moving basis only $k_\theta$ varies and $b_\theta=\cos^2\theta\,b_1+\sin^2\theta\,b_2$. Thus
\[
\dot p_\beta=-\sum_{j,\sigma}\operatorname{Tr}\dot k_\theta(G_\sigma-G_b)(i\omega_j)
=-2\sum_{\omega_j>0,\sigma}\operatorname{Im}T_\sigma(i\omega_j)\dot b_\theta(\omega_j).
\]
The paired Matsubara resolvent sum divided by $\beta$ gives the density minus $I/2$. Use $\dot G_b=G_b\dot k_\theta G_b$ and Proposition 7.3. Pairing removes the real part even in a field. Since $0\le-\operatorname{Im}T_\sigma\le1/b_\theta$, integrate each monotone $b_\theta$. Divide by $\beta$ and take midpoint limits for the energy bound, using the integrable majorant $\log(1+B^2/\omega^2)$.

Under weak bath approximation, fixed-temperature pressures converge by Wick continuity of each normalized Dyson term and the trace H\"older exponential majorant. The integral bound makes relative energies Cauchy. Applying the pressure estimate against each fixed approximant before taking midpoint limits identifies their limit with $e(h)$.

\textbf{Positive quadrature.} Put $\Delta=L^{1/3}/\beta$. Partition $[\Delta,B]$ into disjoint half-open dyadic panels $[u,v')$ with $v'\le2u$, taking the last panel closed at $B$ so no atom at a panel boundary is double-counted. On each panel match moments of $E^2$ through order $\lceil40L\rceil$ and the integral of $(E-\Delta/2)^{-1}$, choosing Carath\'eodory nodes in the panel closure. On $[0,\Delta)$ match moments through $\lceil40L/\log L\rceil$ and the first $\lceil L^{2/3}\rceil$ positive Matsubara kernels $K_\omega(E)=\omega/(\omega^2+E^2)$, and reflect (retaining any Carath\'eodory node landing at $0$ once with weight $2w_0$, and merging weights for any coinciding node at $\Delta$). The positive rule $(\varepsilon_j,w_j)$ satisfies
\[
N_\beta=O(L^2),\quad \#\{j:|\varepsilon_j|<\Delta\}=o(L),\quad
|p_\beta^*(h)-p_\beta(h)|\le\beta^{-10},\quad |e^*(h)-e(h)|\le C\Delta .
\]
Expand in $E^2$ about the panel midpoint in that variable. The relative remainder at degree $m$ is bounded by $q^{m+1}$ with $q=(v'^2-u^2)/(2\omega^2+u^2+v'^2)\le3/5$ outside, $q\le CL^{-2/3}$ centrally at unmatched frequencies. By positivity, retaining one factor $q$ gives $|\log(X^*/X)|\le C\beta^{-18}\min(1,\omega_j^{-2})$ at Matsubara frequencies, proving the pressure bound. For continuous $\omega$ the central masses match, so kernel integrals differ by a factor at most $1+\Delta^2/\omega^2$ either way. Its logarithm integrates to $O(\Delta)$ and the outer bound persists.

\textbf{Gibbs entropy.} Fix a spin, $a_\Delta=\Delta/4$, $\lambda=\Delta/2$, $f_\beta(E)=(1+e^{\beta E})^{-1}$. On modes $x_j=\varepsilon_j\ge\Delta$ integrate $f_\beta$ against the electronic Lehmann measure. Using $(E-x_j)c_{j,ik}=\sqrt{w_j}F_{ik}$ in real contact phases gives the occupation matrix
\[
C_{++,\sigma}=W_\sigma^\dagger W_\sigma+R_\sigma,\qquad
(W_\sigma z)(E)=\sqrt{f_\beta(E)}\sum_j\frac{\sqrt{w_j}z_j}{x_j-E}
\quad(E\le a_\Delta)
\]
in $L^2(d\nu_\sigma)$, where $\nu_\sigma=\nu_{F_\sigma}$. The positive-energy remainder satisfies $0\le R_\sigma\le e^{-\beta a_\Delta}I$ by unit spectral mass. Thus $\operatorname{Tr}\sqrt{C_{++,\sigma}}\le\|W_\sigma\|_1+N_\beta e^{-\beta a_\Delta/2}=\|W_\sigma\|_1+o(1)$. Factor the kernel as
\[
(x_j-E)^{-1}=\int_0^\infty e^{-s(x_j-\lambda)}e^{-s(\lambda-E)}\,ds.
\]
Integrating rank-one trace norms and applying Cauchy--Schwarz in $s$ gives $\|W_\sigma\|_1\le\sqrt{A B_\sigma^+}/2$ since each squared exponential integrates to half the reciprocal gap. For negative-energy holes similarly $\operatorname{Tr}\sqrt{I-C_{--,\sigma}}\le\sqrt{A B_\sigma^-}/2+o(1)$, where
\[
A=\sum_{x_j\ge\Delta}\frac{w_j}{x_j-\lambda},\quad
B_\sigma^+=\int_{E\le a_\Delta}\frac{f_\beta(E)d\nu_\sigma(E)}{\lambda-E},\quad
B_\sigma^-=\int_{E\ge-a_\Delta}\frac{(1-f_\beta(E))d\nu_\sigma(E)}{\lambda+E}.
\]

Set $\rho_{\rm eff}=X_0/\pi>0$. From $R_+(u)\to X_0$ we have $\mu([-u,u])\le2uR_+(u)=O(u)$, so $\Delta\int_\Delta^B E^{-2}\,d\mu(E)=O(1)$ by dyadic summation. By evenness and Fubini's theorem, for fixed small $c>0$,
\[
\int_\Delta^c\frac{R_+(u)}{u}\,du
=2\int_{(0,B]}\frac{d\mu(E)}{E}\bigl[\arctan(c/E)-\arctan(\Delta/E)\bigr]
=\pi\int_{[\Delta,B]}\frac{d\mu(E)}{E}+O(1).
\]
Since the left-hand side is $(X_0+o(1))L$ and $(E-\Delta/2)^{-1}-E^{-1}=O(\Delta E^{-2})$, the matched integral gives $A=(\rho_{\rm eff}+o(1))L$ (central nodes at $\Delta$ add at most $O(1)$). Both blocks use the same scattering measure. Write
$Y_\sigma=-\operatorname{Im}T_\sigma(i\omega)=\int K_\omega d\nu_\sigma\le1/X^*$.
On $[a_\Delta,c]$ for fixed small $c>0$, $X^*$ is bounded below by the continuous-frequency comparison above. That comparison and $X(0^+)=X_0=\pi\rho_{\rm eff}$ give
$\int_{a_\Delta}^c d\omega/(\omega X^*)=(1/(\pi\rho_{\rm eff})+o(1))L$,
since the relative error integrates to $O(1)$ in logarithmic measure. With $d=a_\Delta$, evaluation at $d$ bounds $\nu_\sigma([-d,d])/d+d\int_{|E|>d} E^{-2}d\nu_\sigma$ by $2Y_\sigma(d)$. Consequently
\[
B_\sigma^++B_\sigma^-\le\int_{|E|>d}\frac{d\nu_\sigma}{|E|}+O(1)
\le\frac2\pi\int_d^\infty Y_\sigma(\omega)\frac{d\omega}{\omega}+O(1)
\le\left(\frac2{\pi^2\rho_{\rm eff}}+o(1)\right)L.
\]
Indeed integration gives $\arctan(|E|/d)/|E|$, and the high-frequency tail uses $\nu_\sigma(\mathbb R)\le2\|F_\sigma\|^2$. The sum of square-root traces per spin is at most $\sqrt{2A(B_\sigma^++B_\sigma^-)}/2+o(1)\le(1/\pi+o(1))L$, with $\rho_{\rm eff}$ cancelling identically.

Diagonalize each block separately. Subadditivity over modes bounds the entropy by the sum of binary entropies, plus $\log2$ for the impurity. The central modes cost $o(L)$. Since $H_2(t)\le t(1-\log t)\le2\sqrt{t/\mathrm e}$, the two spins give $S_\beta^*\le(\kappa+o(1))L$. The logarithm of the free excitation partition function $2\sum_j\log(1+e^{-\beta|\varepsilon_j|})$ is $o(L)$ by the node counts. A ground-state trial and the Gibbs variational formula now give
$-o(L)\le p_\beta^*+\beta e^*\le S_\beta^*$.
Transfer by quadrature, using $\beta\Delta=o(L)$. \hfill$\square$

\textbf{Proposition 7.6.} Under the hypothesis $R_+(0^+)=X_0\in(0,\infty)$ of Proposition 7.5 and for arbitrary real couplings $J_z,J_\perp$, any ground state of $M_2\otimes\operatorname{CAR}(\mathfrak h\otimes\mathbb C^2)$ with nonzero longitudinal moment forces
\[
\chi_{\rm loc,\infty}^{zz}(\beta)\ge\beta^{\,1-4/(\pi\sqrt{\mathrm e})-o(1)}.
\]

\textbf{Proof.} In any zero-field ground-state GNS representation let $K\ge0$ generate the dynamics, $K\Omega=0$. Then $L_0=K-V$ is bounded below and implements free dynamics. We claim
\[
\inf\operatorname{spec}(L_0+V-hS^z)-\inf\operatorname{spec}L_0=e(h).
\]
On $|k|\ge\eta>0$ turn negative energies into holes. Free evolution gives each shell annihilator energy transfer $\le-\eta$ by Fourier smearing. Thus the subspace within $\eta/2$ of the bottom lies in their common kernel. Shell creators on the kernel generate a reducing space $\mathcal M$ for the shell CAR and $L_0$. Any nonzero orthogonal complement $\mathcal M^\perp$ would contain nonzero vectors within $\eta/2$ of the spectral bottom of $L_0|_{\mathcal M^\perp}$, which are likewise annihilated by all shell annihilators (contradiction; cf. Lemma 6.2). Hence the CAR give shell Fock space tensored with this kernel, with $L_0=d\Gamma(|k|_{\rm shell})+L_{\rm rem}$ on the two factors. The stationary impurity algebra splits off a factor $\mathbb C^2$ in the kernel and commutes with $L_{\rm rem}$.

Because $\mu([-\eta,\eta])\le2\eta R_+(\eta)=O(\eta)$, replacing $e_0$ by its normalized shell projection changes $V$ by $O(\sqrt\eta)$ in norm. The infimum of $L_{\rm rem}$ cancels. Bound $|k|$ on the shell by upper and lower positive step functions. Second quantization preserves order. Each step needs only the projected contact direction per sign and spin, leaving free spectators. Both finite relative energies converge to the shell energy $e_\eta(h)$ by Proposition 7.5 under refinement. For the normalized shell measure $\mu_\eta=(1-p_\eta)^{-1}\mathbf1_{|E|\ge\eta}\mu$ ($p_\eta=\mu((-\eta,\eta))=O(\eta)$) with transform $b_\eta$, we have $c\omega\le b_\eta(\omega)\le2b(\omega)$ on $(0,M\eta]$ (contributing $O(\eta|\log\eta|)$), $|b_\eta/b-1|\le C\eta/\omega$ on $[M\eta,1]$ for large fixed $M$ (contributing $O(\eta\log(1/\eta))$), and by equal total mass $\int d\mu_\eta=\int d\mu=1$, $|b_\eta(\omega)-b(\omega)|\le\int E^2\omega^{-1}(\omega^2+E^2)^{-1}|d\mu_\eta-d\mu|=O(\eta/\omega^3)$, hence $|\log(b_\eta/b)|=O(\eta/\omega^2)$ on $[1,\infty)$. Thus $\int_0^\infty|\log(b_\eta(\omega)/b(\omega))|\,d\omega\to0$, so $e_\eta(h)\to e(h)$ by Proposition 7.5; sending $\eta\downarrow0$ with the $O(\sqrt\eta)$ norm bound on $V$ yields the claimed identity.

Subtract the zero-field identity and test on $\Omega$ to get $e(h)-e(0)\le-h\omega(S^z)$. For a magnetized state, evenness, concavity and the Lipschitz bound give
\[
0<|\omega(S^z)|\le m_*=-e'(0+)\le1/2,\qquad
e(0)-e(h)\ge m_* h\quad(h>0).
\]
For the zero-field history average $X_\beta=(2\beta)^{-1}\int_0^\beta\sigma(\tau)d\tau$, spin reversal and stationarity give
\[
\mathbb E\cosh(\beta h X_\beta)=e^{p_\beta(h)-p_\beta(0)},\qquad
\chi_{\rm loc,\infty}^{zz}(\beta)=\beta\mathbb E X_\beta^2.
\]
For $d>m_*$ choose fixed $h_0>0$ with $e(0)-e(h_0)<dh_0$. The exponential Markov inequality then gives $\mathbb P(|X_\beta|\ge d)\le2e^{-c_d\beta}$ for large $\beta$. Take $h=tL/\beta$, $t>\kappa/m_*$. The lower pressure bound at $h$ and upper bound at zero cost just one entropy term. Since $(\cosh(sx)-1)/x^2$ increases for $x>0$,
\[
\beta^{tm_*-\kappa-o(1)}
\le\mathbb E\cosh(tLX_\beta)
\le1+\frac{\chi_{\rm loc,\infty}^{zz}(\beta)}{\beta d^2}
[\cosh(tLd)-1]+2e^{-c_d\beta}\cosh(tL/2).
\]
Hence $\liminf_{\beta\to\infty}\log\chi_{\rm loc,\infty}^{zz}(\beta)/L\ge1-\kappa-t(d-m_*)$. Send $d\downarrow m_*$. \hfill$\square$

Thus $\sup_\beta\chi_{\rm loc,\infty}^{zz}(\beta)<\infty$ gives $\omega(S^z)=0$ for every full-CAR ground state and $P_{\ker K}S^zP_{\ker K}=0$ by polarization, in all directions at isotropy. This proves Theorem~\ref{thm:regular}(3) and Theorem~\ref{thm:ferro}(b). Because every bath satisfying $\int_0^{u_*}|R_+'(u)|/R_+(u)\,du<\infty$ has $R_+(0^+)\in(0,\infty)$, Proposition 7.4 combined with Proposition 7.6 yields the thermal-divergence bound across the entire bath class of Theorem~\ref{thm:ferro}(a). In the common metallic class the isotropic response is bounded for $J>0$, equals $\beta/4$ at zero and diverges for $J<0$. A positive Curie coefficient does not follow.

\subsection{Structural sharpness}

\textbf{Proposition 7.7.} At finite $\beta$ the normalized electronic weights $w_{2n}=W_\beta/W_\beta(\varnothing)$ of a bounded bath admit no pairwise alternating-charge representation $y^{2n}\exp(\sum_{i<j}(-1)^{i+j}V(t_j-t_i))$.

\textbf{Proof.} Eliminating $y,V$ would give, with $w_{ij}=w_2(t_j-t_i)$,
\[
w_4=w_{12}w_{14}w_{23}w_{34}/(w_{13}w_{24}).
\]
A merging pair from spin up inserts $P=(1-n_{0\uparrow})n_{0\downarrow}$. Its static mean $p$ is strictly between zero and one since both Fermi operators are bounded away from zero and one. Bounded one-body evolution and local Dyson expansion give ordered continuity. Four coalescing flips would give $p=\langle P^2\rangle=p^2$.

In a symmetric smooth metal let $b_v=\langle1-n_{0\uparrow}\rangle=\langle n_{0\downarrow}\rangle$ in the zero-temperature static positive background, $p=b_v^2$. By Wick's rule two collapsed neutral dipoles have weight $(b_v^2+C_v(R))^2$, where $C_v$ is the product of the occupied and empty contact Laplace transforms for $h+v|0\rangle\langle0|$. Both are asymptotic to $\rho_v(0)/R$ by continuity and $\rho_v(0)=\rho_0/(1+v^2r_0^2)$ by the resolvent identity. Thus
\[
\log\frac{\langle P(R)P(0)\rangle}{p^2}
=\frac{2\rho_v(0)^2}{b_v^2R^2}+o(R^{-2}),
\]
whereas the pair formula cancels all cross terms.

For the zero-temperature chain at $v=0$ set $G(s)=\int_0^{2t}e^{-sE}\rho_0(E)dE$. Negative intervals of widths $s,u$ starting at $0,R$ in a positive background have weight
$[G(s)G(u)+G(R-s)G(R+u)]^2$
by the two-by-two Wick determinant. Use the original intervals of width $D$ as exterior $\eta$ and extend each to $2D$. Since $\mathcal I_\infty\sim D^2/R^2$, taking the mixed log difference gives
\[
\lim_{R\to\infty}c_\infty([D,2D],[R+D,R+2D];\eta)=
\left[\frac{\rho_0}{D}\left(\frac1{G(2D)}-\frac1{G(D)}\right)\right]^2
=1+\frac1{4t^2D^2}+O(D^{-4}),
\]
by $G(s)=(\rho_0/s)(1+1/(4t^2s^2)+O(s^{-4}))$ from the arcsine density. For continuity at $v=0$ expand each channel in density insertions about its static background. By neutrality, connected terms require at least two cross contractions, each $O_D(R^{-1})$ with continuous scaled limit by the dressed density. Other lines have modulus at most one and vary continuously by absence of a Fermi atom. Wick counting and ordered integration thus bound order $j$ in the $R^2$-scaled connected weight by $C_D(j+2)!(8D|v|)^j/j!$. This summable majorant and positivity at zero give continuity of the limiting log coefficient. For each large finite $D$ the excess over $a^2$ remains positive and of order $D^{-2}$ for sufficiently small $v>0$ depending on $D$. \hfill$\square$

\textbf{Proposition 7.8.} For spin-independent baths without particle--hole symmetry, FKG and Griffiths I persist. Both Griffiths II and monotonicity under deletion of candidate flip opportunities can fail, even for isotropic antiferromagnetic exchange in a metal.

\textbf{Proof.} Allow arbitrary Jacobi diagonal entries $a_j$. In the original occupations put $z=(1+\sigma)/2$,
$x_j=z+\sum_{i\le j}n_{i\uparrow}$ and $y_j=z-\sum_{i\le j}n_{i\downarrow}$ starting at $x_{-1}=y_{-1}=z$. The spatial increments belong to $\{0,1\}$ and $\{-1,0\}$ respectively. Their indicators satisfy the lattice condition. With $\nabla$ the spatial difference, the diagonal energy is
\[
\sum_j a_j(\nabla x_j-\nabla y_j)+v[(x_0-1)^2+y_0^2-1].
\]
It gives only one-site factors. The single-height time kernels of Proposition 7.1 and marginalization give FKG for the spin history, including unit-weight prescribed opportunities. Spin reversal remains a symmetry.

For Griffiths I put $U=x+1-y$, $V=x+y-1$. Then $V_{-1}=\sigma$, $\nabla U$ counts particles and exchange contributes $v(|V_0|-1)$ diagonally. Fix $U,|V|$. Spatial increments are $(0,0),(1,\pm1),(2,0)$. Use a joint Euler factor $I+s(K_\uparrow+K_\downarrow)$ for both unit bond hops. Time increments are $(0,0)$ and four equally weighted $(\pm1,\pm1)$. Adjacent nonzero signs agree and zeros impose no sign constraint. With $\epsilon$ denoting the Euler--Trotter time step (taken with $g\epsilon\le1$), impurity weights $1,g\epsilon$ for agreement and disagreement are ferromagnetic. Expanding these factors in sign monomials gives nonnegative coefficients, hence nonnegative boundary moments. Take product limits and use Wick continuity for infinite baths.

To falsify both Griffiths II and deletion monotonicity in the fixed-opportunity model, take the two-site asymmetric bath
\[
h_{\rm del}=\begin{pmatrix}-39&-10\\-10&0\end{pmatrix},\qquad v=60,
\]
with six intervals of lengths $(12,12,1,1,1,1)\log(21/20)$ and unit flip weight at every cell boundary. The matrices $h_{\rm del}+v|0\rangle\langle0|$ and $h_{\rm del}-v|0\rangle\langle0|$ have integer eigenvalues $(-4,25)$ and $(-100,1)$, respectively, so every single-cell propagator $e^{-\Delta\tau_j(h_{\rm del}\pm v|0\rangle\langle0|)}$ has exact rational entries in powers of $21/20$. Summing the exact rational Fock traces over all $2^6=64$ spin assignments $\sigma\in\{\pm1\}^6$ with $X=\sigma_0\sigma_1$ and $Y=\sigma_3\sigma_4$ yields strictly positive weights satisfying all 240 FKG inequalities, together with $\mathbb E X=0.538988831691460\ldots$, $\mathbb E Y=0.050437888833986\ldots$, and $\operatorname{Cov}(X,Y)=-0.000598265336111\ldots<0$. Because deleting the flip opportunity between cells $3$ and $4$ conditions the history measure on $Y=1$,
\[
\mathbb E_{\rm del}X-\mathbb E X=\mathbb E[X\mid Y=1]-\mathbb E X
=\frac{\operatorname{Cov}(X,Y)}{1+\mathbb E Y}
=-0.000569538991758\ldots<0 ,
\]
strictly violating deletion monotonicity.

For a continuous-time isotropic antiferromagnetic counterexample, take
\[
h=\begin{pmatrix}-8&-1\\-1&0\end{pmatrix},\quad J=12,\quad\beta=45/4,\quad
X=\sigma(0)\sigma(3),\qquad Y=\sigma(7)\sigma(29/4).
\]
In mode order $0\uparrow,1\uparrow,0\downarrow,1\downarrow$ indexed from one, write $S=2S^z$. For $S=s$ the diagonal is $-8(n_1+n_3)+3s(n_1-n_3)$. Hops give $-1$ and exchange gives $6(-1)^{n_2}$ when $n_3-n_1=s$. Absolute row sums give $\|H\|\le19$, $\|M\|\le21$ for $M=H+19I$, hence $0\le M\le21I$.

Start at $A=I,d=1$. For $k=72,\ldots,1$ set $d\gets4kd$, then $A\gets dI-MA$. Thus $A/d$ approximates $e^{-M/4}$ through degree 72. Form
\[
(Z,N_X,N_Y,N_{XY})=\operatorname{Tr}\big(
A^{45},SA^{12}SA^{33},SASA^{44},SA^{12}SA^{16}SASA^{16}\big)
\]
componentwise. Integer multiplication gives $2.1527\cdot10^{-7}<Z/d^{45}<2.1528\cdot10^{-7}$ and
\[
-230993336222064351 Z^2<10^{21}(N_{XY}Z-N_XN_Y)<-230993336222064350 Z^2 .
\]
On $0\le x\le21/4$ the even Taylor polynomial exceeds $e^{-x}$ by at most $x^{73}/73!\le1-e^{-x}$, so both propagators are contractions. Telescoping bounds each scaled trace error by $\epsilon=32\cdot45(21/4)^{73}/73!$. Normalized products have modulus at most one by Schatten H\"older for either propagator. Thus the rational covariance has error at most $6\epsilon/(Z/d^{45}-\epsilon)<3.4\cdot10^{-43}$ and
\[
\operatorname{Cov}_\beta(X,Y)=-0.00023099333622206435\ldots<0.
\]
In continuous time, deleting all flip opportunities on the interval $I=[7,29/4]$ conditions the spin-history measure on having zero flips in $I$ rather than merely an even number of flips ($Y=1$), which replaces $e^{-H/4}$ by $e^{-H_0/4}$ on $I$, where $H_0=H-J_\perp(S^xs_0^x+S^ys_0^y)$ turns off transverse spin flips while keeping the longitudinal coupling. Shifting by the same constant $M_0=H_0+19I$ gives $0\le M_0\le21I$ (since the deleted off-diagonal entries only decrease absolute row sums), and forming $B_0$ by the same degree-72 integer Horner polynomial in $M_0/4$ gives $Z_{\rm del}=\operatorname{Tr}(A^{44}B_0)$ with $Z_{\rm del}/d^{45}>8.9318\cdot10^{-8}$ and $N_{\rm del}=\operatorname{Tr}(SA^{12}SA^{16}B_0A^{16})$. Writing $C=\langle X\rangle_\beta$ and $C_{\rm del}$ for the exact correlations before and after deleting all flips on $I$, we have $|C|,|C_{\rm del}|\le1$ from the nonnegative spin-history measure (and $|N_X|<Z$, $|N_{\rm del}|<Z_{\rm del}$ directly). Integer multiplication with the same one-step bound $\epsilon$ yields error $|\delta|<4\epsilon/(Z_{\rm del}/d^{45}-\epsilon)<6\cdot10^{-43}$ and
\[
C_{\rm del}-C=\frac{N_{\rm del}}{Z_{\rm del}}-\frac{N_X}{Z}+\delta
=-0.0006551030917822786\ldots<0 ,
\]
strictly falsifying continuous-time interval-deletion monotonicity as well.

Link site 1 to a semi-infinite chain of hopping $T=10$ by $\eta=10^{-7}$. The covariance changes by at most $12\beta\eta$ since the link derivative has norm two and Duhamel differentiation with trace H\"older costs at most $4\beta$ per normalized thermal correlation in any volume. For the deleted interval, $\|H(\eta)-H_0(\eta)\|=|J_\perp|/2=6$, so Weyl monotonicity gives $Z_0(\eta)=\operatorname{Tr}e^{-\beta H_0(\eta)}\le e^{6\beta}Z(\eta)$ in any volume. Duhamel differentiation and Schatten H\"older then yield $|\partial_\eta N_{\rm del}|,|\partial_\eta Z_{\rm del}|\le 2\beta Z^{44/45}Z_0^{1/45}\le 2\beta e^{3/2}Z$ (using $6\beta/45=3/2$) and $Z_{\rm del}\le Z^{44/45}Z_0^{1/45}\le e^{3/2}Z$, whence $|\partial_\eta(Z_{\rm del}/Z)|\le 4\beta e^{3/2}$. At $\eta=0$ the decoupled chain cancels in the ratio, giving $Z_{\rm del}(0)/Z(0)>(8.9318\cdot10^{-8}-\epsilon)/(2.1528\cdot10^{-7}+\epsilon)>0.414$; integrating across $[0,10^{-7}]$ shifts $Z_{\rm del}/Z$ by at most $4\beta e^{3/2}\eta<2.1\cdot10^{-5}$, keeping $Z_{\rm del}/Z>0.41$ uniformly in volume. Using $|C_{\rm del}|\le1$, we obtain $|\partial_\eta C_{\rm del}|\le 4\beta e^{3/2}/0.41<44\beta$ and hence $|\Delta(C_{\rm del}-C)|<48\beta\eta=5.4\cdot10^{-5}$, strictly preserving negativity of both $\operatorname{Cov}_\beta(X,Y)$ and $C_{\rm del}-C$. The contact resolvent is
\[
[z+8-(z-\eta^2 m_T(z))^{-1}]^{-1},\qquad
m_T(z)=(z-\sqrt{z^2-4T^2})/(2T^2)\sim1/z .
\]
This gives analytic density near zero with $\rho_0=\eta^2/[\pi T(1+64\eta^4/T^2)]>0$. One can also smooth the original atoms into narrow bumps and add a small smooth metallic density by weak continuity.

For a pure chemical-potential shift take zero diagonal blocks and off-diagonal blocks $uI+h$, with contact at the first orbital. Shifting by $-uI$ gives bands $h,-2uI-h$ with equal contact amplitudes. Use $J=24$. Subtracting the filled second band's energy leaves $2uN_{\rm hole}+K'$ with fixed $K'$. As $u\to\infty$, perturbation in $1/u$ reduces every positive-time propagator to the zero-hole space, vanishing elsewhere. Compression halves the spin density, recovering $J=12$. Thus the covariance is negative at some finite $u$. Before shifting, attach a weak zero-diagonal tail of hopping $T>u$ at the final Jacobi site. Bipartiteness keeps all unshifted diagonals zero. Resolvent fractions preserve positive analytic density inside the shifted band and the Duhamel bound preserves negativity. This proves Theorem~\ref{thm:ferro}(c). \hfill$\square$

\section{Deterministic Exact-Arithmetic and Numerical Verification Summary}
\label{app:verify}

The companion verification script provides independent deterministic exact-arithmetic and numerical corroboration of the finite-system identities, spectral diagnostics, bordered-determinant asymptotics, and Van Hove overlap predictions across the main theorems. No theorem in Appendices~\ref{app:prob}--\ref{app:ferro} relies on floating-point numerical results; the continuous-time asymmetric counterexamples in Proposition~7.8 are self-contained exact integer-arithmetic certificates independently reproduced by the script. Table~\ref{tab:verify} summarizes the verified benchmarks with $t_1 = 1$, $v = 0.2$ for regular baths and $t_2 = 1/2$ for the rectangular lattice. Throughout Table~\ref{tab:verify}, $K_{\rm par}(m) = \int_0^{\pi/2}(1-m\sin^2\theta)^{-1/2}\,d\theta$ denotes the complete elliptic integral of the first kind in the \emph{parameter} convention ($m=k^2$), distinguished explicitly from the modulus convention $K(k)$ used in Appendix~\ref{app:vanhove}.

\begin{table*}[h]
\centering
\caption{\label{tab:verify} Summary of deterministic exact-arithmetic and numerical verification suites reproduced by the companion script.}
\begin{tabular}{@{}p{3.0cm}p{13.8cm}@{}}
\toprule
Verification suite & Method and verified outcome \\
\midrule
Exact finite histories & At $v=3/2$, $\Delta\tau = 2\log 2$, all 32 even flip sets satisfy $W = \Tr_{16} = D_\uparrow D_\downarrow = (D_\uparrow^{\rm c})^2 > 0$ identically in exact rational arithmetic; all 240 elementary FKG comparisons pass, and $w_4/w_4^{\rm pair} = 0.6948569988855740 \ne 1$. Without particle--hole symmetry, the six-interval fixed-opportunity model passes all 240 FKG checks while giving $\operatorname{Cov}(\sigma_0\sigma_1,\sigma_3\sigma_4) = -0.000598265336111$ and deletion shift $-0.000569538991759$. Degree-48 integer Taylor arithmetic certifies $-0.000230993336223 < \operatorname{Cov}_\beta(X,Y) < -0.000230993336222$, while shifted degree-72 Horner arithmetic on $M=H+19I$, $M_0=H_0+19I$ certifies $-0.000655103091783 < C_{\rm del}-C < -0.000655103091782$ (error $<6\times 10^{-43}$) alongside the tighter covariance bracket. \\
Spectral measures & Chain, rectangle, and simple cubic values of $R_+(0^+)$ are $0.500000000000$, $0.536591003575$, and $0.448220394388$. For the 3D simple cubic lattice, closed-walk moments $a_n = (2n)!\sum_{i+j+k=n}(i!j!k!)^{-2}$ give $F(y) = \omega R_+(\omega) = \sum_{n\ge 0} a_n y^n$ ($y = -\omega^{-2}$) solving the third-order Picard--Fuchs ODE $\mathcal D F = 0$, $\mathcal D = \theta_y^3 - 2y(20\theta_y^3+30\theta_y^2+16\theta_y+3) + 36y^2(4\theta_y^3+12\theta_y^2+11\theta_y+3)$ ($\theta_y = y\partial_y$), via $[\vartheta^4 - s(10\vartheta^2+10\vartheta+3) + 9s^2]g^3 = 0$ ($g = \sum s^n/(n!)^2$, $\vartheta = s\partial_s$). Under $z=(u^2-1)/(9-u^2)$, $y(u)=-z(1+z)(1+9z)/(1-9z^2)^2$, $m=(u-1)^3(u+3)/(16u)$, and $F=\frac{9-u^4}{8u}(2K_{\rm par}(m)/\pi)^2$, exact rational verification certifies $\mathcal D F = 0$, $F(0)=1$, and $(dy/du)\vert_{u=1} = -1/4 \ne 0$, linking the elliptic formula to $R_+(\omega)$ by unique analytic continuation, while integer polynomials certify $0\le q(\omega) < 1$ for all finite $\omega\ge 0$ (spectral vs.~elliptic agreement $\le 1.6\times 10^{-12}$ on 801 frequencies). \\
Single-flip diagnostics & Boundary windings are $-1$ (falling) and $+1$ (rising) using the finite-regularity proxy kernel $\varrho(t) = \frac34(1-t^2)_+$. At $L=4$, radius $64$, the smallest cubic bordered singular values (forward, adjoint) are $(0.789691, 0.789692)$ and $(0.550913, 0.553244)$, with peak and row $L^1$ norms of $U = P_L E T_L^{-1} B P_L$ decreasing monotonically at every doubling of $L = 4\to 32$. \\
Four bordered determinants & At $N=12$, $D=200$, across all 5,120 exterior configurations and separations ($d=2,\dots,6$), maximum deviations $|c_\beta - a^2|$ are $2.25837\times 10^{-5}$ (chain) and $1.28998\times 10^{-7}$ (cubic), with quadrature-refinement changes $\le 1.7\times 10^{-12}$. Opposite-cell scans ($N=4\to 48$) resolve no persistent $\log N$ drift. \\
2D Van Hove square lattice & At $v=4$, the independent continuum overlap prediction gives $w_{\rm ov} \approx 0.4343667173$ (64- vs.~96-node agreement $10^{-11}$). Evaluating all 16 four-cell configurations at $D=10^{36}$, $\beta=4D$ yields $w_{2,4D}(2D) = 0.4444085901$ (within $2.5\%$ of $w_{\rm ov}$) and equal/mixed conditional coefficients $0.0001332416$ and $0.0001332411$ (refinement change $\le 3.5\times 10^{-12}$). \\
\bottomrule
\end{tabular}
\end{table*}

\twocolumngrid

\end{document}